\documentclass[11pt,letterpaper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{parenleftBigg}{0028}
  \pdfglyphtounicode{parenrightBigg}{0029}
\fi

\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\allowdisplaybreaks[2]

\usepackage{enumitem}
\setlist[itemize]{leftmargin=1.8em}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.2em}
\usepackage{booktabs}
\usepackage{array}
\usepackage{tabularx}
\usepackage{graphicx}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage{subcaption}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,shapes.geometric,fit,backgrounds}

\usepackage[dvipsnames]{xcolor}
\definecolor{DarkRed}{rgb}{0.52,0.10,0.11}
\definecolor{DarkBlue}{rgb}{0.08,0.20,0.48}
\definecolor{ForestGreen}{rgb}{0.07,0.39,0.23}
\definecolor{SoftBlue}{rgb}{0.93,0.96,0.99}
\definecolor{SoftGreen}{rgb}{0.92,0.97,0.94}
\definecolor{SoftAmber}{rgb}{0.99,0.96,0.90}
\definecolor{SoftSlate}{rgb}{0.95,0.96,0.97}

\usepackage[
  colorlinks=true,
  linkcolor=DarkRed,
  citecolor=ForestGreen,
  urlcolor=DarkBlue,
  linktocpage=true,
  pagebackref=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  pdftitle={Algebraic Relations among Canonical Heights on Abelian Varieties},
  pdfauthor={Kun He and Wenjie Jian},
  pdfsubject={Transcendence theory and arithmetic geometry of abelian varieties},
  pdfkeywords={Neron-Tate canonical heights, regulators, Faltings height, Kontsevich-Zagier periods, 1-motives, Mumford-Tate groups, semialgebraic volume degree}
]{hyperref}

\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\crefname{claim}{Claim}{Claims}
\crefname{observation}{Observation}{Observations}
\crefname{openproblem}{Open Problem}{Open Problems}

\usepackage{thmtools}
\usepackage{thm-restate}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{openproblem}[theorem]{Open Problem}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\A}{\mathbb{A}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\G}{\mathbb{G}}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Qb}{\overline{\mathbb{Q}}}
\newcommand{\Ralg}{\mathbb{R}_{\mathrm{alg}}}

\newcommand{\cA}{\mathcal{A}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cP}{\mathcal{P}}

\newcommand{\sL}{\mathscr{L}}
\newcommand{\sP}{\mathscr{P}}

\newcommand{\dR}{\mathrm{dR}}
\newcommand{\Zar}{\mathrm{Zar}}
\newcommand{\tors}{\mathrm{tors}}

\newcommand{\alg}{\mathrm{alg}}
\newcommand{\ev}{\mathrm{ev}}
\newcommand{\one}{\mathrm{one}}

\newcommand{\hhat}{\widehat{h}}
\newcommand{\Reg}{\operatorname{Reg}}
\newcommand{\vdeg}{\operatorname{vdeg}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\acl}{\operatorname{acl}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\MT}{\operatorname{MT}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\NS}{\operatorname{NS}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Isom}{\operatorname{Isom}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\GSp}{\operatorname{GSp}}
\newcommand{\Herm}{\operatorname{Herm}}

\newcommand{\pr}{\operatorname{pr}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\id}{\operatorname{id}}

\newcommand{\Span}{\operatorname{span}}

\title{Algebraic Relations among Canonical Heights\\ on Abelian Varieties}

\author{
  Kun He\thanks{Renmin University of China. Email: \texttt{hekun2023@ruc.edu.cn}.}
  \and
  Wenjie Jian\thanks{Beijing Institute of Technology. Email: \texttt{1120233310@bit.edu.cn}.}
}
\date{}

\begin{document}

\pagenumbering{roman}
\maketitle

\begin{abstract}
We determine all algebraic relations among N\'eron--Tate canonical heights and their exponentials for arbitrary finite collections of algebraic points and line bundles on abelian varieties of arbitrary dimension over arbitrary number fields.
Given symmetric rational line bundles $L_1,\dots,L_m$ and algebraic points $P_1,\dots,P_m$ on abelian varieties $A_1,\dots,A_m$ defined over a common number field $K$, we place the tuple into the Weil restriction $T = \operatorname{Res}_{K/\mathbb{Q}}(\prod_i A_i)$, take the identity component $B$ of the Zariski closure of the cyclic subgroup generated by the resulting rational point, and average the conjugates of each $L_i$ before restricting to $B$; letting $r$ denote the rational rank of these restricted classes in $\operatorname{NS}(B)_{\mathbb{Q}}$, we prove that the canonical heights $y_1,\dots,y_m$ satisfy $\operatorname{trdeg}_{\overline{\mathbb{Q}}}\overline{\mathbb{Q}}(y_1,\dots,y_m)=r$ and $\operatorname{trdeg}_{\overline{\mathbb{Q}}}\overline{\mathbb{Q}}(y_1,\dots,y_m,e^{y_1},\dots,e^{y_m})=2r$, with every polynomial relation among the heights generated by rational linear relations among the restricted N\'eron--Severi classes.
This unified criterion settles Bertrand's 1994 height-orthogonality conjecture in every dimension together with his single real-place and complex elliptic-function problems, answers Silverman's questions on the transcendence of canonical heights, their exponentials, and positive-rank regulators (highlighting both a zero-value obstruction for non-symmetric ample divisors and a non-CM conjugate counterexample to the literal multi-point formulation), and yields exact transcendence degrees for height matrices on simple abelian varieties.
Using cocharacter pole tests, in-group Hodge deformations, Galois descent in algebraic de Rham homology, and a Cartier-dual $1$-motive reduction, we further determine the exact intersections of the height-and-exponential field with the Kontsevich--Zagier period ring $P$, its localization $P[(2\pi i)^{-1}]$, and $\operatorname{Frac}(P)$: no nonconstant algebraic expression in canonical heights lies in $P$, membership in $P[(2\pi i)^{-1}]$ is governed precisely by complex multiplication, and we obtain exact formulas for both the minimum power of $\pi$ clearing denominators and the exact semialgebraic volume degree of regulator-period products and CM height polynomials.
Finally, we classify algebraic relations among stable Faltings heights of elliptic curves---showing that the difference $h_F(E)-h_F(E')$ lies in the algebraic closure of $\operatorname{Frac}(P)$ if and only if some Galois conjugate of $E$ is geometrically isogenous to $E'$---and give effective decision procedures for all height relation ideals, signs, period-ring memberships, and minimal $\pi$-powers.
\end{abstract}

\clearpage
\setcounter{tocdepth}{2}
\tableofcontents
\clearpage
\pagenumbering{arabic}
\setcounter{page}{1}

\section{Introduction}\label{sec:intro}

The arithmetic properties of N\'eron--Tate canonical heights on abelian varieties lie at a longstanding crossroads between Diophantine geometry and transcendence theory.
For an abelian variety $A$ over a number field $K$, a symmetric ample line bundle $L$ on $A$, and a non-torsion point $P \in A(K)$, the canonical logarithmic height $\hhat_L(P) > 0$ is a real number defined as an adelic sum of local heights, combining real-analytic integrals at the archimedean places with rational multiples of logarithms of primes at the non-archimedean places.
Despite the central role of canonical heights and N\'eron--Tate regulators in the Mordell--Weil theorem and the Birch--Swinnerton-Dyer conjecture, almost nothing was known classically about their transcendence properties.
Serre~\cite{Ser89} asked whether two non-torsion rational points on an elliptic curve over $\Q$ can be orthogonal for the height pairing; Bertrand~\cite{Ber94,Ber17} formulated a higher-dimensional geometric orthogonality conjecture together with a single real-place question and a complex elliptic-function conjecture; and Silverman~\cite{Sil13,Sil18,Sil24} asked whether individual canonical heights, their exponentials, and positive-rank N\'eron--Tate regulators are always transcendental, and when tuples of canonical heights and their exponentials are algebraically independent.
Even in the simplest setting of a single rational point on an elliptic curve over $\Q$, it was also asked---following Kontsevich and Zagier's observation~\cite{KZ01} that $\Omega_E \operatorname{Reg}(E/\Q)$ is an effective period---whether the regulator itself can be an ordinary period and what minimal semialgebraic dimension is needed to realize $\Omega_E \operatorname{Reg}(E/\Q)$ as a volume~\cite{Wan11,VS15,Gei26}.

The December~2026 arithmetic tensor geometry program of OpenAI~\cite{OAI26EZP,OAI26Mon,OAI26MT,OAI26Sch}, together with its consequences for period comparison torsors and decidability established by Goel~\cite{Goe26KZ} and for relative Schanuel statements established by Long and Le~Blanc~\cite{LL26Rel,LL26One}, transforms this landscape.
For rational points on elliptic curves over $\Q$, Geiger~\cite{Gei26} recently classified period-ring memberships for the height matrix and the real period $\Omega$, proved exact volume degrees, resolved Serre's question, and exhibited a CM counterexample refuting the literal multi-point formulation of Silverman's~\cite[Question~5.8]{Sil24}; independently, Tanaka~\cite{Tan26} proved transcendence of canonical heights and arbitrary-rank regulators for elliptic curves over $\Q$ with non-integral $j$-invariant via Tate uniformization and the Lean-formalized curve-period library of~\cite{OAI26EZP}.

In the present paper we develop a complete theory of algebraic relations among canonical heights on abelian varieties of \emph{arbitrary dimension} over \emph{arbitrary number fields}, for \emph{arbitrary finite collections} of varieties, points, and line bundles, and we extend the same Hodge-theoretic and period-orbit methods to period-ring intersections, minimal $\pi$-powers, exact semialgebraic volume degrees, effective decision algorithms, and the classification of stable Faltings heights.

\subsection{Main Results}\label{subsec:results}

Throughout the paper, fix an algebraic closure $k = \Qb \subset \C$ and write $\tau := 2\pi i$.
Let $P \subset \C$ denote the ring of effective Kontsevich--Zagier periods~\cite{KZ01}, $P^* := P[\tau^{-1}]$ the ring of extended periods, and $\sP := \acl(\Frac(P))$ the algebraic closure in $\C$ of the fraction field of $P$.
All canonical heights $\hhat_L(P)$ are normalized as absolute logarithmic heights (see \Cref{subsec:heights}).

\paragraph{All algebraic relations among canonical heights.}
Consider any finite family $(A_i, P_i, L_i)_{i=1}^m$ where each $A_i$ is an abelian variety over $k$, $P_i \in A_i(k)$ is an algebraic point, and $L_i \in \Pic(A_i) \otimes \Q$ is a symmetric rational line bundle (not assumed ample).
Set $y_i := \hhat_{L_i}(P_i) \in \R$.
Choose a common number field $K \subset k$ over which all $A_i$, $P_i$, and $L_i$ are defined, form the product $A := \prod_{i=1}^m A_i$ and its Weil restriction $T := \Res_{K/\Q} A$, and let $x \in T(\Q)$ correspond to $(P_1,\dots,P_m) \in A(K)$.
Under the identification $T_k = \prod_{\sigma : K \hookrightarrow k} A^\sigma$, form the conjugate-averaged symmetric rational line bundle classes
\begin{equation}\label{eq:intro-Di}
  D_i := \frac{1}{[K:\Q]} \sum_{\sigma : K \hookrightarrow k} \pr_{\sigma,i}^* L_i^\sigma \in \Pic(T)_{\Q}
  \qquad (1 \le i \le m),
\end{equation}
which descend to $\Q$ by rigidification at the origin (\Cref{lem:weil-descent}).
Let $B := (\overline{\Z x}^{\Zar})^\circ \subseteq T$ be the identity component of the Zariski closure of the cyclic subgroup generated by $x$, let $d_i := c_1(D_i|_B) \in \NS(B)_{\Q} \hookrightarrow H^2(B(\C),\Q)$, and put
\begin{equation}\label{eq:intro-r}
  r := \dim_{\Q} \Span_{\Q}\{d_1,\dots,d_m\}.
\end{equation}
Both $(B, d_1,\dots,d_m)$ and $r$ are independent of the choice of $K$ (\Cref{lem:K-invariance}).

Our core theorem determines the full algebraic relation ideal of $y_1,\dots,y_m$ not only over $k$, but over a substantially larger period field $F_0 \subset \sP$: namely, the algebraic closure in $\C$ of the field generated by comparison matrix entries (in rational Betti and algebraic de Rham bases) of Betti/de~Rham-compatible subquotients of tensor constructions on cohomology of separated finite-type algebraic pairs over $k$ and Tate twists belonging to any of three classes: (i)~pure objects, (ii)~objects with at most two nonzero weight gradeds, and (iii)~objects whose nonzero weights are all even (\Cref{def:F0}).
In particular, $F_0$ contains $\tau = 2\pi i$, the space $\cL := \{z \in \C : e^z \in k^\times\}$ of all logarithms of nonzero algebraic numbers, all pure geometric periods, and all two-weight abelian logarithms and quasi-logarithms.

\begin{restatable}[All Algebraic Relations among Canonical Heights]{theorem}{thmmain}\label{thm:main}
Let $(A_i, P_i, L_i)_{i=1}^m$, $y_i = \hhat_{L_i}(P_i)$, $B$, $d_i = c_1(D_i|_B)$, and $r = \dim_{\Q}\langle d_1,\dots,d_m\rangle$ be as above, and let $\Lambda := \{a \in \Z^m : \sum_{i=1}^m a_i d_i = 0\}$.
Then every $y_i$ lies in $\Frac(P)$, and we have
\begin{equation}\label{eq:main-trdeg}
  \trdeg_{F_0} F_0(y_1,\dots,y_m) = \trdeg_{k} k(y_1,\dots,y_m) = r,
\end{equation}
\begin{equation}\label{eq:main-exp-trdeg}
  \trdeg_{\sP} \sP(e^{y_1},\dots,e^{y_m}) = r,
  \qquad
  \trdeg_{k} k(y_1,\dots,y_m,e^{y_1},\dots,e^{y_m}) = 2r.
\end{equation}
Moreover, the full ideal of polynomial relations over $F_0$ satisfied by $(y_1,\dots,y_m)$ in $F_0[T_1,\dots,T_m]$ is generated by the rational linear forms $\sum_{i=1}^m a_i T_i$ for $a \in \Lambda$, and the full relation ideal of $(y_1,\dots,y_m, e^{y_1},\dots,e^{y_m})$ in the Laurent ring $F_0[T_1,\dots,T_m, U_1^{\pm 1},\dots,U_m^{\pm 1}]$ is generated by
\[
  \sum_{i=1}^m a_i T_i \qquad \text{and} \qquad U^a - 1 \qquad (a \in \Lambda).
\]
\end{restatable}

As we show in \Cref{subsec:silverman}, arbitrary (possibly non-symmetric) rational line bundles $D_i \in \Pic(A_i)\otimes \Q$ reduce canonically to \Cref{thm:main} via the Poincar\'e bundle on $A_i \times A_i^\vee$, so the exact same geometric characterization holds for general canonical heights as well.
The height part~\eqref{eq:main-trdeg} relies on Goel's Hodge-theoretic comparison torsor theorem~\cite[Theorem~5.2(4)]{Goe26KZ} (building on~\cite[Theorem~7.6]{OAI26EZP}); when the coefficient field is restricted to $k$, it also admits a narrower $1$-motive proof via~\cite[Proposition~5.2]{LL26One} and~\cite[Theorem~7.3]{OAI26Mon}.
The exponential part~\eqref{eq:main-exp-trdeg} additionally invokes Long and Le~Blanc's relative Schanuel theorem for algebraic arguments over ordinary periods~\cite[Theorem~8.2]{LL26Rel} (which does not require their Hypothesis~G).

\paragraph{Consequences for Bertrand's conjectures, Silverman's questions, height matrices, and regulators.}
Specializing \Cref{thm:main} and its underlying commutator mechanism resolves a cluster of classical open problems.

\begin{restatable}[Bertrand's Orthogonality Conjecture, Single Real Place, and Complex Elliptic Problem]{theorem}{thmbertrand}\label{thm:bertrand}
\leavevmode
\begin{enumerate}
  \item \textup{(Bertrand's 1994 conjecture~\cite{Ber94,Ber17}.)} Let $A/\Q$ be an abelian variety, $\cP$ the Poincar\'e bundle on $A \times A^\vee$, $(x,\xi) \in (A \times A^\vee)(\Q)$, and $B = (\overline{\Z(x,\xi)}^{\Zar})^\circ \subseteq A \times A^\vee$. Then
  \[
    \hhat_{\cP}(x,\xi) = 0 \iff c_1(\cP|_B) = 0 \text{ in } H^2(B(\C),\Q),
  \]
  and whenever $\hhat_{\cP}(x,\xi) \neq 0$, the height pairing $\hhat_{\cP}(x,\xi)$ is transcendental over $F_0$ and $\exp(\hhat_{\cP}(x,\xi))$ is transcendental over $\sP$. Over a general number field $K$, the same equivalence holds with $B$ replaced by the connected subgroup generated by $(x,\xi)$ inside $\Res_{K/\Q}(A \times A^\vee)$ and $\cP$ replaced by the conjugate-averaged Poincar\'e bundle.
  \item \textup{(Single real place~\cite[Slide~6]{Ber17}.)} Let $K$ be a number field with a real embedding $w : K \hookrightarrow \R$, let $A/K$ be an abelian variety, $(x,\xi) \in (A \times A^\vee)(K)$, and $s \in G_\xi(K)$ a point above $x$ in the $\G_m$-extension $G_\xi$ classified by $\xi$. Let $\lambda_w : G_\xi(K_w) \to \R$ be the unique continuous homomorphism extending $\log|\cdot|_w$ on $K_w^\times$, and let $B = (\overline{\Z(x,\xi)}^{\Zar})^\circ \subseteq A \times A^\vee$. If $\lambda_w(s) \in F_0$ (in particular, if $\lambda_w(s) \in \cL$), then $c_1(\cP|_B) = 0$.
  \item \textup{(Complex elliptic-function Conjecture~(b)~\cite[Slide~8]{Ber17}.)} Let $E/k$ be an elliptic curve with algebraic invariant differential $\omega$, uniformization $\exp_E : \C/\Lambda \xrightarrow{\sim} E(\C)$ with $\exp_E^* \omega = dz$, and Weierstrass functions $\sigma, \zeta$. Let $u, v \in \C$ satisfy $u, v, u+v \notin \Lambda$ with $P = \exp_E(u) \in E(k)$ and $Q = \exp_E(v) \in E(k)$, and let $a \in H_1(E(\C),\Z)\setminus\{0\}$ have period $\omega_a$ and quasi-period $\eta_a$. If both $P$ and $Q$ are non-torsion, then for every branch of the logarithm,
  \[
    F_a(u,v) := \log\frac{\sigma(u+v)}{\sigma(u)\sigma(v)} - \frac{\eta_a}{\omega_a} uv
  \]
  is transcendental over the field $F_{\ev} \subset F_0$ generated by all pure and all even-weight geometric periods (which contains $\cL$), and $\exp(F_a(u,v))$ is transcendental over $\sP$.
\end{enumerate}
\end{restatable}

In \Cref{thm:bertrand}(iii), Bertrand~\cite[Slide~15]{Ber17} already remarked that Conjecture~(b) would follow from Grothendieck's period conjecture for $1$-motives; we make this deduction completely explicit---including the delicate CM anti-symmetric dependent case---and establish a multi-point joint independence generalization over $F_0$ (\Cref{prop:bertrand-multi}).

\begin{restatable}[Height Matrices, Silverman's Questions, and Positive-Rank Regulators]{theorem}{thmsilverman}\label{thm:silverman}
\leavevmode
\begin{enumerate}
  \item \textup{(Height matrices on simple abelian varieties.)} Let $A/\Q$ be a $\Q$-simple abelian variety with a $\Q$-polarization $L$, division algebra $D = \End^0_{\Q}(A)$, and Rosati involution $\dagger$. If $P_1,\dots,P_s \in A(\Q)$ are left $D$-linearly independent modulo torsion, then (extending $\langle \cdot, \cdot \rangle_L$ $\Q$-bilinearly to $A(\Q) \otimes_{\Z} \Q$) the family of pairings $\{\langle P_i, a P_j \rangle_L : 1 \le i,j \le s,\, a \in D\}$ has transcendence degree
  \[
    s \dim_{\Q} D^{\dagger = 1} + \binom{s}{2}\dim_{\Q} D
  \]
  over $F_0$, with all algebraic relations generated by $\Q$-linearity in $a$ and $\langle P_i, a P_j \rangle_L = \langle P_j, a^\dagger P_i \rangle_L$. For finite products of pairwise $\Q$-non-isogenous $\Q$-simple abelian varieties, the corresponding families remain jointly algebraically independent over $F_0$.
  \item \textup{(Silverman's single-value question and non-symmetric caveat~\cite{Sil13,Sil24}.)} For every abelian variety $A$ over a number field $K$, every \emph{symmetric} ample line bundle $L$ on $A$, and every non-torsion point $P \in A(K)$, both $\hhat_L(P)$ and $\exp(\hhat_L(P))$ are transcendental over $F_0$ and $\sP$ respectively (in particular, over $\Q$). By contrast, if the symmetry hypothesis is dropped under the general-divisor convention of~\cite[Definition~5.3]{Sil24}, then on any elliptic curve $E/K$ with a non-torsion point $R \in E(K)$, the ample divisor $D = [R]$ satisfies $\hhat_{E,D}(2R) = 0$ and $\exp(\hhat_{E,D}(2R)) = 1$.
  \item \textup{(Arbitrary-rank regulators~\cite{Sil18,Sil24}.)} Let $A/K$ be an abelian variety over a number field $K$, $L$ a symmetric ample line bundle on $A$, and $P_1,\dots,P_m \in A(K)$ ($m \ge 1$) linearly independent modulo torsion. Then the N\'eron--Tate regulator $R = \det(\langle P_i, P_j \rangle_L)_{1 \le i,j \le m}$ is transcendental over $F_0$ and $\exp(R)$ is transcendental over $\sP$. In particular, whenever $\rank A(K) > 0$, $\Reg_L(A/K)$ is transcendental over $F_0$.
  \item \textup{(Non-CM counterexample to~\cite[Question~5.8]{Sil24}.)} Even on a single non-CM elliptic curve over a quadratic field, $\Z$-independence of points does not imply algebraic independence of their canonical heights: on $E : y^2 = x^3 - x + 1$ ($j = -6912/23 \notin \Z$), the points $R = P + Q$ and $S = P - Q$ formed from $P = (0,1)$ and $Q = (2,\sqrt{7})$ are $\Z$-linearly independent in $E(\Q(\sqrt{7}))$, yet satisfy $\hhat_E(R) = \hhat_E(S)$ with $\trdeg_{F_0} F_0(\hhat_E(R), \hhat_E(S)) = 1$ and regulator $4 \hhat_E(P)\hhat_E(Q)$. The exact multi-point replacement for~\cite[Question~5.8]{Sil24} is \Cref{thm:main}.
\end{enumerate}
\end{restatable}

Notice that \Cref{thm:silverman}(iii) concerns the arithmetic N\'eron--Tate regulator directly and does not assume any unproved case of the Birch--Swinnerton-Dyer leading-coefficient formula.

\paragraph{Period-ring intersections, complex multiplication, minimal $\pi$-powers, and exact volume degrees.}
Let $\cH \subset \C$ denote the field generated over $k$ by all canonical heights $\hhat_L(P)$ of algebraic points on abelian varieties over $k$ (varying over all dimensions and number fields), let $\cH_{\exp} := \cH(e^y : y \text{ a canonical height})$, and let $\cC \subset \cH$ denote the $k$-subalgebra generated by all canonical heights of algebraic points on CM-type abelian varieties with respect to symmetric ample line bundles (without inverting heights).
For any real number $z > 0$, write $\vdeg(z) \in \Z_{\ge 1} \cup \{\infty\}$ for its \emph{semialgebraic volume degree}~\cite{Wan11,VS15,Twi26}: the least positive integer $m$ such that $z$ is the $m$-dimensional Lebesgue volume of a semialgebraic subset of $\R^m$ defined over $\Ralg := k \cap \R$ (so $\vdeg(z) = 1$ for every $z \in \Ralg \cap \R_{>0}$).

\begin{restatable}[Non-Periodicity and Exact Volume Degree of $\Omega_A R$]{theorem}{thmnonperiod}\label{thm:nonperiod}
\leavevmode
\begin{enumerate}
  \item In $\C$, we have the exact intersections
  \begin{equation}\label{eq:intro-intersections}
    P \cap \acl(\cH_{\exp}) = k, \qquad
    P^* \cap \acl(\cH_{\exp}) = \cC, \qquad
    \Frac(P) \cap \acl(\cH_{\exp}) = \cH,
  \end{equation}
  and the same three equalities hold with $\cH_{\exp}$ replaced by $\cH$. In particular, no nonzero canonical height and no positive-rank N\'eron--Tate regulator belongs to the ordinary period ring $P$.
  \item Let $A/K$ be a $g$-dimensional abelian variety over a number field $K$ ($g \ge 1$), $L$ a symmetric ample line bundle over $K$, and $P_1,\dots,P_r \in A(K)$ ($r \ge 0$) linearly independent modulo torsion, with regulator $R = \det(\langle P_i, P_j\rangle_L)$ ($R = 1$ when $r = 0$). Let $\Omega_T = |\det \Omega|$ be the real period of $T = \Res_{K/\Q} A$ (defined via a $\Q$-basis of invariant $1$-forms and a $\Q$-basis of $H_1(T(\C),\Q)^{\kappa=+1}$). Then $\Omega_T R \in P$, achieved by a compact semialgebraic set, and its exact volume degree is
  \[
    \vdeg(\Omega_T R) = [K:\Q]g + r + 1.
  \]
\end{enumerate}
\end{restatable}

At the level of individual heights and regulators, localization at $\tau = 2\pi i$ detects complex multiplication with complete precision.

\begin{restatable}[CM Criterion for Extended Periods]{theorem}{thmcm}\label{thm:cm}
\leavevmode
\begin{enumerate}
  \item Let $A/K$ be an abelian variety over a number field $K$, $L$ a symmetric ample line bundle, and $P \in A(K)$ a non-torsion point. Put $B_P := (\overline{\Z P}^{\Zar})^\circ \subseteq A_k$. Then
  \[
    \hhat_L(P) \in P^* \iff B_P \text{ is of CM type}.
  \]
  \item For $P_1,\dots,P_r \in A(K)$ ($r \ge 1$) linearly independent modulo torsion, the regulator $\Reg_L(P_1,\dots,P_r)$ lies in $P^*$ if and only if each $B_{P_i}$ is of CM type.
  \item More generally, for any $B/\Q$ with a dense rational point $b \in B(\Q)$, $\Q$-polarization $\lambda$, and $\NS(B)_{\Q}$-independent symmetric $\Q$-line bundles $L_1,\dots,L_r$ giving $f_i = \lambda^{-1}\phi_{L_i} \in \End^0_{\Q}(B)$ and $y_i = \hhat_{L_i}(b)$, let $\mathfrak{n} := \Lie(\MT(H_1(B)))_{\C} \cap \Hom(V^{0,-1}, V^{-1,0})$ and $\sL := \{c \in k^r : f_c \mathfrak{n} = 0\}$, where $f_c = \sum_i c_i f_i$. Then $\sL$ admits a $\Q$-basis (each rational $c \in \sL$ cuts out a zero or CM-type image $\im f_c$), and
  \[
    P^* \cap \acl(k(y_1,\dots,y_r)) = k[c \cdot y : c \in \sL].
  \]
\end{enumerate}
\end{restatable}

When a polynomial in canonical heights lies in $P^*$, we determine the \emph{exact} minimum power of $\pi$ needed to clear its denominator into $P$ and the exact volume degree of every resulting ordinary period.
By \Cref{thm:cm}(iii), after eliminating linear relations and passing to the common CM-type abelian subvariety $B/\Q$, any nonzero element of $P^* \cap \acl(k(y))$ is written as $p(y)$ for a nonzero polynomial $p \in k[Y_1,\dots,Y_m]$ in independent heights $y_i = \hhat_{L_i}(b)$ on a CM-type $B/\Q$ with dense point $b \in B(\Q)$.
Let $\psi$ be the alternating form of a $\Q$-polarization $\lambda$ on $V = H_1(B,\Q)$, $W = V^{-1,0}$, $\kappa$ the $\C$-linear extension of topological complex conjugation, and $f_i = \lambda^{-1}\phi_{L_i}$.
Define the quadratic residue vector $R(x) = (R_1(x),\dots,R_m(x))$ for $x \in W$ by $R_i(x) := \psi(f_i x, \kappa x)$, and set
\begin{equation}\label{eq:intro-Dp}
  D(p) := \deg_s p\bigl(Y + s R(x)\bigr) \in \Z_{\ge 0},
\end{equation}
where $Y = (Y_1,\dots,Y_m)$ and $x \in W$ are viewed as independent formal variables.

\begin{restatable}[Minimum Power of $\pi$, Regulator Rank, and Volume Degree]{theorem}{thmminpi}\label{thm:minpi}
Let $B/\Q$ be a CM-type abelian variety with a dense point $b \in B(\Q)$ and independent heights $y_1,\dots,y_m$, and let $0 \neq p \in k[Y_1,\dots,Y_m]$ have total degree $d = \deg p$.
\begin{enumerate}
  \item For every integer $n \ge 0$,
  \[
    \pi^n p(y) \in P \iff n \ge D(p).
  \]
  Whenever $p \in \Ralg[Y_1,\dots,Y_m]$ and $n \ge D(p)$, $\pi^n |p(y)|$ is realized by a compact semialgebraic set and satisfies
  \[
    \vdeg\bigl(\pi^n |p(y)|\bigr) = n + d + 1.
  \]
  \item Let $A/K$ carry a symmetric ample line bundle $L/K$, let $P_1,\dots,P_r \in A(K)$ ($r \ge 1$) be linearly independent modulo torsion with every $B_{P_i}$ of CM type, and let $\mathcal{R} = \Reg_L(P_1,\dots,P_r)$. Put $T = \Res_{K/\Q} A$, let $B = (\overline{\Z(P_1,\dots,P_r)}^{\Zar})^\circ \subseteq T^r$ with coordinate projections $p_i : B \to T$, and set $W_B = H_1(B,\C)^{-1,0}$. Then the minimal power of $\pi$ clearing $\mathcal{R}$ into $P$ is
  \[
    D_{\mathcal{R}} = \max_{x \in W_B} \rank_{\C}\bigl[p_1 x \;\; \cdots \;\; p_r x\bigr],
  \]
  and $\vdeg(\pi^n \mathcal{R}) = n + r + 1$ for every $n \ge D_{\mathcal{R}}$.
  \item More generally, for any finite tuple $y$ of independent canonical heights (not necessarily CM), let $y'$ be a $\Q$-basis of the allowed linear combinations $\sL$ from \Cref{thm:cm}(iii), and put $E := k(\pi, y_i, e^{y_i} : i)$. Then
  \begin{align*}
    \Frac(P) \cap \acl(E) &= k(\pi, y), \\
    P^* \cap \acl(E) &= k[\pi, \pi^{-1}, y'], \\
    P \cap \acl(E) &= \Bigl\{\sum_n \pi^n p_n(y') : p_n \in k[Y'],\; n \ge D(p_n) \text{ whenever } p_n \neq 0\Bigr\},
  \end{align*}
  and for any nonzero real element $z = \sum_n \pi^n p_n(y') \in P \cap \acl(E)$, we have $\vdeg(|z|) = 1 + \max_{p_n \neq 0}(n + \deg p_n)$.
\end{enumerate}
\end{restatable}

For instance, for $r$ independent rational points on a CM elliptic curve over $\Q$, we have $\dim W_T = 1$, so $D_{\mathcal{R}} = 1$ for every $r \ge 1$ and $\vdeg(\pi \mathcal{R}) = r + 2$, recovering the CM column of~\cite[Theorem~B]{Gei26}.
In higher dimension $g$, if $r$ points on a $g$-dimensional CM abelian variety $A/\Q$ generate a dense subgroup of $A^r$, then $D_{\mathcal{R}} = \min(g, r)$.

\paragraph{Classification of stable Faltings heights.}
Turning from canonical heights of points to heights of abelian varieties themselves, let $h_F(A) \in \R$ denote the stable logarithmic Faltings height of an abelian variety $A/k$ in the fundamental-domain normalization of Faltings~\cite{Fal83} and Milne~\cite[\S26]{Mil98} (as noted in \Cref{rem:faltings-norm}, alternative metric normalizations such as Deligne~\cite{Del85} shift $h_F(A)$ by a $\Q$-linear combination of $g\log 2$ and $g\log\pi$, leaving all height differences, transcendence of $h_F(A)$ over $\sP$, and all transcendence degrees with $\pi$ or $\log\pi$ invariant).
Let $F_{\one} := \acl(k(\text{periods of Deligne } 1\text{-motives over } k,\; \mathcal{Z})) \subset \sP$, where $\mathcal{Z}$ denotes the set of convergent multiple zeta values~\cite{LL26Rel}.
On elliptic curves over $k$, define the \emph{conjugate-isogeny} equivalence relation
\begin{equation}\label{eq:intro-sim}
  E \sim E' \iff \text{there exists } \sigma \in \Gal(k/\Q) \text{ such that } E^\sigma \text{ is } k\text{-isogenous to } E'.
\end{equation}

\begin{restatable}[Stable Faltings Heights and Conjugate-Isogeny Classes]{theorem}{thmfaltings}\label{thm:faltings}
\leavevmode
\begin{enumerate}
  \item \textup{(Arbitrary dimension.)} For every abelian variety $A/k$ of dimension $g \ge 1$, the numbers $\pi$ and $e^{h_F(A)}$ are algebraically independent over $k$. Moreover, $h_F(A)$ is transcendental over $\sP$, and $\log \pi$ and $h_F(A)$ are algebraically independent over $F_{\one}$. If $K \subset k$ is any number field of degree $d = [K:\Q]$ over which $A$ has semistable reduction, then $Z_A := e^{-2d h_F(A)} \in P$ satisfies $\vdeg(Z_A) = 2gd + 1$.
  \item \textup{(Complete classification for elliptic curves.)} Let $E_1,\dots,E_m$ ($m \ge 0$) be elliptic curves over $k$, and let $a$ be the number of distinct $\sim$-equivalence classes represented among them. Then
  \begin{equation}\label{eq:faltings-trdeg}
    \trdeg_k k\bigl(\pi, e^{h_F(E_1)},\dots,e^{h_F(E_m)}\bigr)
    = \trdeg_{F_{\one}} F_{\one}\bigl(\log\pi, h_F(E_1),\dots,h_F(E_m)\bigr)
    = 1 + a.
  \end{equation}
  In particular, for any two elliptic curves $E, E'$ over $k$,
  \begin{equation}\label{eq:faltings-equiv}
    E \sim E' \iff e^{h_F(E) - h_F(E')} \in k^\times \iff h_F(E) - h_F(E') \in \sP.
  \end{equation}
\end{enumerate}
\end{restatable}

Thus two elliptic curves over $\Qb$ with the same stable Faltings height must lie in the same conjugate-isogeny class (conversely, conjugate-isogenous curves have Faltings height difference in $\cL = \log(k^\times)$, indeed a rational linear combination of logarithms of positive integers).

\paragraph{Effective decidability.}
Combining \Cref{thm:main,thm:nonperiod,thm:cm,thm:minpi} with Goel's algorithm for polynomial relation ideals among Kontsevich--Zagier periods~\cite[Theorems~1.2 and~7.3, Proposition~8.1]{Goe26KZ} makes every structural invariant in this paper effectively computable---without needing to compute Mordell--Weil bases, finite-place height corrections, or Mumford--Tate groups.

\begin{restatable}[Effective Decision Procedures]{theorem}{thmalgo}\label{thm:algo}
Given explicit projective equations, group laws, origins, algebraic points $P_i \in A_i(k)$, and symmetric rational line bundles $L_i$ (specified by algebraic transition functions on finite open covers) for finitely many positive-dimensional abelian varieties $A_i/k$, there exist terminating algorithms to compute:
\begin{enumerate}
  \item the exact integer linear relation lattice $\Lambda$ of the canonical heights $y_1,\dots,y_m$, the full polynomial relation ideal of $(y_1,\dots,y_m)$ over $k$, the joint Laurent relation ideal of $(y_1,\dots,y_m, e^{y_1},\dots,e^{y_m})$, and the relation ideal of any tuple of height pairings or subgroup regulators;
  \item the exact sign ($<0$, $=0$, or $>0$) of any real algebraic polynomial in $y_1,\dots,y_m$ and $e^{y_1},\dots,e^{y_m}$;
  \item a $\Q$-basis of the allowed CM subspace $\sL$, and, for any rational expression $Q$ over $k$ in $\pi$, $y_1,\dots,y_m$, and $e^{y_1},\dots,e^{y_m}$, whether its denominator is nonzero, whether its value lies in $\Frac(P)$, $P^*$, or $P$, and when it lies in $P^* \setminus \{0\}$, the exact minimal integer $n \ge 0$ with $\pi^n Q \in P$ and the exact volume degree $\vdeg(\pi^n |Q|)$ in the real case.
\end{enumerate}
\end{restatable}

\subsection{Related Work and Priority Boundaries}\label{subsec:related}

To situate our results accurately within both the classical literature and the December~2026 wave of arithmetic tensor geometry preprints, we summarize the main lines of prior and contemporaneous work; \Cref{tab:comparison} compares scopes directly.

\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{2.2cm}>{\raggedright\arraybackslash}p{2.3cm}>{\raggedright\arraybackslash}p{2.6cm}>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Work} & \textbf{Setting} & \textbf{Relations / Exponentials} & \textbf{Periods / Volumes} & \textbf{Additional Scope} \\
\midrule
Bertrand~\cite{Ber94,Ber17} & $A/\Q$, $A/K$, $E/\Qb$ & Formulated 1994 conj., real place, Conj.~(b) & --- & Proved geometry $\Rightarrow$ orthogonality; noted $1$-motive link for Conj.~(b) \\
Silverman~\cite{Sil13,Sil18,Sil24} & $A/K$ general & Posed Supp.~5.7, Q.~5.8, regulator Q. & --- & Classical height machine and quadraticity \\
Geiger~\cite{Gei26} & Elliptic $E/\Q$, $P_i \in E(\Q)$ & Full ideal of $(\tau,\Omega,Y)$; single $\exp f(Y)$; Serre Q.; CM refutation of Q.~5.8 & $P, P^*, \Frac(P)$ classification; $\vdeg(\Omega\det Y)=r+2$; CM $\pi$-power & Single analytic-rank-$1$ $L'(E,1)$ volume degree~$3$; uses~\cite[Thm.~7.3]{OAI26Mon} \\
Tanaka~\cite{Tan26} & Elliptic $W/\Q$, non-integral $j$ & Transcendence of $\hhat_W(P)$ and $\Reg_{\mathrm{BSD}}(W,P)$ & --- & Uses Tate/V\'elu/Jacobi theta and Lean curve-period library of~\cite{OAI26EZP} \\
Fan--Wan~\cite{FW26} & Elliptic $E/K$, good ord.\ $p$ & Nondegeneracy of $p$-adic Schneider height & --- & $p$-adic parallel (non-archimedean height) \\
\textbf{This paper} & \textbf{Arbitrary $A_i/K$, dim $g \ge 1$, any $L_i$} & \textbf{All relations over $F_0$; joint $\exp$ ($\trdeg = 2r$); Bertrand (all 3); non-CM Q.~5.8 counterexample} & \textbf{Exact $P, P^*, \Frac(P)$ intersections; CM criterion; $D(p)$, $D_{\mathcal{R}}$, $\vdeg(\Omega_T R)$} & \textbf{Stable Faltings height classification (\Cref{thm:faltings}); effective algorithms (\Cref{thm:algo})} \\
\bottomrule
\end{tabularx}
\caption{Scope comparison with classical problem sources and contemporaneous December~2026 preprints on canonical heights and regulators.}
\label{tab:comparison}
\end{table}

\paragraph{Upstream arithmetic tensor geometry and period theorems.}
Our proofs rely directly on published or publicly posted theorems with written proofs from December~2026, without re-proving their foundational machinery.
Specifically, we cite Goel's Hodge-theoretic period comparison theorem~\cite[Theorem~5.2(4)]{Goe26KZ} (which deduces $\overline{\{c\}}^{k\text{-}\Zar}_{\C} = c \cdot \MT(H^*(X,Y)\oplus \Q(1))_{\C}$ for arbitrary algebraic pairs over $k$ from OpenAI's finite-precision comparison theorem~\cite[Theorem~7.6]{OAI26EZP}), Goel's effective Gr\"obner-basis algorithm for Kontsevich--Zagier period relations~\cite[Theorems~1.2 and~7.3, Proposition~8.1]{Goe26KZ}, Long and Le~Blanc's relative Schanuel theorems~\cite[Theorems~1.1 and~8.2]{LL26Rel} (which build on~\cite{OAI26Mon,OAI26MT,OAI26Sch}), Long and Le~Blanc's $1$-motive period theorem~\cite[Theorem~A and Proposition~5.2]{LL26One} (which provides a narrower alternative input for the $k$-coefficient height statement using~\cite[Theorem~7.3]{OAI26Mon} and~\cite[Theorem~1.2]{OAI26MT}), and the semialgebraic volume integral representation of~\cite[Proposition~2.1]{Twi26} (following Wan~\cite{Wan11} and Viu-Sos~\cite{VS15}).

\paragraph{Elliptic canonical heights and regulators over $\Q$.}
Geiger~\cite{Gei26} (December~15, 2026) pioneered the use of OpenAI's period orbit bound~\cite[Theorem~7.3]{OAI26Mon} to study elliptic regulators over $\Q$.
For $r$ independent rational points $P_1,\dots,P_r \in E(\Q)$ on a single elliptic curve $E/\Q$ with real period $\Omega$, Geiger proved that $\Omega \det Y \in P$ has exact volume degree $r+2$, that $\det Y \notin P$, that $\det Y \in P^*$ if and only if $E$ has CM, and gave a complete classification of $P \cap \acl(k(\tau, \Omega, y_{ij}))$ and $P^* \cap \acl(k(\tau, \Omega, y_{ij}))$ via the rank-one polynomial test $d_1(f) = \deg_T f(X + T zz^{\mathsf{t}})$ (\cite[Theorems~A and~B]{Gei26}).
In~\cite[\S15]{Gei26}, Geiger also resolved Serre's orthogonality question for $E(\Q)$, deduced transcendence of $f(Y)$ and $\exp(f(Y))$ for single nonconstant $f$, and gave the CM counterexample $E : y^2 = x^3 - 25x$, $P = (-4,6)$, $[i]P = (4,6i)$ refuting the literal $\Z$-independence statement of Silverman~\cite[Question~5.8]{Sil24}.
Geiger explicitly noted that his methods did not address joint algebraic independence of exponentials or base change to general algebraic points.
Independently, Tanaka~\cite{Tan26} proved transcendence over $\Q$ of $\hhat_W(P)$ and arbitrary-rank regulators $\Reg_{\mathrm{BSD}}(W, P)$ for rational points on elliptic curves $W/\Q$ with at least one prime of (potentially) multiplicative reduction ($|j(W)|_p > 1$), using an explicit Tate-curve and Bashmakov--Sah argument paired with the Lean-formalized curve-cover stability theorems of~\cite{OAI26EZP}.

Our work extends beyond elliptic curves over $\Q$ in every direction: arbitrary abelian dimension $g \ge 1$, arbitrary number fields $K$ (where Galois conjugates across embeddings create genuinely new height relations, illustrated unconditionally by our non-CM example in \Cref{thm:silverman}(iv)), general symmetric and non-symmetric line bundles across multiple varieties, joint algebraic independence with exponentials ($\trdeg = 2r$), Bertrand's 1994 conjecture and single real-place question, the Galois-descent and dual-path proof of the CM $\pi$-power criterion in arbitrary dimension, effective decision procedures, and the stable Faltings height classification (\Cref{thm:faltings}).
Other contemporaneous December~2026 period papers---such as Goel's \emph{Non-periods}~\cite{Goe26NP} ($1/\pi \notin P$ and modular periods), Zhang--Yang~\cite{ZY26} (Gamma values), Liang~\cite{Lia26} (multiple polylogarithms), Zhou~\cite{Zho26} (Hurwitz zeta values), and Fan--Wan~\cite{FW26} ($p$-adic Schneider heights)---treat distinct invariants and do not overlap with canonical heights or stable Faltings heights.

\subsection{Organization and Companion Outlook}\label{subsec:org}

In \Cref{sec:overview}, we present a self-contained technical overview explaining the obstructions to naive approaches and the four main mechanisms driving our proofs, accompanied by architectural diagrams (\Cref{fig:roadmap,fig:filtration}).
In \Cref{sec:prelim}, we fix height and Hodge conventions and state the exact upstream theorems we cite.
\Cref{sec:main-relations} proves \Cref{thm:main} (the height ideal and transcendence degree over $F_0$), together with an interface corollary for algebraically projected heights (\Cref{cor:projection-interface}) designed for applications to Heegner points and central $L$-derivatives.
\Cref{sec:bertrand-silverman} derives \Cref{thm:bertrand}, parts~(i)--(iii) of \Cref{thm:silverman}, and the exponential part of \Cref{thm:main} (with \Cref{thm:silverman}(iv) verified explicitly in \Cref{subsec:witness-noncm}).
\Cref{sec:periods-volumes} proves the non-periodicity and $\vdeg(\Omega_T R)$ assertions of \Cref{thm:nonperiod}, while \Cref{sec:cm-extended} proves the $P^*$-intersection and CM criterion of \Cref{thm:cm} and completes \Cref{thm:nonperiod}(i).
\Cref{sec:min-pi-power} establishes the dual-path degree reduction and proves \Cref{thm:minpi}.
\Cref{sec:faltings} proves the stable Faltings height classification (\Cref{thm:faltings}).
\Cref{sec:algorithms} develops the effective decision procedures of \Cref{thm:algo} and verifies our two explicit arithmetic witnesses (the non-CM conjugate counterexample and a rank-$2$ CM denominator-degree witness), accompanied by reproducible Python scripts.
Finally, \Cref{sec:concluding} discusses methodological boundaries, the clean interface to a companion paper on joint algebraic independence and volume degrees of modular central $L$-derivatives (which applies \Cref{thm:main}, \Cref{cor:projection-interface}, \Cref{sec:periods-volumes}, and \Cref{thm:faltings} via the Gross--Zagier formula~\cite{GZ86} without being absorbed here), and open problems.

\section{Technical Overview}\label{sec:overview}

Before turning to formal definitions and proofs, we outline the main obstructions to studying algebraic relations among canonical heights and the four mechanisms by which we overcome them.
\Cref{fig:roadmap} summarizes the logical dependencies across the paper.

\begin{figure}[htbp]
  \centering
  \resizebox{\linewidth}{!}{%
  \begin{tikzpicture}[
    box/.style={draw, rounded corners=3.5pt, align=center, inner sep=5.5pt, font=\small, minimum width=3.9cm},
    up/.style={box, fill=SoftSlate, draw=DarkBlue!70, minimum width=4.1cm},
    core/.style={box, fill=SoftBlue, draw=DarkBlue, thick, minimum width=5.4cm},
    app/.style={box, fill=SoftGreen, draw=ForestGreen!80, minimum width=4.2cm},
    fal/.style={box, fill=SoftAmber, draw=DarkRed!80, minimum width=4.4cm},
    arr/.style={-{Latex[length=2.2mm]}, thick, color=black!75, rounded corners=6pt}
  ]
    \node[up] (goel) at (0, 0) {Comparison Torsor\\ \cite[Thm.~5.2(4)]{Goe26KZ}, \cite[Thm.~7.6]{OAI26EZP}};
    \node[up] (ll)   at (5.8, 0) {Relative Schanuel\\ \cite[Thms.~1.1, 8.2]{LL26Rel}};
    \node[up] (vol)  at (11.4, 0) {Semialgebraic Volumes\\ \cite[Prop.~2.1]{Twi26}};

    \node[core] (main) at (2.2, -2.45) {\textbf{Core Height Relations (\Cref{sec:main-relations})}\\ Weil restriction + real normalization\\ + central $1$-motive commutators (\Cref{thm:main})};
    \node[fal]  (falt) at (11.2, -2.45) {\textbf{Stable Faltings Heights (\Cref{sec:faltings})}\\ $\MT$ splitting ($G^{\mathrm{der}} \times Z_1$),\\ $\sim$-classes (\Cref{thm:faltings})};

    \node[app] (bs) at (0, -5.55) {\textbf{Heights \& Exponentials}\\ (\Cref{sec:bertrand-silverman})\\ Bertrand, Silverman,\\ regulators (\Cref{thm:bertrand,thm:silverman})};
    \node[app] (pv) at (5.7, -5.55) {\textbf{Periods \& Volumes}\\ (\Cref{sec:periods-volumes})\\ $a(t)$-poles, Nash arcs,\\ $\vdeg(\Omega_T R)$ (\Cref{thm:nonperiod})};
    \node[app] (cm) at (11.2, -5.55) {\textbf{$P^*$ \& CM Criterion}\\ (\Cref{sec:cm-extended})\\ $U_{ux} D_s$ probes, de~Rham\\ Galois descent (\Cref{thm:cm})};

    \node[app] (algo)  at (0, -8.35) {\textbf{Effective Algorithms}\\ (\Cref{sec:algorithms})\\ $W$-iteration, Goel Gr\"obner,\\ witnesses (\Cref{thm:algo})};
    \node[app] (minpi) at (8.45, -8.35) {\textbf{Minimal $\pi$-Power}\\ (\Cref{sec:min-pi-power})\\ Dual-path reduction,\\ $D(p)$ \& $D_{\mathcal{R}}$ (\Cref{thm:minpi})};

    \begin{pgfonlayer}{background}
      \draw[arr] (goel.south) -- ++(0,-0.45) -| ([xshift=-0.8cm]main.north);
      \draw[arr] ([xshift=1.0cm]goel.south) -- ++(0,-0.45) -| ([xshift=-1.3cm]falt.north);
      \draw[arr] ([xshift=0.6cm]ll.south) -- ++(0,-0.62) -| ([xshift=-0.4cm]falt.north);
      \draw[arr] (vol.south) -- ([xshift=0.2cm]falt.north);

      \draw[arr] ([xshift=-0.4cm]ll.south) -- (5.4,-3.85) -| ([xshift=1.1cm]bs.north);
      \draw[arr] ([xshift=0.1cm]ll.south) -- (5.9,-3.85) -| ([xshift=-1.1cm]cm.north);
      \draw[arr] ([xshift=-1.1cm]vol.south) -- ++(0,-0.78) -| (7.2,-4.05) -| ([xshift=0.9cm]pv.north);

      \draw[arr] ([xshift=-1.6cm]main.south) -- ++(0,-0.42) -| ([xshift=-0.3cm]bs.north);
      \draw[arr] ([xshift=0.5cm]main.south) -- ++(0,-0.42) -| ([xshift=-0.6cm]pv.north);
      \draw[arr] ([xshift=1.8cm]main.south) -- ++(0,-0.55) -| ([xshift=-0.2cm]cm.north);

      \draw[arr] (pv.east) -- (cm.west);
      \draw[arr] (bs.south) -- (algo.north);
      \draw[arr] ([xshift=0.5cm]pv.south) -- ++(0,-0.48) -| ([xshift=-0.9cm]minpi.north);
      \draw[arr] (cm.south) -- ++(0,-0.48) -| ([xshift=0.9cm]minpi.north);
      \draw[arr] (minpi.west) -- (algo.east);

      \draw[arr] (goel.west) -- ++(-0.65,0) |- (algo.west);
    \end{pgfonlayer}
  \end{tikzpicture}%
  }%
  \caption{Dependency architecture of the paper. Upstream arithmetic tensor geometry inputs (top) feed into the core $1$-motive commutator theorem (\Cref{sec:main-relations}) and the independent pure Mumford--Tate splitting for stable Faltings heights (\Cref{sec:faltings}); the core theorem powers the height applications (\Cref{sec:bertrand-silverman}), period-ring and volume theory (\Cref{sec:periods-volumes,sec:cm-extended,sec:min-pi-power}), and effective decision procedures (\Cref{sec:algorithms}).}
  \label{fig:roadmap}
\end{figure}

\subsection{Why Naive Approaches Stall}\label{subsec:barriers}

Four distinct obstructions prevent a naive application of period conjectures to canonical heights.

\begin{enumerate}
  \item \emph{Hidden relations across Galois conjugates.} Over a number field $K \neq \Q$, an abelian variety $A/K$ and points $P_1,\dots,P_m \in A(K)$ cannot be analyzed at a single complex embedding $\sigma : K \hookrightarrow \C$. As our non-CM counterexample in \Cref{thm:silverman}(iv) shows, two $\Z$-linearly independent points $R, S \in E(\Q(\sqrt{7}))$ on a non-CM elliptic curve can be Galois conjugates and therefore have identical canonical heights, because the global canonical height sums over \emph{all} archimedean places simultaneously; thus relations are governed by the $\Q$-model $\Res_{K/\Q} A$ rather than by a single complex embedding $A_\C$.
  \item \emph{Non-holomorphic real parts and finite-place corrections.} A local archimedean height involves the real part of an elliptic or abelian third-kind integral, and the global height adds rational multiples of $\log p$ from finitely many primes of bad reduction. Naive transcendence degree bounds on periods of $1$-motives do not distinguish the central height coordinate from quasi-periods, real periods, or $\log p$, nor do they preserve real parts along a complex algebraic comparison orbit.
  \item \emph{Algebraic cancellations in regulators and period denominators.} Even knowing that individual heights are transcendental does not prevent a determinant $\det(\langle P_i, P_j \rangle_L)$ from collapsing to an algebraic number when endomorphisms or Galois conjugates impose linear dependencies among the matrix entries. Similarly, while $\Omega_A R \in P$, clearing denominators using $\pi$ instead of $\Omega_A$ triggers delicate cancellations: on a CM elliptic curve of rank $2$, the product $\hhat(P)\hhat(Q)$ requires $\pi^2$ to land in $P$, whereas the regulator $\hhat(P)\hhat(Q) - \langle P, Q \rangle^2$ requires only a single factor of $\pi$.
  \item \emph{Volume-degree inflation from naive period multiplication.} Even after proving that a CM height polynomial $p(y)$ belongs to $P^* = P[\tau^{-1}]$, expressing $\tau^n p(y)$ as a polynomial in ordinary periods only bounds its volume degree by multiplying the individual integral dimensions, which overcounts by an entire factor of $2$ unless the apparent quadratic de~Rham terms are reduced back to linear $1$-form integrals.
\end{enumerate}

\subsection{Four Core Mechanisms}\label{subsec:mechanisms}

\paragraph{Mechanism 1: Weil-restriction real normalization and central $1$-motive commutators (\Cref{sec:main-relations}).}
To capture all conjugate symmetries simultaneously, we pass to $T = \Res_{K/\Q} \prod_i A_i$ and the single rational point $x \in T(\Q)$, descending each conjugate-averaged line bundle $D_i$ to $\Q$ via rigidification at the origin.
After clearing the finite component group of $\overline{\Z x}^{\Zar}$ by an integer multiple $b = Nx \in B(\Q)$, the problem reduces to a single abelian variety $B/\Q$, a single Zariski-dense point $b \in B(\Q)$, and $\NS(B)_{\Q}$-independent symmetric $\Q$-line bundles $L_1,\dots,L_r$.

For each $i$, let $Q_i = \phi_{L_i}(b) \in B^\vee(\Q)$ classify a semiabelian extension $1 \to \G_m \to G_i \to B \to 0$, and pick $s_i \in G_i(\Q)$ above $b$.
Over $\R$, the $\kappa$-invariant subspace $H_1(B(\C),\Q)^{\kappa=+1}$ (where $\kappa$ is topological complex conjugation) has a unique $\kappa$-invariant lift into $H_1(G_i(\C),\Q)$ because $\kappa = -1$ on $\Q(1)$.
Averaging a path from $1$ to $s_i$ with its complex conjugate expresses the exact real local height $\lambda_{i,\infty}(s_i) = m_i - q_i \Omega^{-1} u$ as a rational function of \emph{actual Betti--de~Rham periods} (with no complex conjugation left outside the integral), yielding
\[
  2\hhat_{L_i}(b) = -m_i + q_i \Omega^{-1} u - \sum_{p<\infty} \lambda_{i,p}(s_i).
\]
Now form the $1$-motives $\cM_i = [\Z \xrightarrow{1 \mapsto s_i} G_i]$ with Betti realizations $M_i = H_1(G_i, \{1, s_i\}; \Q)$ (\Cref{fig:filtration}).
Because $b$ generates a Zariski-dense subgroup of $B$, the weight-$(-1)$ graded piece $\mathfrak{u}_{\C,-1}$ of the unipotent radical of the joint Mumford--Tate group surjects onto $V_{\C} = H_1(B,\C)$ on $N = H_1(B, \{0, b\})$.
By Cartier duality, the pairing $N \otimes H_1(G_i) \to \Q(1)$ forces any lift $X_x \in \mathfrak{u}_{\C,-1}$ of $x \in V_{\C}$ to act on the lower step $V_{\C} \to \C(1)$ as $\epsilon \psi_i(x, -)$, where $\psi_i = c_1(L_i) \in \bigwedge^2 V^\vee$.
Consequently, the commutator $[X_x, X_y]$ acts on $M_i$ purely from weight $0$ to weight $-2$ by $1 \mapsto 2\epsilon \psi_i(x, y) T_i$.
Since $\psi_1,\dots,\psi_r$ are linearly independent alternating forms, varying $x \wedge y$ produces central unipotent group elements $C_w$ ($w \in \C^r$) that translate $(y_1,\dots,y_r) \mapsto (y_1 + w_1,\dots,y_r + w_r)$ \emph{independently} while fixing $\Omega$, $q_i$, $u$, all finite-place logarithms $\log p$, and every period in $F_0$ (pure objects have trivial unipotent action; two-weight objects are killed by products of two weight-lowering operators; even-weight objects are killed by odd-weight operators $X_x$).
Applying Goel's comparison-torsor theorem~\cite[Theorem~5.2(4)]{Goe26KZ} forces any putative polynomial relation over $F_0$ to vanish identically on $\C^r$, proving \Cref{thm:main}.

\begin{figure}[htbp]
  \centering
  \resizebox{\linewidth}{!}{%
  \begin{tikzpicture}[
    node distance=1.4cm and 3.4cm,
    wt/.style={draw, rounded corners=3.5pt, minimum width=2.8cm, minimum height=0.95cm, align=center, font=\small, inner sep=5pt},
    arr/.style={-{Latex[length=2.3mm]}, thick}
  ]
    \node[wt, fill=SoftBlue] (w0) {$\gr^W_0 M_i = \Q(0)$\\ \footnotesize type $(0,0)$, $a(t)=1$};
    \node[wt, fill=SoftGreen, right=2.6cm of w0] (w1) {$\gr^W_{-1} M_i = V = H_1(B)$\\ \footnotesize $W \oplus \overline{W}$, $a(t)=(t,1)$};
    \node[wt, fill=SoftAmber, right=3.5cm of w1] (w2) {$\gr^W_{-2} M_i = \Q(1)$\\ \footnotesize type $(-1,-1)$, $a(t)=t$};

    \draw[arr, color=DarkBlue] (w0) -- node[above, yshift=2pt, font=\footnotesize] {$X_x : 1 \mapsto x$} (w1);
    \draw[arr, color=DarkBlue] (w1) -- node[above, yshift=2pt, font=\footnotesize] {$X_y : v \mapsto \epsilon\psi_i(y,v) T_i$} (w2);
    \draw[arr, color=DarkRed, bend right=22] (w0.south) to node[below, yshift=-2pt, font=\footnotesize] {$[X_x, X_y] : 1 \mapsto 2\epsilon \psi_i(x,y) T_i$ (kills all of $F_0$, shifts $m_i$ independently)} (w2.south);
    \draw[arr, color=ForestGreen, loop above, looseness=6] (w1) to node[above, yshift=1pt, font=\footnotesize] {$D_s = \exp(s\widetilde{E})$ probes $\Hom(\overline{W}, W)$} (w1);
  \end{tikzpicture}%
  }%
  \caption{Action of the three Hodge-theoretic operators on the weight filtration of the $1$-motive realization $M_i = H_1(G_i, \{1, s_i\}; \Q)$. The central commutators $[X_x, X_y]$ establish algebraic independence over $F_0$; the Hodge cocharacter $a(t)$ produces poles $t^{-1}\epsilon\pi i R_i(x)$ excluding $P$; and the in-group $(-1,1)$-deformations $D_s$ isolate the CM subspace $\sL$ inside $P^*$.}
  \label{fig:filtration}
\end{figure}

\paragraph{Mechanism 2: Cocharacter poles, in-group $(-1,1)$-probes, and de~Rham Galois descent (\Cref{sec:periods-volumes,sec:cm-extended}).}
To test whether a height expression belongs to $P$ or $P^*$, we probe the comparison orbit along two complementary $1$-parameter families.
First, the Deligne Hodge cocharacter $a(t)$ (acting on $I^{p,q}$ of homology as $t^{-p}$) turns every $m$-dimensional semialgebraic volume into a polynomial in $t$ of degree at most $m-1$ with no pole at $t = 0$.
Composing $a(t)$ with $U_x = \exp(X_x)$ ($x \in W = V^{-1,0}$) keeps $\Omega(t) = t\Omega$ while sending $u(0) = \omega(x)$ and $q_i(0)_j = \epsilon \tau \psi_i(x, a_j^{0,-1})$.
The identity $\sum_j (\Omega^{-1}\omega(x))_j a_j^{0,-1} = \kappa x$ yields the exact Laurent pole
\[
  y_i(U_x a(t)) = t^{-1} \epsilon \pi i\, R_i(x) + O(1), \qquad R_i(x) = \psi_i(x, \kappa x).
\]
Because the central translations $C_w$ force any $z \in P \cap \acl(k(y))$ to be a polynomial $p(y) \in k[Y]$ (via finite $\Aut(\C/k)$-orbits), the absence of a $t^{-1}$-pole along $C_w U_x a(t)$ kills every partial derivative of the top homogeneous part of $p$, proving $P \cap \acl(\cH) = k$.

Second, $a(t)$ also scales $\tau = 2\pi i \mapsto t\tau$, so it cannot rule out membership in $P^* = P[\tau^{-1}]$.
We therefore probe \emph{inside} the pure Mumford--Tate group $G = \MT(V)$ using elements $E \in \mathfrak{n} = \Lie(G)_{\C} \cap \Hom(\overline{W}, W)$, which have zero similitude derivative and hence lift to nilpotent elements $\widetilde{E}$ whose exponentials $D_s = \exp(s\widetilde{E})$ fix $\tau$.
On the real structure $j = \kappa\rho$ preserving $W$, the operator $T = E\kappa|_W$ is self-adjoint for the positive-definite form $b_0(x,y) = \pm i\psi(x, \kappa y)$, so $T$ diagonalizes orthogonally.
Along $U_{ux} D_s$, the period matrix becomes $\Omega(s) = \omega(I + sT)A$, creating a pole at $s = -1/\mu$ for every nonzero eigenvalue $\mu$ of $T$ in the $[u^2]$-coefficient $b_0(f_c x, (I+sT)^{-1} x)$ of $c \cdot y$.
Regularity of $P^*$-elements forces $f_c \mathfrak{n} = 0$, defining the allowed subspace $\sL$.
Conversely, when $c \in \sL$, the pure group $G$ stabilizes both $\im(f_c) \cap W$ and $\im(f_c) \cap \overline{W}$, making the restricted period matrix $\Omega(h)|_{(\im f_c)^+}$ invertible on the entire comparison torsor; faithful flatness descends regularity to $k$, and block determinants in $k^\times \tau^{\Z}$ place $c \cdot y$ in $P^*$.
Crucially, rewriting $f_c \Pi_0 \in \End_{G_\C}(V_\C)$ as a linear system on algebraic de~Rham homology $H_{1,\dR}(B/\Q)$ and geometric endomorphisms $\End^0_k(B)$ proves $\Gal(k/\Q)$-stability of $\sL$, descending $\sL$ to a $\Q$-basis whose directions project onto CM-type abelian subvarieties.

\paragraph{Mechanism 3: Dual-path degree reduction and Schur-complement Nash volumes (\Cref{sec:periods-volumes,sec:min-pi-power}).}
For the volume degree of $\Omega_A R$, the Schur complement identity
\[
  (-2)^r \det \Omega \det Y = \det\begin{pmatrix} M & Q \\ U & \Omega \end{pmatrix}
\]
expresses $\Omega_A R$ as a sum of products of $g+r$ one-form integrals; replacing homology chains by piecewise Nash arcs in \'etale coordinate balls and averaging on a fine regular grid yields a positive semialgebraic integrand on $[0,1]^{g+r}$ whose hypograph has volume $\Omega_A R$ in $\R^{g+r+1}$, matching the $a(t)$-degree lower bound $g+r+1$.

For CM polynomials $\pi^n p(y)$ in \Cref{thm:minpi}, obtaining the sharp volume degree $n + d + 1$ requires decomposing each height as
\[
  y_i = Z_i + \nu \tau^{-1} R_i(\xi)
\]
where $Z_i$ and the Betti coordinates of $\xi = \tau \omega^{-1} u \in W$ all lie in the space $S$ of $k$-linear combinations of $1$-form integrals on smooth varieties.
A direct Cartier-pairing expansion leaves an apparent quadratic term $\psi_{\dR}(\eta, (f_i \Pi_W)_{\dR} \eta)$ with $\eta = C_N \delta - d_0 \in V_{\dR} \otimes \C$.
Our key reduction (\Cref{lem:dual-path-reduction}) expresses $\psi_{\dR}(a_{\dR} \eta, \eta)$ for any geometric endomorphism $a \in \End_k(B)$ as a \emph{linear} combination of $1$-form periods in $S$ by choosing a point above $(ab, \lambda b)$ in the Poincar\'e $\G_m$-torsor, forming the resulting pair of Cartier-dual $1$-motives $\cM, \cM'$, and evaluating their de~Rham pairing on the $W_{-1}$-vectors $C_M \gamma - d_a$ and $C_{M'} \gamma' - d'_a$.
This single reduction simultaneously proves sufficiency of $n \ge D(p)$ and the sharp volume bound $n + d + 1$.

\paragraph{Mechanism 4: Conjugate-isogeny Mumford--Tate splitting for stable Faltings heights (\Cref{sec:faltings}).}
For an abelian variety $A$ with semistable reduction over $K$ of degree $d$, Milne's fundamental-domain formula expresses $Z_A = e^{-2d h_F(A)}$ as $I^{-2} \prod_{\sigma : K \hookrightarrow \C} \cA_\sigma(m)$.
Writing the complex-conjugate period row $\overline{P_\sigma}$ as holomorphic periods on $A^{\bar\sigma}$ along the conjugate cycle $\kappa_\sigma$ turns $Z_A$ into a polynomial in pure abelian periods.
For a collection of elliptic curves $E_1,\dots,E_m$, conjugate-isogenous curves share $Z_E$ up to $\Q_{>0}^\times$, whereas distinct $\sim$-equivalence classes use pairwise disjoint sets of geometric isogeny classes.
In the joint pure Mumford--Tate group $G$, the derived group $G^{\mathrm{der}}$ surjects onto $\prod \SL_2$ over all distinct non-CM geometric isogeny blocks, while the connected central kernel $Z_1 = (Z(G)^\circ \cap \ker \chi_{\mathrm{T}})^\circ$ surjects onto the product $\prod T^1_{K_j}$ of norm-one tori over all distinct CM imaginary quadratic fields $K_j$ (whose quadratic Galois characters are pairwise non-isomorphic).
Each factor fixes $\pi$ and all other classes while varying its own $Z_{E_i}$ nonconstantly---even when $E^\sigma$ is geometrically isogenous to $E^{\bar\sigma}$ (for non-CM curves, $L^{-1}\kappa_\sigma$ is anti-Hodge and hence non-scalar, yielding a vanishing specialization; for CM curves, every holomorphic isogeny preserves $V^{-1,0}$, so both rows of $\cA_\sigma(m)$ scale by $z$ rather than cancelling, multiplying $Z_{E_i}$ by $z^{2d}$).
Combining this pure-period independence with Long and Le~Blanc's relative Schanuel theorems~\cite[Theorems~1.1 and~8.2]{LL26Rel} proves \Cref{thm:faltings}.

\section{Preliminaries and Upstream Inputs}\label{sec:prelim}

In this section we establish conventions that remain in force throughout the paper and recall the exact external theorems that we cite.
Throughout, $k := \Qb \subset \C$ denotes the algebraic closure of $\Q$ inside $\C$, $\Ralg := k \cap \R$ the field of real algebraic numbers, $\tau := 2\pi i$, and $\acl(F)$ the algebraic closure inside $\C$ of a subfield $F \subseteq \C$.

\subsection{Canonical Heights and the Poincar\'e Bundle}\label{subsec:heights}

Let $A$ be an abelian variety over a number field $K \subset k$.
For each place $v$ of $K$, let $|\cdot|_v$ be the standard normalized absolute value on $K_v$ satisfying the product formula $\prod_v |\alpha|_v^{n_v} = 1$ for all $\alpha \in K^\times$, where $n_v = [K_v : \Q_v]$.
We use the \emph{absolute logarithmic Weil height} $h_L : A(k) \to \R$ attached to a line bundle $L \in \Pic(A_k)$ (defined up to $O(1)$) and its \emph{canonical N\'eron--Tate height} $\hhat_L : A(k) \to \R$ (see~\cite[\S\S4--5]{Sil24} and~\cite[\S9]{BG06}).
Recall that for any $L \in \Pic(A_k) \otimes \Q$, writing $L = L_+ + L_-$ with $L_+ = \frac{1}{2}(L + [-1]^* L)$ symmetric ($[-1]^* L_+ = L_+$) and $L_- = \frac{1}{2}(L - [-1]^* L) \in \Pic^0(A_k)\otimes \Q$ anti-symmetric ($[-1]^* L_- = -L_-$), the canonical height is
\[
  \hhat_L(P) = \hhat_{L_+}(P) + \hhat_{L_-}(P),
  \qquad
  \hhat_{L_+}(P) = \lim_{n \to \infty} 4^{-n} h_{L_+}(2^n P),
  \qquad
  \hhat_{L_-}(P) = \lim_{n \to \infty} 2^{-n} h_{L_-}(2^n P).
\]
Here $\Pic(A)$ and $\NS(A) := \Pic(A)/\Pic^0(A)$ denote $K$-rational classes (with canonical injections $c_1 : \NS(A)_{\Q} \hookrightarrow \NS(A_k)_{\Q} \hookrightarrow H^2(A(\C), \Q)$), and we write line bundle operations additively when working in $\Pic(A)_{\Q} := \Pic(A) \otimes_{\Z} \Q$ or $\NS(A)_{\Q} := \NS(A) \otimes_{\Z} \Q$.
The canonical height is $\Q$-linear in $L$, functorial under morphisms of abelian varieties ($\hhat_{f^* L}(P) = \hhat_L(f(P))$), and invariant under $\Gal(k/\Q)$: $\hhat_{L^\sigma}(P^\sigma) = \hhat_L(P)$ for every $\sigma \in \Gal(k/\Q)$.
For symmetric $L$, $\hhat_L$ is a quadratic form on $A(k)$ with associated symmetric bilinear \emph{N\'eron--Tate pairing}
\begin{equation}\label{eq:nt-pairing}
  \langle P, Q \rangle_L := \frac{1}{2}\bigl(\hhat_L(P + Q) - \hhat_L(P) - \hhat_L(Q)\bigr).
\end{equation}
When $L$ is symmetric and ample, $\hhat_L$ is positive definite on $(A(K)/A(K)_{\tors}) \otimes_{\Z} \R$~\cite[Theorem~5.4]{Sil24}.
For points $P_1,\dots,P_m \in A(K)$, their \emph{N\'eron--Tate regulator} with respect to $L$ is
\[
  \Reg_L(P_1,\dots,P_m) := \det\bigl(\langle P_i, P_j \rangle_L\bigr)_{1 \le i,j \le m},
\]
with the empty determinant taken to be $1$ when $m = 0$.

For any $L \in \Pic(A)$, let $t_y : A \to A$ denote translation $z \mapsto z + y$, and let $\phi_L : A \to A^\vee = \Pic^0(A)$ be the standard homomorphism
\[
  \phi_L(y) := t_y^* L \otimes L^{-1}.
\]
Let $\cP$ on $A \times A^\vee$ be the normalized Poincar\'e bundle, rigidified trivially along $\{0\} \times A^\vee$ and $A \times \{0\}$, characterized by $\cP|_{A \times \{\xi\}} \simeq \xi$ for every $\xi \in A^\vee$.
Then $[-1]^*_{A \times A^\vee} \cP \simeq \cP$ (so $\cP$ is symmetric on $A \times A^\vee$), and for every $L \in \Pic(A)$ the seesaw principle gives
\[
  (1 \times \phi_L)^* \cP \simeq \mu^* L \otimes p_1^* L^{-1} \otimes p_2^* L^{-1}
\]
on $A \times A$, where $\mu(z_1, z_2) = z_1 + z_2$.
Evaluating canonical heights at $(P, Q) \in (A \times A)(k)$ yields (for symmetric $L$)
\begin{equation}\label{eq:poincare-height-id}
  \hhat_{\cP}(P, \phi_L(Q)) = \hhat_L(P + Q) - \hhat_L(P) - \hhat_L(Q) = 2\langle P, Q \rangle_L,
\end{equation}
and for any $\xi \in A^\vee(k) = \Pic^0(A_k)$, since $h_\xi(2^n P) = h_{\cP}(2^n P, \xi) + O_\xi(1) = \hhat_{\cP}(2^n P, \xi) + O_\xi(1) = 2^n \hhat_{\cP}(P, \xi) + O_\xi(1)$ (by bilinearity of $\hhat_{\cP}$), the anti-symmetric canonical height of $\xi$ at $P$ satisfies
\begin{equation}\label{eq:poincare-antisym}
  \hhat_\xi(P) = \lim_{n \to \infty} 2^{-n} h_\xi(2^n P) = \hhat_{\cP}(P, \xi).
\end{equation}
Note that choosing the opposite translation convention $t_{-y}^* L \otimes L^{-1}$ (as in~\cite{Ber17}) changes the sign of $\phi_L$ and $\hhat_{\cP}$, which has no effect on vanishing, transcendence, or relation ideals.

\subsection{Mixed Hodge Structures, Comparison Torsors, and Period Fields}\label{subsec:mhs-fields}

We use the standard framework of graded-polarizable rational mixed Hodge structures ($\mathbf{MHS}_{\Q}$) of Deligne~\cite{Del71,Del74} and Peters--Steenbrink~\cite{PS08}.
Every object $V \in \mathbf{MHS}_{\Q}$ carries a canonical functorial Deligne bigrading $V_{\C} = \bigoplus_{p,q \in \Z} I^{p,q}(V)$ compatible with direct sums, tensor products, duals, and exact sequences~\cite[Lemma~1.2.8]{Del71},~\cite[Lemma-Definition~3.4]{PS08}, satisfying
\[
  W_n V_{\C} = \bigoplus_{p+q \le n} I^{p,q}(V),
  \qquad
  F^r V_{\C} = \bigoplus_{p \ge r} I^{p,q}(V).
\]
The \emph{Mumford--Tate group} $\MT(V) \subseteq \GL(V)$ is the Tannakian automorphism group of the neutral Tannakian subcategory $\langle V \rangle^\otimes \subset \mathbf{MHS}_{\Q}$ generated by $V$ (equivalently, the smallest $\Q$-algebraic subgroup of $\GL(V)$ whose complexification contains the bigrading torus homomorphism $\mu_{\mathrm{Del}} : \G_{m,\C}^2 \to \GL(V_{\C})$ acting as $z_1^{-p} z_2^{-q}$ on $I^{p,q}(V)$; see~\cite[\S2]{And92}).
In particular, $\MT(V)_{\C}$ always contains the two commuting cocharacters
\begin{equation}\label{eq:cocharacters}
  a(t)|_{I^{p,q}} = t^{-p} \cdot \id,
  \qquad
  w(s)|_{I^{p,q}} = s^{-(p+q)} \cdot \id
  \qquad (t, s \in \C^\times).
\end{equation}
When $V$ is graded-polarizable, the pure quotient $\MT(\gr^W V)$ is reductive, and the kernel of the Tannakian surjection $\MT(V) \twoheadrightarrow \MT(\gr^W V)$ is precisely the unipotent radical $R_u(\MT(V))$, whose Lie algebra $\mathfrak{u} = \Lie(R_u(\MT(V)))$ consists of strictly weight-lowering endomorphisms.
Under conjugation by $w(s)$, $\mathfrak{u}_{\C}$ decomposes into strictly negative weight spaces $\mathfrak{u}_{\C} = \bigoplus_{n \le -1} \mathfrak{u}_{\C, n}$.

For any separated finite-type algebraic pair $(X, Y)$ over $k$ (with $Y \subseteq X$ closed), the rational cohomology $V = H^q(X, Y; \Q)$ carries a canonical graded-polarizable MHS, an algebraic de~Rham realization $V_{\dR} = H^q_{\dR}(X, Y; k)$ over $k$, and a Betti--de~Rham comparison isomorphism $c : V_B \otimes_{\Q} \C \xrightarrow{\sim} V_{\dR} \otimes_k \C$.
On dual homology $H_q(X, Y)$, the induced comparison map is $c_{\mathrm{hom}} := (c^\vee)^{-1} : H_q(X, Y; \Q) \otimes_{\Q} \C \xrightarrow{\sim} H_{q,\dR}(X, Y; k) \otimes_k \C$, so that pairing a homology class $\gamma$ with a de~Rham class $\omega$ gives $\int_\gamma \omega = \langle c_{\mathrm{hom}}(\gamma), \omega \rangle$.
When we act on the right on cohomology comparison by $g \in \MT(V)(\C)$ (replacing $c$ with $c \circ g$), the homology comparison $c_{\mathrm{hom}}$ is replaced by $c_{\mathrm{hom}} \circ \rho_{\mathrm{hom}}(g)$, where $\rho_{\mathrm{hom}}(g) = (g^\vee)^{-1}$ is the contragredient representation of $\MT(V)$ on $V^\vee = H_q(X, Y)$.
Under this convention, a product $g_1 g_2$ acts on chains via $\rho_{\mathrm{hom}}(g_1)\rho_{\mathrm{hom}}(g_2)$ ($g_2$ acts first on the chain, then $g_1$).
Notice that if $g = a(t)$ acts as $t^{-p}$ on $I^{p,q}(H^q)$, then $\rho_{\mathrm{hom}}(a(t))$ acts as $t^{-p'}$ on $I^{p', q'}(H_q)$ (where $p' = -p$), matching~\eqref{eq:cocharacters} uniformly on homology as well.

\begin{definition}[Period Rings and Coefficient Fields]\label{def:F0}
Let $P \subset \C$ denote the ring of effective Kontsevich--Zagier periods~\cite{KZ01}, $P^* := P[\tau^{-1}]$, and $\sP := \acl(\Frac(P))$.
Let $\cL := \{z \in \C : e^z \in k^\times\}$ be the $\Q$-vector space of all logarithms of nonzero algebraic numbers.
We consider three distinguished algebraically closed subfields of $\sP$:
\begin{enumerate}
  \item $F_0$ is the algebraic closure in $\C$ of the field generated by all comparison matrix entries (in rational Betti and algebraic de~Rham bases) of Betti/de~Rham-compatible subquotients of tensor constructions on cohomology of separated finite-type algebraic pairs over $k$ and Tate lines $\Q(n)$ belonging to any of the following three classes:
  \begin{enumerate}[label=\textup{(\arabic*)}]
    \item pure Hodge structures;
    \item mixed Hodge structures with $\#\{n \in \Z : \gr^W_n \neq 0\} \le 2$ (counting weight $0$ if present);
    \item mixed Hodge structures whose nonzero weight gradeds all have \emph{even} weight.
  \end{enumerate}
  \item $F_{\ev} \subseteq F_0$ is the algebraic closure in $\C$ of the field generated by comparison entries of objects in classes~(1) and~(3) only (so $F_{\ev}$ contains $\tau$, $\cL$, all pure geometric periods, and all mixed Tate periods, but not general two-weight odd-even extensions such as elliptic logarithms).
  \item $F_{\one} := \acl(k(\text{periods of Deligne } 1\text{-motives over } k,\; \mathcal{Z})) \subseteq \sP$, where $\mathcal{Z}$ is the set of convergent multiple zeta values, as in~\cite[\S1]{LL26Rel}.
\end{enumerate}
\end{definition}

By~\cite[Theorem~12.2.1]{HMS17},~\cite[Theorem~1.5(1) and Proposition~3.1]{Goe26KZ}, and~\cite[\S8.1]{LL26Rel}, every comparison entry of a separated finite-type algebraic pair over $k$ lies in $\Frac(P)$, so $F_{\ev} \subseteq F_0 \subseteq \sP$ and $F_{\one} \subseteq \sP$.
Moreover, enlarging the generating class of objects by algebraic changes of basis, tensor products, duals, matrix inversion, and compatible subquotients does not enlarge $F_0$.
Notice that $\cL \subset F_{\ev}$: for any $\alpha \in k^\times$, $\log\alpha$ is a period of the Kummer $1$-motive $[\Z \xrightarrow{1 \mapsto \alpha} \G_m]$, whose Betti realization $H_1(\G_m, \{1, \alpha\}; \Q)$ has nonzero weights $0$ and $-2$ only (both even).

\begin{definition}[Semialgebraic Volume Degree~\cite{Wan11,VS15,Twi26}]\label{def:vdeg}
For each integer $m \ge 1$, let $V_m \subset \R_{>0}$ be the set of finite positive $m$-dimensional Lebesgue volumes of semialgebraic subsets of $\R^m$ defined by polynomial inequalities over $\Ralg$.
For a real number $z > 0$, define its \emph{volume degree} to be
\[
  \vdeg(z) := \inf\{m \in \Z_{\ge 1} : z \in V_m\} \in \Z_{\ge 1} \cup \{\infty\}.
\]
In particular, $\vdeg(z) = 1$ for every $z \in \Ralg \cap \R_{>0}$ (realized by the compact interval $[0, z] \subset \R$).
\end{definition}

\subsection{Upstream Theorems Cited}\label{subsec:upstream}

We collect the exact external theorems invoked in this paper, specifying version numbers, theorem labels, and hypotheses.

\begin{theorem}[Comparison Torsor Equality for Algebraic Pairs; Goel~{\cite[Theorem~1.5 and Theorem~5.2(4)]{Goe26KZ}}]\label{thm:goel-torsor}
Building on OpenAI's finite-precision comparison theorem~\cite[Definitions~6.4--6.7 and Theorem~7.6]{OAI26EZP}, let $(X, Y)$ be any separated finite-type algebraic pair over $k = \Qb$ with $Y \subseteq X$ closed, and let $V = H^*(X, Y; \Q) \oplus \Q(1)$ with comparison isomorphism $c : V_B \otimes_{\Q} \C \xrightarrow{\sim} V_{\dR} \otimes_k \C$.
Then the $k$-Zariski closure $Z_c := \overline{\{c\}}^{k\text{-}\Zar} \subseteq \Isom(V_B, V_{\dR})$ satisfies
\[
  (Z_c)_{\C} = c \cdot \MT(V)_{\C}.
\]
In particular, any polynomial over $k$ in the entries of $c$ and $c^{-1}$ that vanishes at $c$ vanishes identically on $c \cdot \MT(V)(\C)$.
\end{theorem}

\begin{lemma}[Passage to Compatible Subquotients and Tensor Constructions]\label{lem:subquotient-orbit}
Let $V = \bigoplus_{\alpha} H^*(X_\alpha, Y_\alpha; \Q) \oplus \Q(1)$ for finitely many separated finite-type algebraic pairs $(X_\alpha, Y_\alpha)$ over $k$ (with $Y_\alpha \subseteq X_\alpha$ closed), and let $U$ be any rational mixed Hodge structure realized as a subquotient in $\mathbf{MHS}_{\Q}$ of a finite direct sum of tensor products and duals of $V$, compatibly with algebraic de~Rham realizations over $k$.
Then the $k$-Zariski closure $Z_{c_U} := \overline{\{c_U\}}^{k\text{-}\Zar} \subseteq \Isom(U_B, U_{\dR})$ of the comparison point $c_U \in \Isom(U_B, U_{\dR})(\C)$ satisfies
\[
  (Z_{c_U})_{\C} = c_U \cdot \MT(U)_{\C}.
\]
\end{lemma}

\begin{proof}
Replacing the finite list $(X_\alpha, Y_\alpha)$ by its disjoint union yields a single separated finite-type algebraic pair $(X, Y)$ over $k$ to which \Cref{thm:goel-torsor} applies.
Let $M = \MT(V)$, so $(Z_c)_{\C} = c \cdot M_{\C}$.
On any tensor construction $T(V)$ built from direct sums, tensor products, and duals, $c_{T(V)}$ is given by polynomial (and inverse-transpose) formulas in $c$ over $k$, so the induced $k$-morphism $\Phi : \Isom(V_B, V_{\dR}) \to \Isom(T(V)_B, T(V)_{\dR})$ maps $c \cdot M_{\C}$ onto $c_{T(V)} \cdot \rho_{T(V)}(M)_{\C}$.
Since $U = W_1/W_2$ is a subquotient of $T(V)$ in $\mathbf{MHS}_{\Q}$ compatible with algebraic de~Rham realizations, the sub-MHS $W_{2,B} \subset W_{1,B} \subset T(V)_B$ are stabilized by $M$ and correspond to $k$-subspaces $W_{2,\dR} \subset W_{1,\dR} \subset T(V)_{\dR}$.
In bases adapted to $0 \subset W_2 \subset W_1 \subset T(V)$ on both sides, every element of $c_{T(V)} \cdot \rho_{T(V)}(M)_{\C}$ is block upper-triangular with middle block $c_U \cdot \pi(M)_{\C}$, where $\pi : M \twoheadrightarrow \MT(U)$ is the Tannakian surjection.
Hence the induced $k$-morphism $\Psi : Z_c \to \Isom(U_B, U_{\dR})$ satisfies $\Psi(c) = c_U$ and $\Psi((Z_c)_{\C}) = c_U \cdot \MT(U)_{\C}$.
Because the image of a homomorphism of algebraic groups is Zariski closed, $c_U \cdot \MT(U)_{\C}$ is Zariski closed in $\Isom(U_B, U_{\dR})_{\C}$.
Since $\Psi$ is defined over $k$ and $c \in Z_c(\C)$, we have $\Psi(Z_c) \subseteq Z_{c_U} \subseteq \overline{\Psi(Z_c)}^{k\text{-}\Zar}$; after base change to $\C$, $\Psi((Z_c)_{\C}) = c_U \cdot \MT(U)_{\C}$ is already Zariski closed, so $(Z_{c_U})_{\C} = c_U \cdot \MT(U)_{\C}$.
\end{proof}

\begin{theorem}[Effective Period Relation Ideals; Goel~{\cite[Theorems~1.2 and~7.3, Proposition~8.1]{Goe26KZ}}]\label{thm:goel-algo}
Fix any effective monomial order $\prec$ on $k[T_1,\dots,T_m]$.
There is an effective Turing algorithm that, given any finite tuple $I = (I_1,\dots,I_m)$ of real or complex Kontsevich--Zagier integral data (allowing algebraic integrands specified by semialgebraic graphs over $\Ralg$), decides whether every $I_j$ converges absolutely and, when all converge to $p = (p_1,\dots,p_m) \in \C^m$, computes the unique reduced Gr\"obner basis over $k$ (with respect to $\prec$) of the full polynomial relation ideal $I_k(p) = \{P \in k[T_1,\dots,T_m] : P(p) = 0\}$, with coefficients given by minimal polynomials and isolating rectangles over a single explicitly generated number field.
\end{theorem}

\begin{theorem}[Relative Schanuel Theorems; Long--Le~Blanc~{\cite[Theorems~1.1 and~8.2]{LL26Rel}}]\label{thm:ll-schanuel}
For any finite tuple $z = (z_1,\dots,z_s) \in \C^s$ and $y_j = \exp(z_j)$, write $r_{\cL}(z) := \dim_{\Q}\Span_{\Q}\{z_1 + \cL,\dots,z_s + \cL\} \subseteq \C/\cL$.
\begin{enumerate}
  \item \textup{(\cite[Theorem~1.1]{LL26Rel}, using~\cite{OAI26Mon},~\cite[Theorem~1.2]{OAI26MT}, and~\cite[Theorem~1.5 and Lemma~3.1]{OAI26Sch}.)} For every finite tuple $z \in \C^s$,
  \[
    \trdeg_{F_{\one}} F_{\one}(z_1,\dots,z_s, e^{z_1},\dots,e^{z_s}) \ge r_{\cL}(z).
  \]
  \item \textup{(\cite[Theorem~8.2]{LL26Rel}, using~\cite[Theorem~7.3]{OAI26Mon} and~\cite[Lemma~3.1]{OAI26Sch}, without Hypothesis~G.)} If every $z_j$ is algebraic over $\sP(e^{z_1},\dots,e^{z_s})$ (in particular, if $z_j \in \sP$ for every $j$), then
  \[
    \trdeg_{\sP} \sP(e^{z_1},\dots,e^{z_s}) = r_{\cL}(z).
  \]
\end{enumerate}
\end{theorem}

\begin{proposition}[Integral Representation of Semialgebraic Volumes; {\cite[Proposition~2.1]{Twi26}}]\label{prop:vol-integral}
For every integer $d \ge 0$, the $\Q$-span of the finite $(d+1)$-dimensional semialgebraic volumes $V_{d+1}$ equals the $\Q$-span of the volumes of compact semialgebraic sets in $\R^{d+1}$ over $\Ralg$, and every element of $V_{d+1}$ is a $k$-linear combination of period integrals of algebraic cohomology classes on pairs $(U, D)$ over $k$ where $U$ is smooth quasi-projective of dimension at most $d$ and $D \subset U$ is either empty or a strict normal crossings divisor.
\end{proposition}

\section{All Algebraic Relations among Canonical Heights}\label{sec:main-relations}

In this section we prove the canonical-height part of \Cref{thm:main}, namely that all polynomial relations over $F_0$ among canonical heights $y_1,\dots,y_m$ are generated by the rational linear relations among the restricted conjugate-averaged N\'eron--Severi classes $d_1,\dots,d_m$ on $B$, and that every $y_i$ lies in $\Frac(P)$.
(The exponential assertions~\eqref{eq:main-exp-trdeg} and the Laurent ideal in \Cref{thm:main} will be deduced in \Cref{subsec:silverman-multi} directly from the height theorem and \Cref{thm:ll-schanuel}(ii).)

We organize the proof top-down.
First, in \Cref{subsec:weil-reduction}, we verify Galois descent and $K$-invariance of the Weil-restriction datum $(B, d_1,\dots,d_m)$ and reduce \Cref{thm:main} to a core statement (\Cref{prop:core-dense}) for a single abelian variety $B/\Q$ with a single Zariski-dense rational point $b \in B(\Q)$ and $\NS(B)_{\Q}$-independent symmetric $\Q$-line bundles.
Second, in \Cref{subsec:real-formula}, we derive the exact real-period formula expressing each $2\hhat_{L_i}(b)$ as a rational function of actual Betti--de~Rham periods of $1$-motives and finite-place logarithms.
Third, in \Cref{subsec:commutators}, we construct central unipotent commutators in the joint Mumford--Tate group that translate the $r$ heights independently while fixing all periods in $F_0$, completing the proof of \Cref{prop:core-dense} and the height part of \Cref{thm:main}.
Finally, in \Cref{subsec:companion-interface}, we record a narrower $1$-motive alternative input over $k$ and state a clean projection-height interface corollary (\Cref{cor:projection-interface}) for applications involving algebraic endomorphism idempotents.

\thmmain*

\subsection{Weil Restriction, Galois Descent, and Reduction to a Single Dense Point}\label{subsec:weil-reduction}

Let $(A_i, P_i, L_i)_{i=1}^m$ be as in \Cref{thm:main}, defined over a common number field $K \subset k$.
Put $A := \prod_{i=1}^m A_i$, $T := \Res_{K/\Q} A$, and let $x \in T(\Q)$ correspond to $(P_1,\dots,P_m) \in A(K)$.

\begin{lemma}[Galois Descent of Conjugate-Averaged Line Bundles]\label{lem:weil-descent}
For each $1 \le i \le m$, the conjugate-averaged symmetric class
\[
  D_i = \frac{1}{[K:\Q]} \sum_{\sigma : K \hookrightarrow k} \pr_{\sigma, i}^* L_i^\sigma \in \Pic(T_k)_{\Q}
\]
descends uniquely to a symmetric rational line bundle class in $\Pic(T)_{\Q}$ satisfying $\hhat_{D_i}(x) = \hhat_{L_i}(P_i)$.
\end{lemma}

\begin{proof}
Replacing each $L_i$ by a positive integer multiple $M_i L_i$ (which rescales both $D_i$ and $\hhat_{L_i}$ by $M_i$), we may assume $L_i \in \Pic(A_i)$ is an honest symmetric line bundle over $K$.
Because $0 \in A_i(K)$, we may choose a rigidification $r_i$ of $L_i$ along the origin (a nonzero vector in the $1$-dimensional $K$-vector space $0^* L_i$).
On $T_k = \prod_{\sigma : K \hookrightarrow k} A^\sigma$, the external tensor product
\[
  \widetilde{L}_i := \bigotimes_{\sigma : K \hookrightarrow k} \pr_{\sigma, i}^* (L_i^\sigma, r_i^\sigma)
\]
is a rigidified line bundle at $0 \in T(\Q)$.
Because rigidified line bundles have no nontrivial automorphisms, the permutation of factors $\sigma \mapsto \gamma \circ \sigma$ for $\gamma \in \Gal(k/\Q)$ endows $\widetilde{L}_i$ with a canonical Galois descent datum satisfying the cocycle condition identically (equivalently, since $0 \in T(\Q)$ splits the Brauer obstruction in the Hochschild--Serre spectral sequence and $H^1(\Gal(k/\Q), k^\times) = 0$ by Hilbert's Theorem~90, the natural map $\Pic(T) \to \Pic(T_k)^{\Gal(k/\Q)}$ is an isomorphism).
Hence $\widetilde{L}_i$ descends to a symmetric line bundle on $T$ over $\Q$, and $D_i = [K:\Q]^{-1}\widetilde{L}_i \in \Pic(T)_{\Q}$.
By additivity, functoriality, and $\Gal(k/\Q)$-invariance of the absolute logarithmic canonical height,
\[
  \hhat_{D_i}(x)
  = \frac{1}{[K:\Q]} \sum_{\sigma : K \hookrightarrow k} \hhat_{L_i^\sigma}(P_i^\sigma)
  = \frac{1}{[K:\Q]} \cdot [K:\Q]\,\hhat_{L_i}(P_i)
  = \hhat_{L_i}(P_i). \qedhere
\]
\end{proof}

\begin{lemma}[Independence of the Common Number Field]\label{lem:K-invariance}
The abelian variety $B = (\overline{\Z x}^{\Zar})^\circ$, the restricted N\'eron--Severi classes $d_1,\dots,d_m \in \NS(B)_{\Q}$, and their rational rank $r$ do not depend on the choice of common field of definition $K$.
\end{lemma}

\begin{proof}
It suffices to compare $K$ with a finite extension $K' \supseteq K$ of degree $e = [K' : K]$.
The natural closed immersion $\iota : T = \Res_{K/\Q} A \hookrightarrow T' = \Res_{K'/\Q} A_{K'}$ repeats each factor $A^\sigma$ diagonally $e$ times (indexed by the $e$ extensions $\tau : K' \hookrightarrow k$ of $\sigma$) and maps $x \in T(\Q)$ to $x' = \iota(x) \in T'(\Q)$.
Hence $\iota$ restricts to an isomorphism $B \xrightarrow{\sim} B' := (\overline{\Z x'}^{\Zar})^\circ$, and the pullback of the conjugate average $D'_i$ on $T'$ is
\[
  \iota^* D'_i
  = \frac{1}{e[K:\Q]} \sum_{\sigma : K \hookrightarrow k} e \cdot \pr_{\sigma, i}^* L_i^\sigma
  = D_i.
\]
Thus $\iota^*$ identifies $d'_i = c_1(D'_i|_{B'})$ with $d_i = c_1(D_i|_B)$ for every $i$, leaving $\Lambda$ and $r$ unchanged.
\end{proof}

We now reduce the height part of \Cref{thm:main} to the following core proposition.

\begin{proposition}[Core Dense-Point Theorem]\label{prop:core-dense}
Let $B/\Q$ be an abelian variety of dimension $g \ge 1$, let $b \in B(\Q)$ generate a Zariski-dense subgroup of $B$, and let $L_1,\dots,L_r \in \Pic(B)$ ($r \ge 1$) be symmetric line bundles over $\Q$ whose first Chern classes $c_1(L_1),\dots,c_1(L_r)$ are $\Q$-linearly independent in $\NS(B)_{\Q} \hookrightarrow H^2(B(\C),\Q)$.
Then every $\hhat_{L_i}(b)$ lies in $\Frac(P)$, and $\hhat_{L_1}(b),\dots,\hhat_{L_r}(b)$ are algebraically independent over $F_0$.
\end{proposition}

\begin{proof}[Proof of the height assertions of \Cref{thm:main} assuming \Cref{prop:core-dense}]
Since $x \in T(\Q)$, the Zariski closure $H := \overline{\Z x}^{\Zar}$ is a $\Q$-algebraic subgroup of $T$, and its geometric identity component $B = H^\circ$ contains the $\Q$-rational point $0$, hence is a geometrically connected abelian subvariety of $T$ defined over $\Q$.
Let $N := [H : B] \ge 1$ be the order of the finite component group $H/B$, and put $b := N x \in B(\Q)$.
Because $B$ is both open and closed in $H$ and $\Z x$ is Zariski dense in $H$, the intersection $\Z x \cap B = \Z b$ is Zariski dense in $B$.
By quadraticity of symmetric canonical heights and \Cref{lem:weil-descent},
\[
  \hhat_{D_i|_B}(b) = N^2 \hhat_{D_i}(x) = N^2 y_i \qquad (1 \le i \le m).
\]
We first verify the geometric linear relations.
If $a = (a_1,\dots,a_m) \in \Z^m$ satisfies $\sum_{i=1}^m a_i d_i = 0$ in $H^2(B(\C), \Q)$, then after clearing the common denominator of $D_1,\dots,D_m$ by a positive integer $M$, the symmetric line bundle $L_a := \sum_{i=1}^m a_i (M D_i|_B) \in \Pic(B)$ has $c_1(L_a) = 0$ in $H^2(B(\C),\Q)$, hence $c_1(L_a)$ is torsion in $H^2(B(\C),\Z)$ and in fact $L_a \in \Pic^0(B_k)$ (as $H^2(B(\C),\Z)$ is torsion-free).
Since $[-1]^*$ acts as inversion on $\Pic^0(B_k)$ while $L_a$ is symmetric, $L_a^{\otimes 2} \simeq \cO_B$, and hence $\hhat_{L_a}(b) = 0$.
Dividing by $M N^2$ yields $\sum_{i=1}^m a_i y_i = 0$.

In particular, if $r = 0$ (which includes the case $B = 0$), then $d_i = 0$ and $y_i = 0$ for every $i$, so $\Lambda = \Z^m$, every $y_i = 0 \in \Frac(P)$, $\trdeg_{F_0} F_0(y_1,\dots,y_m) = 0 = r$, and the relation ideal is generated by $T_1,\dots,T_m$.

Now assume $r \ge 1$ (so $\dim B \ge 1$).
Relabeling the indices if necessary, assume that $d_1,\dots,d_r$ form a $\Q$-basis of $\Span_{\Q}\{d_1,\dots,d_m\}$.
Choose a positive integer $M$ such that each $L_j := M D_j|_B$ ($1 \le j \le r$) is an actual symmetric line bundle in $\Pic(B)$.
Then $c_1(L_1),\dots,c_1(L_r)$ are $\Q$-linearly independent in $H^2(B(\C),\Q)$, and $\hhat_{L_j}(b) = M N^2 y_j$.
By \Cref{prop:core-dense}, $\hhat_{L_1}(b),\dots,\hhat_{L_r}(b)$ lie in $\Frac(P)$ and are algebraically independent over $F_0$; rescaling by the nonzero rational constant $(M N^2)^{-1}$ preserves both properties for $y_1,\dots,y_r$.
For each $j > r$, the class $d_j$ is a $\Q$-linear combination of $d_1,\dots,d_r$, so by the first paragraph $y_j$ is the same $\Q$-linear combination of $y_1,\dots,y_r$ (hence also in $\Frac(P)$).
Thus $\trdeg_{F_0} F_0(y_1,\dots,y_m) = \trdeg_k k(y_1,\dots,y_m) = r$.
Finally, the ideal $I_{\Lambda} := (\sum_{i=1}^m a_i T_i : a \in \Lambda) \subset F_0[T_1,\dots,T_m]$ eliminates $T_{r+1},\dots,T_m$ linearly in terms of $T_1,\dots,T_r$, giving an isomorphism $F_0[T_1,\dots,T_m]/I_{\Lambda} \simeq F_0[T_1,\dots,T_r]$; since $y_1,\dots,y_r$ are algebraically independent over $F_0$, the evaluation kernel is precisely $I_{\Lambda}$.
\end{proof}

\subsection{The Real-Period Formula for Canonical Heights}\label{subsec:real-formula}

Fix $B/\Q$, $b \in B(\Q)$, and symmetric line bundles $L_1,\dots,L_r \in \Pic(B)$ satisfying the hypotheses of \Cref{prop:core-dense}.
Since $\dim B = g \ge 1$ and $\Z b$ is Zariski dense in $B$, the point $b$ has infinite order in $B(\Q)$ (in particular, $b \neq 0$).
For each $1 \le i \le r$, put
\[
  Q_i := \phi_{L_i}(b) = t_b^* L_i \otimes L_i^{-1} \in B^\vee(\Q).
\]
Note that $Q_i \neq 0$: if $\phi_{L_i}(b) = 0$, then the kernel of the homomorphism $\phi_{L_i} : B \to B^\vee$ would contain $\Z b$ and hence all of $B$, contradicting $c_1(L_i) \neq 0$.
Let
\[
  1 \longrightarrow \G_m \longrightarrow G_i \longrightarrow B \longrightarrow 0
\]
be the semiabelian extension over $\Q$ classified by $Q_i \in B^\vee(\Q) \simeq \Ext^1_{\Q}(B, \G_m)$, whose underlying $\G_m$-torsor is the total space of the rigidified line bundle $Q_i$ with its zero section removed.
Since the fiber of $Q_i$ over $b \in B(\Q)$ is a $1$-dimensional $\Q$-vector space, it admits a nonzero $\Q$-rational vector, giving a rational point $s_i \in G_i(\Q)$ projecting to $b$ (with $s_i \neq 1$ since $b \neq 0$).

For every place $v$ of $\Q$, we construct the unique continuous real-valued homomorphism $\lambda_{i,v} : G_i(\Q_v) \to \R$ extending $\log|\cdot|_v$ on $\Q_v^\times$ (compare Bloch's construction as presented in~\cite[Slides~4--6]{Ber17}):

\paragraph{Non-archimedean places ($v = p < \infty$).}
Choose a compact open subgroup $U \subset G_i(\Q_p)$.
Because $G_i \to B$ is smooth and $B(\Q_p)$ is compact, the image of $U$ in $B(\Q_p)$ is an open subgroup of finite index.
Writing the group law of $G_i$ additively, every $s \in G_i(\Q_p)$ admits an integer $n \ge 1$, an element $\alpha \in \Q_p^\times$, and $u \in U$ such that $n s = \alpha + u$.
Set $\lambda_{i,p}(s) := n^{-1} \log|\alpha|_p$.
Because $U \cap \Q_p^\times$ is compact and therefore contained in $\Z_p^\times$ (where $\log|\cdot|_p = 0$), $\lambda_{i,p}(s)$ is well-defined, independent of $U$, continuous, and additive; moreover, $\lambda_{i,p}(s) \in \Q \log p$.
For all but finitely many primes $p$, the smooth group scheme extension $G_i$, the bundle $Q_i$, and the section $s_i$ admit a smooth integral model over $\Z_p$ with $s_i \in \mathcal{G}_i(\Z_p)$; taking $U = \mathcal{G}_i(\Z_p)$ shows that $\lambda_{i,p}(s_i) = 0$ for almost all $p$.
Since $\log p \in \cL \subset F_0$, the finite sum $\sum_{p < \infty} \lambda_{i,p}(s_i)$ belongs to $\sum_p \Q \log p \subset F_0$.

\paragraph{The real place ($v = \infty$).}
Fix a $\Q$-basis $\omega_1,\dots,\omega_g$ of $H^0(B, \Omega^1_{B/\Q})$, written as a column vector $\omega = (\omega_1,\dots,\omega_g)^{\mathsf{t}}$.
Using the surjection $\Lie(G_i)^\vee \twoheadrightarrow \Lie(\G_m)^\vee$ over $\Q$, choose an invariant algebraic $1$-form $\theta_i \in H^0(G_i, \Omega^1_{G_i/\Q})$ whose restriction to $\G_m$ is $dz/z$.
Since $G_i$ and $B$ are commutative algebraic groups, $\omega_1,\dots,\omega_g$ and $\theta_i$ are closed $1$-forms.

Let $\kappa$ denote the involution induced by topological complex conjugation on the rational homology of any variety over $\R$.
On $V := H_1(B(\C),\Q)$, the $\kappa$-invariant subspace $V^+ := V^{\kappa = +1}$ has $\Q$-dimension $g$: indeed, the compact connected real Lie group $B(\R)^\circ$ has universal cover $\Lie(B)(\R)$ with period lattice $\Lambda^+ = H_1(B(\C),\Z)^{\kappa = +1}$ of rank $g$, so $V^+ = \Lambda^+ \otimes_{\Z} \Q$.
Fix a $\Q$-basis $a_1,\dots,a_g$ of $V^+$ and define the real period matrix
\begin{equation}\label{eq:Omega-def}
  \Omega = (\Omega_{jk})_{1 \le j,k \le g}, \qquad \Omega_{jk} := \int_{a_k} \omega_j \in \R.
\end{equation}
Because $\Lambda^+$ spans $\Lie(B)(\R)$ over $\R$ and $\omega_1,\dots,\omega_g$ form an $\R$-basis of $\Lie(B)(\R)^\vee$, we have $\Omega \in \GL_g(\R)$.

The homotopy exact sequence of the fibration $\C^\times \to G_i(\C) \to B(\C)$ together with $\pi_2(B(\C)) = 0$ yields a short exact sequence of rational mixed Hodge structures
\begin{equation}\label{eq:H1-Gi-seq}
  0 \longrightarrow \Q(1) \longrightarrow H_1(G_i(\C),\Q) \longrightarrow H_1(B(\C),\Q) \longrightarrow 0,
\end{equation}
in which $\kappa$ acts as $-1$ on the kernel $\Q(1) = H_1(\C^\times, \Q)$ (sending $e^{i\theta} \mapsto e^{-i\theta}$).
Since $\operatorname{char}\Q = 0 \neq 2$, taking $\kappa = +1$ eigenspaces is exact, inducing an isomorphism $H_1(G_i(\C),\Q)^{\kappa=+1} \xrightarrow{\sim} V^+$.
Consequently, each $a_k$ lifts \emph{uniquely} to a $\kappa$-invariant rational homology class $\widetilde{a}_{ik} \in H_1(G_i(\C),\Q)^{\kappa=+1}$.

Choose a continuous path $\delta_0$ in $B(\C)$ from $0$ to $b$, and for each $i$ lift $\delta_0$ to a path in $G_i(\C)$ starting at $1$, then join its endpoint in the connected fiber $\C^\times$ over $b$ to $s_i$, obtaining a path $\gamma_{i,0}$ in $G_i(\C)$ from $1$ to $s_i$ projecting onto $\delta_0$.
Define the $\kappa$-invariant relative rational $1$-chains
\[
  \delta := \frac{1}{2}\bigl(\delta_0 + \kappa_* \delta_0\bigr) \in H_1(B(\C), \{0, b\}; \Q),
  \qquad
  \gamma_i := \frac{1}{2}\bigl(\gamma_{i,0} + \kappa_* \gamma_{i,0}\bigr) \in H_1(G_i(\C), \{1, s_i\}; \Q).
\]
Notice that all $\gamma_i$ project onto the \emph{same} relative class $\delta \in H_1(B(\C), \{0, b\}; \Q)$, and we do not need $s_i$ to lie in the identity component $G_i(\R)^\circ$.
Define the real period vectors and scalars
\begin{equation}\label{eq:q-u-m-def}
  q_{ik} := \int_{\widetilde{a}_{ik}} \theta_i \in \R,
  \qquad
  u_j := \int_{\delta} \omega_j \in \R,
  \qquad
  m_i := \int_{\gamma_i} \theta_i \in \R,
\end{equation}
writing $q_i = (q_{i1},\dots,q_{ig})$ as a row vector and $u = (u_1,\dots,u_g)^{\mathsf{t}}$ as a column vector.

\begin{lemma}[Exact Real-Period Formula]\label{lem:height-period-formula}
For every $1 \le i \le r$, the archimedean local homomorphism satisfies
\begin{equation}\label{eq:local-real}
  \lambda_{i,\infty}(s_i) = m_i - q_i \Omega^{-1} u,
\end{equation}
and the global canonical height satisfies
\begin{equation}\label{eq:global-height-period}
  2 \hhat_{L_i}(b) = -m_i + q_i \Omega^{-1} u - \sum_{p < \infty} \lambda_{i,p}(s_i).
\end{equation}
In particular, $\hhat_{L_i}(b) \in \Frac(P)$ for every $i$.
\end{lemma}

\begin{proof}
Consider the closed invariant $1$-form $\eta_i := \theta_i - q_i \Omega^{-1} \omega$ on $G_i(\C)$.
Since $q_i$ and $\Omega$ are real and $\theta_i, \omega_j$ are defined over $\Q \subset \R$, $\eta_i$ is defined over $\R$.
We claim that $\operatorname{Re} \int_\beta \eta_i = 0$ for every closed cycle $\beta \in H_1(G_i(\C), \Q)$.
Decompose $H_1(G_i(\C),\Q) = H_1(G_i(\C),\Q)^{\kappa=+1} \oplus H_1(G_i(\C),\Q)^{\kappa=-1}$.
On the $+1$-eigenspace (spanned by $\widetilde{a}_{i1},\dots,\widetilde{a}_{ig}$), we have $\int_{\widetilde{a}_{ik}} \eta_i = q_{ik} - (q_i \Omega^{-1} \Omega)_k = 0$ by construction.
On the $-1$-eigenspace, if $\kappa_* \beta = -\beta$, then since $\eta_i$ is $\R$-defined,
\[
  \overline{\int_\beta \eta_i} = \int_{\kappa_* \beta} \overline{\eta_i} = \int_{-\beta} \eta_i = -\int_\beta \eta_i,
\]
so $\int_\beta \eta_i \in i\R$ and hence $\operatorname{Re} \int_\beta \eta_i = 0$.

Consequently, $s \mapsto \operatorname{Re}\int_1^s \eta_i$ is a well-defined, single-valued, continuous group homomorphism $G_i(\C) \to \R$ (additivity follows from translation invariance of $\eta_i$).
On the fiber $\C^\times \subset G_i(\C)$, $\omega$ vanishes and $\theta_i = dz/z$, so $\operatorname{Re}\int_1^z \eta_i = \log|z|$.
Restricting to $G_i(\R)$ gives a continuous homomorphism extending $\log|\cdot|_\infty$ on $\R^\times$.
Any two such homomorphisms on $G_i(\R)$ differ by a continuous homomorphism factoring through $G_i(\R)/\R^\times = B(\R)$ (exact because $H^1(\Gal(\C/\R), \C^\times) = 0$ by Hilbert's Theorem~90), which is compact and hence supports only the trivial homomorphism to $\R$.
Thus $\lambda_{i,\infty}(s) = \operatorname{Re}\int_1^s \eta_i$ for all $s \in G_i(\R)$.
For $s = s_i \in G_i(\Q) \subset G_i(\R)$, averaging over complex conjugation gives
\[
  \lambda_{i,\infty}(s_i)
  = \operatorname{Re} \int_{\gamma_{i,0}} \eta_i
  = \frac{1}{2}\left(\int_{\gamma_{i,0}} \eta_i + \int_{\kappa_* \gamma_{i,0}} \eta_i\right)
  = \int_{\gamma_i} \theta_i - q_i \Omega^{-1} \int_\delta \omega
  = m_i - q_i \Omega^{-1} u,
\]
establishing~\eqref{eq:local-real}.

To pass to the global height, equip the line bundle $Q_i$ on $B/\Q$ with the adelic metric $\|s\|_v := \exp(\lambda_{i,v}(s))$ on $Q_i^\times(\Q_v) = G_i(\Q_v)$ at every place $v$ of $\Q$ (note that $\|\alpha s\|_v = |\alpha|_v \|s\|_v$ because $\lambda_{i,v}$ extends $\log|\cdot|_v$).
For any $z \in B(\Q)$ and any lift $s_z \in G_i(\Q)$ above $z$, the product formula implies that
\[
  \widetilde{h}_i(z) := -\sum_v \log\|s_z\|_v = -\sum_v \lambda_{i,v}(s_z)
\]
is independent of the choice of lift $s_z$ and defines a strictly additive homomorphism $B(\Q) \to \R$.
Writing $Q_i = M_1 \otimes M_2^{-1}$ for very ample line bundles $M_1, M_2$ on $B/\Q$, the quotient of standard projective metrics on $M_1, M_2$ defines another adelic metric $\|\cdot\|'_v$ on $Q_i$ whose Arakelov height $h'_{Q_i}(z) = -\sum_v \log\|s_z\|'_v$ represents the Weil height $h_{Q_i}(z)$.
At all but finitely many primes $p$, both $\|\cdot\|_p$ and $\|\cdot\|'_p$ come from the same smooth integral model over $\Z_p$ and hence agree identically.
At each of the finitely many remaining places $v$ (including $\infty$), the ratio $\|s\|_v / \|s\|'_v$ descends to a continuous positive function on the compact space $B(\Q_v)$ and is therefore bounded above and below by positive constants.
Hence $\widetilde{h}_i(z) - h_{Q_i}(z) = O(1)$ on $B(\Q)$.

On the other hand, by~\eqref{eq:poincare-height-id} and~\eqref{eq:poincare-antisym}, the function $z \mapsto \hhat_{L_i}(z + b) - \hhat_{L_i}(z) - \hhat_{L_i}(b)$ is also a strictly additive homomorphism $B(\Q) \to \R$ differing from $h_{Q_i}(z)$ by $O(1)$.
The difference of two additive functions on $B(\Q)$ that is bounded on $B(\Q)$ must vanish identically, so $\widetilde{h}_i(z) = \hhat_{L_i}(z + b) - \hhat_{L_i}(z) - \hhat_{L_i}(b)$ for all $z \in B(\Q)$.
Setting $z = b$ and using $\hhat_{L_i}(2b) = 4\hhat_{L_i}(b)$ yields
\[
  2\hhat_{L_i}(b) = \widetilde{h}_i(b) = -\lambda_{i,\infty}(s_i) - \sum_{p<\infty} \lambda_{i,p}(s_i)
  = -m_i + q_i \Omega^{-1} u - \sum_{p<\infty} \lambda_{i,p}(s_i),
\]
proving~\eqref{eq:global-height-period}.
Because every entry of $\Omega$, $q_i$, $u$, $m_i$, and $\log p$ is a Betti--de~Rham comparison entry of a separated finite-type algebraic pair over $\Q$,~\eqref{eq:global-height-period} places $\hhat_{L_i}(b)$ in $\Frac(P)$.
\end{proof}

\subsection{1-Motive Realizations, Central Commutators, and Proof of \texorpdfstring{\Cref{prop:core-dense}}{Proposition 4.3}}\label{subsec:commutators}

Retain the notation of \Cref{subsec:real-formula}, omitting $\Q$-coefficients in rational homology.
Set
\[
  V := H_1(B), \qquad N := H_1(B, \{0, b\}), \qquad H_i := H_1(G_i), \qquad M_i := H_1(G_i, \{1, s_i\})
  \qquad (1 \le i \le r).
\]
For each $i$, the relative homology $M_i$ is canonically isomorphic as a rational mixed Hodge structure to the Betti realization $T_{\Q}(\cM_i)$ of the Deligne $1$-motive $\cM_i = [\Z \xrightarrow{1 \mapsto s_i} G_i]$~\cite[(10.1.3)--(10.1.5)]{Del74}: lifting a relative $1$-chain $\gamma$ with $\partial\gamma = n([s_i]-[1])$ to the universal cover $\Lie(G_i(\C))$ starting at $0$ gives a pair $(n, \tilde{v}) \in \Z \times \Lie(G_i(\C))$ with $\exp_{G_i}(\tilde{v}) = s_i^n$.
Its weight filtration $0 \subset W_{-2} M_i \subset W_{-1} M_i \subset W_0 M_i = M_i$ has graded pieces
\[
  \gr^W_0 M_i = \Q(0), \qquad \gr^W_{-1} M_i = V, \qquad \gr^W_{-2} M_i = \Q(1),
\]
with $W_{-1} M_i = H_i$ and $M_i / W_{-2} M_i = N$.
Compactifying the $\G_m$-bundle $G_i$ by adding the $0$- and $\infty$-sections yields a $\PP^1$-bundle over $B$ along whose boundary $\theta_i$ has at worst logarithmic poles.
Thus $\omega_1,\dots,\omega_g,\theta_i$ span $F^1 H^1(G_i, \{1, s_i\}; \C)$ (of dimension $g + 1$), and dually $F^0 M_{i,\C}$ (also of dimension $g + 1$) is precisely the kernel of integration against $(\omega_1,\dots,\omega_g,\theta_i)$.
Let $T_i \in W_{-2} M_i = H_1(\C^\times, \Q) = \Q(1)$ be the positively oriented unit circle, so $\int_{T_i} \theta_i = \tau = 2\pi i$.

Let $\mathcal{E} = (E_1,\dots,E_s)$ be any finite list of rational mixed Hodge structures from the three defining classes of $F_0$ (\Cref{def:F0}(i)), each realized as a Betti/de~Rham-compatible subquotient of a tensor construction on cohomology of algebraic pairs over $k$ and Tate twists.
Form the joint rational mixed Hodge structure
\begin{equation}\label{eq:joint-system}
  \mathbf{H} := \Q(1) \oplus V \oplus N \oplus \bigoplus_{i=1}^r \bigl(H_i \oplus M_i\bigr) \oplus \bigoplus_{p \in S_0} K_p \oplus \bigoplus_{j=1}^s E_j,
\end{equation}
where $S_0$ is the finite set of primes $p$ for which $\lambda_{i,p}(s_i) \neq 0$ for some $i$, and $K_p := H_1(\G_m, \{1, p\}; \Q)$ is the Kummer realization encoding $\log p$.
Let $M := \MT(\mathbf{H})$ be the joint Mumford--Tate group, and let $\mathfrak{u} := \Lie(R_u(M))$ be the Lie algebra of its unipotent radical.

\begin{lemma}[Full Weight-$(-1)$ Translations and Central Commutators]\label{lem:central-commutators}
Let $\psi_i \in \bigwedge^2 V^\vee$ denote the alternating bilinear form representing $c_1(L_i) \in H^2(B(\C), \Q)$.
There exists a universal sign $\epsilon \in \{+1, -1\}$ (independent of $i$) such that:
\begin{enumerate}
  \item For every $x \in V_{\C}$, there exists an element $X_x \in \mathfrak{u}_{\C, -1}$ (pure of weight $-1$ under the weight cocharacter $w(s)$) whose action on $M_{i,\C}$ ($1 \le i \le r$) induces the graded maps
  \[
    \gr^W_0 M_{i,\C} \xrightarrow{\;1 \mapsto x\;} V_{\C},
    \qquad
    V_{\C} \xrightarrow{\;v \mapsto \epsilon \psi_i(x, v) T_i\;} \gr^W_{-2} M_{i,\C}.
  \]
  \item For every $x, y \in V_{\C}$, the commutator $[X_x, X_y] \in \mathfrak{u}_{\C, -2}$ vanishes on $\Q(1)$, $V$, $N$, every $H_i$, every $K_p$ ($p \in S_0$), and every coefficient object $E_j$ ($1 \le j \le s$), while on each $M_{i,\C}$ it vanishes on $H_{i,\C}$ and satisfies
  \[
    [X_x, X_y](\gamma_i) = 2\epsilon \psi_i(x, y) T_i.
  \]
  \item Consequently, for every $w = (w_1,\dots,w_r) \in \C^r$, there exists a unipotent element $C_w \in R_u(M)(\C)$ depending polynomially on $w$ (with $C_0 = 1$) that acts trivially on $\Q(1)$, $V$, $N$, every $H_i$, every $K_p$, and every $E_j$, while on each $M_{i,\C}$ it fixes $H_{i,\C}$ and sends
  \[
    \gamma_i \longmapsto \gamma_i - \frac{2 w_i}{\tau} T_i,
    \qquad
    m_i \longmapsto m_i - 2 w_i,
    \qquad
    \hhat_{L_i}(b) \longmapsto \hhat_{L_i}(b) + w_i.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Proof of~(i).}
First consider the image $V' \subseteq V$ of $\mathfrak{u}$ acting on $N = H_1(B, \{0, b\})$ via $\mathfrak{u} \to \Hom(\gr^W_0 N, \gr^W_{-1} N) = V$.
Because $R_u(M)$ is a normal rational subgroup of $M$, the subspace $V'$ is stabilized by $\MT(V)$ and is therefore a rational Hodge substructure of $V = H_1(B)$, corresponding to an abelian subvariety $B' \subseteq B$ over $k$.
If $b \in B'$, then $\Z b \subseteq B'$ directly forces $B' = B$ by Zariski density of $\Z b$ in $B$, whence $V' = V$.
Otherwise, the image $\bar{b}$ of $b$ in $B/B'$ is nonzero, and on the quotient mixed Hodge structure $N / V' \simeq H_1(B/B', \{0, \bar{b}\})$ the unipotent radical $R_u(M)$ acts trivially, so the representation of $M$ factors through the reductive group $\MT(\gr^W \mathbf{H})$.
By complete reducibility, the short exact sequence $0 \to V/V' \to N/V' \to \Q(0) \to 0$ splits in $\mathbf{MHS}_{\Q}$ (i.e., $1 \in \Q(0)$ admits a rational lift of Hodge type $(0,0)$ in $N/V'$).
Integrating all holomorphic $1$-forms on $B/B'$ against a path from $0$ to $\bar{b}$ therefore agrees with a rational period of $H_1(B/B', \Q)$; clearing denominators shows that a positive multiple of $\bar{b}$ maps to $0$ in $(B/B')(\C) = \Lie(B/B')/\Lambda_{B/B'}$, so $\bar{b}$ is torsion in $B/B'$ (compare also~\cite[Theorem~2]{Jos12}).
Since $\Z b$ is Zariski dense in $B$, we again have $B' = B$, hence $V' = V$.
Under the weight decomposition $\mathfrak{u}_{\C} = \bigoplus_{n \le -1} \mathfrak{u}_{\C, n}$, every summand with $n \le -2$ acts trivially on $N_{\C}$ (which has weights $0$ and $-1$ only), so $\mathfrak{u}_{\C, -1} \to V_{\C}$ is already surjective.
Pick any $X_x \in \mathfrak{u}_{\C, -1}$ mapping $1 \in \gr^W_0 N_{\C}$ to $x \in V_{\C}$.

To determine the action of $X_x$ on $H_{i,\C}$, recall from Deligne's Cartier duality for $1$-motives~\cite[(10.2.10)--(10.2.14)]{Del74} that the Cartier dual of $[0 \to G_i]$ is $[\Z \xrightarrow{1 \mapsto Q_i} B^\vee]$, giving an isomorphism of rational mixed Hodge structures $H_i^\vee(1) \simeq T_{\Q}([\Z \xrightarrow{1 \mapsto Q_i} B^\vee])$.
Since $\phi_{L_i}(b) = Q_i$, the pair $(\id_{\Z}, \phi_{L_i})$ is a morphism of $1$-motives $[\Z \xrightarrow{1 \mapsto b} B] \to [\Z \xrightarrow{1 \mapsto Q_i} B^\vee]$, inducing a morphism of mixed Hodge structures $N \to H_i^\vee(1)$, or equivalently a pairing in $\mathbf{MHS}_{\Q}$,
\[
  \langle \cdot, \cdot \rangle_i : N \otimes H_i \longrightarrow \Q(1).
\]
On $\gr^W_0 N \otimes \gr^W_{-2} H_i = \Q(0) \otimes \Q(1)$, this pairing is multiplication by a fixed sign $\epsilon_0 \in \{\pm 1\}$ (independent of $i$, fixed by Cartier duality conventions), so $\langle n, T_i \rangle_i = \epsilon_0 T_i$ for any lift $n \in N$ of $1$.
On $\gr^W_{-1} N \otimes \gr^W_{-1} H_i = V \otimes V$, the morphism $(\phi_{L_i})_* : H_1(B) \to H_1(B^\vee) \simeq H_1(B)^\vee(1)$ pairs $x$ and $v$ to $\epsilon_1 \psi_i(x, v) T_i$, where $\epsilon_1 \in \{\pm 1\}$ is again independent of $i$ (equivalently, $\psi_i$ is the cross term of $c_1(\mu^* L_i - p_1^* L_i - p_2^* L_i)$).
Because $\langle \cdot, \cdot \rangle_i$ is a morphism of mixed Hodge structures and $X_x \in \mathfrak{u}_{\C}$ acts trivially on $\Q(1)$, we have
\[
  \langle X_x n, h \rangle_i + \langle n, X_x h \rangle_i = 0 \qquad \forall n \in N_{\C},\; h \in H_{i,\C}.
\]
Taking $n$ lifting $1 \in \gr^W_0 N_{\C}$ and $h \in H_{i,\C}$ lifting $v \in V_{\C}$, write $X_x h = c_i(v) T_i \in \C T_i$.
Then $\epsilon_1 \psi_i(x, v) T_i + \epsilon_0 c_i(v) T_i = 0$, so $c_i(v) = \epsilon \psi_i(x, v)$ with $\epsilon := -\epsilon_1/\epsilon_0 \in \{\pm 1\}$ independent of $i$.
This proves~(i).

\emph{Proof of~(ii).}
Let $X_x, X_y \in \mathfrak{u}_{\C, -1}$ be as in~(i).
Then $[X_x, X_y] \in \mathfrak{u}_{\C, -2}$ has pure weight $-2$.
Let us check its action on every summand of $\mathbf{H}$:
\begin{itemize}
  \item On every pure object ($\Q(1)$, $V$, and all $E_j$ of class~(1)), $\mathfrak{u}_{\C}$ acts as $0$, so $[X_x, X_y] = 0$.
  \item On every object with at most two nonzero weight gradeds ($N$, $H_i$, $K_p$, and all $E_j$ of class~(2)), both $X_x$ and $X_y$ are strictly weight-lowering, so $X_x X_y = X_y X_x = 0$, hence $[X_x, X_y] = 0$.
  \item On every object whose nonzero weights are all even (all $E_j$ of class~(3), and again $K_p$), any operator of odd weight $-1$ maps each even weight graded into an odd weight graded and therefore vanishes identically; thus $X_x = X_y = 0$, hence $[X_x, X_y] = 0$.
\end{itemize}
On $M_{i,\C}$, we already know $[X_x, X_y]$ vanishes on $H_{i,\C}$.
For the relative chain $\gamma_i$ (which projects to $1 \in \gr^W_0 M_{i,\C}$), $X_y \gamma_i \in H_{i,\C}$ projects to $y \in V_{\C}$, so $X_x(X_y \gamma_i) = \epsilon \psi_i(x, y) T_i$.
Exchanging $x$ and $y$ and using skew-symmetry of $\psi_i$ gives
\[
  [X_x, X_y](\gamma_i) = \epsilon\bigl(\psi_i(x, y) - \psi_i(y, x)\bigr) T_i = 2\epsilon \psi_i(x, y) T_i,
\]
proving~(ii).

\emph{Proof of~(iii).}
Because $c_1(L_1),\dots,c_1(L_r)$ are $\Q$-linearly independent in $H^2(B(\C), \Q) = \bigwedge^2 V^\vee$, the alternating forms $\psi_1,\dots,\psi_r$ are $\C$-linearly independent on $\bigwedge^2 V_{\C}$.
Therefore the linear map $\bigwedge^2 V_{\C} \to \C^r$ sending $x \wedge y \mapsto (2\epsilon \psi_1(x, y),\dots,2\epsilon \psi_r(x, y))$ is surjective.
Choosing a linear right inverse yields elements $Z_1,\dots,Z_r \in [\mathfrak{u}_{\C,-1}, \mathfrak{u}_{\C,-1}] \subseteq \mathfrak{u}_{\C, -2}$ vanishing on $\Q(1), V, N, H_i, K_p, E_j$ and on every $H_{i,\C}$, such that $Z_\ell(\gamma_i) = -\frac{2}{\tau}\delta_{i\ell} T_i$.
Because $Z_\ell^2 = 0$ on $M_{i,\C}$ (and every $Z_\ell$ is nilpotent on $\mathbf{H}_{\C}$), setting
\[
  C_w := \exp\Bigl(\sum_{\ell=1}^r w_\ell Z_\ell\Bigr) \in R_u(M)(\C) \qquad (w \in \C^r)
\]
gives a polynomial family of unipotent elements with $C_0 = 1$ that fix $\Omega$, $q_i$, $u$, $\lambda_{i,p}(s_i)$, and all comparison entries of $E_1,\dots,E_s$, while sending $\gamma_i \mapsto \gamma_i - \frac{2 w_i}{\tau} T_i$.
Integrating $\theta_i$ (using $\int_{T_i} \theta_i = \tau$) gives $m_i \mapsto m_i - 2 w_i$, and substituting into~\eqref{eq:global-height-period} sends $\hhat_{L_i}(b) \mapsto \hhat_{L_i}(b) + w_i$.
\end{proof}

\begin{remark}[Adjoining Auxiliary Mixed Hodge Structures]\label{rem:adjoin-H}
In \Cref{sec:periods-volumes,sec:cm-extended,sec:min-pi-power}, we will occasionally adjoin additional finite-dimensional rational mixed Hodge structures $E_{\mathrm{aux}}$ (such as algebraic-pair realizations of competing periods $z \in P$) to $\mathbf{H}$ in~\eqref{eq:joint-system} that need not belong to classes~(1)--(3) of $F_0$.
Because the Tannakian surjection $R_u(\MT(\mathbf{H} \oplus E_{\mathrm{aux}})) \twoheadrightarrow R_u(\MT(\mathbf{H}))$ is surjective on weight-$(-1)$ Lie algebras, the proof of \Cref{lem:central-commutators}(i)--(iii) continues verbatim to produce weight-$(-1)$ lifts $X_x$ and central commutators $Z_\ell \in \mathfrak{u}_{\C,-2}$ whose exponential $C_w = \exp(\sum_{\ell=1}^r w_\ell Z_\ell)$ has the exact same action on $\Q(1), V, N, H_i, M_i, K_p, E_j$ (translating $y \mapsto y + w$) and acts as a polynomial unipotent matrix in $w$ on $E_{\mathrm{aux},\C}$ (since every $Z_\ell \in \mathfrak{u}_{\C,-2}$ is strictly weight-lowering and hence nilpotent on every finite-dimensional object in $\langle \mathbf{H} \oplus E_{\mathrm{aux}} \rangle^\otimes$).
\end{remark}

\begin{proof}[Proof of \Cref{prop:core-dense}]
By \Cref{lem:height-period-formula}, every $y_i := \hhat_{L_i}(b)$ lies in $\Frac(P)$.
Suppose for the sake of contradiction that $y_1,\dots,y_r$ satisfy a nonzero polynomial relation over $F_0$.
Since $F_0$ is the algebraic closure of the field generated by comparison entries of objects in classes~(1)--(3) of \Cref{def:F0}(i), taking the norm of the relation over a finite subfield yields a nonzero polynomial relation $P_0(y_1,\dots,y_r) = 0$ whose coefficients are rational functions over $k$ in the comparison entries of finitely many objects $E_1,\dots,E_s$ from classes~(1)--(3).
Form the joint system $\mathbf{H}$ of~\eqref{eq:joint-system} and let $M = \MT(\mathbf{H})$.
Substituting~\eqref{eq:global-height-period} into $P_0(y_1,\dots,y_r) = 0$ and clearing denominators (by multiplying by a power of $\det\Omega$, the nonzero denominators of the coefficients from $E_1,\dots,E_s$, and powers of determinants of comparison matrices) produces a polynomial identity over $k$ satisfied by the comparison matrix $c_{\mathbf{H}}$ of $\mathbf{H}$.

By \Cref{lem:subquotient-orbit} (applied to the ambient algebraic pairs realizing $M_i$, $K_p$, and $E_j$), this polynomial identity continues to hold at $c_{\mathbf{H}} \cdot g$ for every $g \in M(\C)$.
Take $g = C_w \in R_u(M)(\C)$ from \Cref{lem:central-commutators}(iii).
Every cleared denominator---including $\det\Omega$, all entries from $E_1,\dots,E_s$, and every block determinant (since $C_w$ is unipotent)---remains completely unchanged and hence nonzero under $C_w$, and all coefficients of $P_0$ remain fixed, while $y_i$ is replaced by $y_i + w_i$.
Dividing back by the unchanged denominators yields
\[
  P_0(y_1 + w_1,\dots,y_r + w_r) = 0 \qquad \forall (w_1,\dots,w_r) \in \C^r.
\]
Since the affine map $w \mapsto y + w$ is surjective onto $\C^r$, the polynomial $P_0$ must vanish identically, a contradiction.
\end{proof}

\subsection{Alternative 1-Motive Input and Projection-Height Interface}\label{subsec:companion-interface}

We conclude this section with two remarks of independent utility: a narrower upstream input when working over $k$ alone, and a clean interface corollary for algebraically projected heights.

\begin{remark}[Narrower 1-Motive Input over $k$]\label{rem:narrower-1motive}
If one seeks only the transcendence degree and relation ideal over $k$ (rather than over $F_0$), \Cref{thm:goel-torsor} can be replaced by Long and Le~Blanc's $1$-motive period theorem~\cite[Theorem~A and Proposition~5.2]{LL26One}, which relies on OpenAI's period orbit bound~\cite[Theorem~7.3]{OAI26Mon} and Mumford--Tate theorem for $1$-motives~\cite[Theorem~1.2]{OAI26MT} at the prime $2$.
To ensure compatible algebraic de~Rham realizations as required by~\cite[Proposition~5.2]{LL26One}, one cuts each smooth projective compactification of $G_i$ by general sufficiently ample hypersurfaces passing through $\{1, s_i\}$ with independent first-order jets at both points, removing finitely many additional points outside $\{1, s_i\}$ to obtain a smooth connected affine curve $C_i \subset G_i$ containing $\{1, s_i\}$.
The map $C_i \to B$ extends to the smooth completion $\overline{C}_i$, whose Jacobian maps onto $B$ (since its image contains $b$, which generates a dense subgroup of $B$).
Hence $H_1(C_i, \{1, s_i\}) \to M_i$ surjects onto $\gr^W_0$ and $\gr^W_{-1}$, and adjoining the fiber $\G_m \subset G_i$ over $0$ covers $\gr^W_{-2}$.
Applying~\cite[Proposition~5.2]{LL26One} to the curves $(C_i, \{1, s_i\})$ and the Kummer pairs $(\G_m, \{1, p\})$ yields the same orbit invariance under $C_w$.
This narrower input does not directly accommodate arbitrary pure geometric periods in $F_0$.
\end{remark}

For applications to modular Jacobians, Heegner points, and central $L$-derivatives---developed separately in a companion paper---it is convenient to package \Cref{thm:main} in the following projection-height form.

\begin{corollary}[Projection-Height Independence Interface]\label{cor:projection-interface}
Let $T_1,\dots,T_m$ be abelian varieties over $\Q$, each equipped with a $\Q$-polarization $\lambda_i$ (with associated symmetric $\Q$-line bundle $\frac{1}{2}(1,\lambda_i)^*\cP$, canonical height $\hhat_{\lambda_i}$, and symmetric pairing $\langle \cdot, \cdot \rangle_i$), a rational point $P_i \in T_i(\Q)$, and a Rosati self-adjoint idempotent $e_i \in \End^0_{\Q}(T_i) \otimes_{\Q} \Ralg$.
Extend $\langle \cdot, \cdot \rangle_i$ bilinearly to $T_i(\Q) \otimes_{\Z} \Ralg$, and set $Y_i := \langle P_i, e_i P_i \rangle_i \in \R$.
Assume that:
\begin{enumerate}
  \item $Y_i \neq 0$ for every $1 \le i \le m$; and
  \item for some prime $\ell$ and embedding $k \hookrightarrow \overline{\Q}_\ell$, the $\Gal(k/\Q)$-representations $e_i V_\ell(T_i)_{\overline{\Q}_\ell}$ ($1 \le i \le m$) are semisimple and have pairwise disjoint sets of irreducible constituents.
\end{enumerate}
Then $Y_1,\dots,Y_m$ belong to $\Frac(P)$, are algebraically independent over $F_0$, and satisfy
\[
  \trdeg_{\sP}\sP(e^{Y_1},\dots,e^{Y_m}) = m.
\]
\end{corollary}

\begin{proof}
Put $T := \prod_{i=1}^m T_i$, $P := (P_1,\dots,P_m) \in T(\Q)$, let $j : B := (\overline{\Z P}^{\Zar})^\circ \hookrightarrow T$, and write $j_i : B \to T_i$ for the $i$-th coordinate projection.
For any $u \in \End^0_{\Q}(T_i)$, the polarization identity
\[
  \langle P_i, u P_i \rangle_i = \frac{1}{4}\bigl(\hhat_{\lambda_i}((1+u)P_i) - \hhat_{\lambda_i}((1-u)P_i)\bigr)
\]
expresses $\langle P_i, u P_i \rangle_i$ as the canonical height of a symmetric $\Q$-line bundle on $T_i$ whose associated homomorphism $T_i \to T_i^\vee$ is $\lambda_i \circ \frac{u + u^\dagger}{2}$.
Extending $k$-linearly, each $Y_i = \langle P_i, e_i P_i \rangle_i$ is a $k$-linear combination of canonical heights of symmetric $\Q$-line bundles on $T_i$ evaluated at $P_i$, corresponding to the $k$-linear N\'eron--Severi class $D_i \in \NS(B)_{\Q} \otimes_{\Q} k$ whose induced homomorphism $B \to B^\vee$ in $\Hom^0(B, B^\vee) \otimes_{\Q} k$ is
\[
  \varphi_i := j_i^\vee \circ (\lambda_i e_i) \circ j_i.
\]
Choose $N \ge 1$ with $b := NP \in B(\Q)$ dense in $B$; then $N^2 Y_i$ is the value of $D_i$ at $b$, so $Y_i \neq 0$ implies $D_i \neq 0$ and hence $\varphi_i \neq 0$.
Because the $\ell$-adic Tate module representation is faithful on $\Hom^0(B, B^\vee) \otimes_{\Q} \overline{\Q}_\ell$, each induced map $V_\ell(\varphi_i) : V_\ell(B)_{\overline{\Q}_\ell} \to V_\ell(B^\vee)_{\overline{\Q}_\ell}$ is nonzero and factors through $e_i V_\ell(T_i)_{\overline{\Q}_\ell}$.
Hence $\im V_\ell(\varphi_i)$ is a nonzero $\Gal(k/\Q)$-subrepresentation of $V_\ell(B^\vee)_{\overline{\Q}_\ell}$ whose irreducible constituents all occur in $e_i V_\ell(T_i)_{\overline{\Q}_\ell}$.
By hypothesis~(ii), the images $\im V_\ell(\varphi_1),\dots,\im V_\ell(\varphi_m)$ have pairwise disjoint irreducible constituents and therefore form a direct sum inside $V_\ell(B^\vee)_{\overline{\Q}_\ell}$.
Consequently $\varphi_1,\dots,\varphi_m$---and hence $D_1,\dots,D_m$---are $k$-linearly independent in $\NS(B)_{\Q} \otimes_{\Q} k$.

Let $L_1,\dots,L_s$ be symmetric $\Q$-line bundles on $B$ whose classes form a $\Q$-basis of the $\Q$-subspace of $\NS(B)_{\Q}$ spanned by the finitely many rational components of $D_1,\dots,D_m$.
By \Cref{thm:main}, the heights $z_a := \hhat_{L_a}(b)$ ($1 \le a \le s$) lie in $\Frac(P)$ and are algebraically independent over $F_0$.
Since $D_1,\dots,D_m$ are $k$-linearly independent combinations of $c_1(L_1),\dots,c_1(L_s)$, the vector $(Y_1,\dots,Y_m)$ is obtained from $(z_1,\dots,z_s)$ by a full-row-rank $k$-linear transformation, so $Y_1,\dots,Y_m$ lie in $\Frac(P)$ and are algebraically independent over $F_0$.
In particular, any nontrivial $\Q$-linear combination of $Y_1,\dots,Y_m$ is transcendental over $F_0 \supset \cL$, so $r_{\cL}(Y_1,\dots,Y_m) = m$, and \Cref{thm:ll-schanuel}(ii) gives $\trdeg_{\sP}\sP(e^{Y_1},\dots,e^{Y_m}) = m$.
\end{proof}

\section{Orthogonality, Height Matrices, Regulators, and Exponentials}\label{sec:bertrand-silverman}

In this section we derive the arithmetic and transcendence applications of \Cref{sec:main-relations}: Bertrand's 1994 orthogonality conjecture (\Cref{subsec:bertrand-1994}), exact transcendence degrees of height matrices on simple abelian varieties (\Cref{subsec:height-matrices}), Silverman's single-value question, general-divisor reduction, and arbitrary-rank regulators (\Cref{subsec:silverman}; the non-CM witness of \Cref{thm:silverman}(iv) is verified in \Cref{subsec:witness-noncm}), the exponential half of \Cref{thm:main} and polynomials of heights (\Cref{subsec:silverman-multi}), Bertrand's single real-place question (\Cref{subsec:bertrand-real}), and Bertrand's complex elliptic-function Conjecture~(b) with its multi-point generalization (\Cref{subsec:bertrand-complex}).

\subsection{Bertrand's 1994 Orthogonality Conjecture}\label{subsec:bertrand-1994}

We first prove \Cref{thm:bertrand}(i), resolving the conjecture formulated by Bertrand in~\cite{Ber94} and recorded in~\cite[Slide~4]{Ber17}.

\begin{proof}[Proof of \Cref{thm:bertrand}(i)]
Let $A/\Q$ be an abelian variety, $\cP$ the normalized Poincar\'e bundle on $A \times A^\vee$, $(x,\xi) \in (A \times A^\vee)(\Q)$, and $B = (\overline{\Z(x,\xi)}^{\Zar})^\circ \subseteq A \times A^\vee$.
Because $[-1]^*_{A \times A^\vee} \cP \simeq \cP$, the Poincar\'e bundle is a symmetric line bundle defined over $\Q$ on $A \times A^\vee$.
Applying the single-height case ($m = 1$) of \Cref{thm:main} (already proved in \Cref{sec:main-relations} for the height part, with the exponential part proved below in \Cref{subsec:silverman-multi}) to $(A \times A^\vee, (x,\xi), \cP)$ yields
\[
  \hhat_{\cP}(x, \xi) = 0 \iff r = 0 \iff c_1(\cP|_B) = 0 \text{ in } H^2(B(\C), \Q).
\]
Whenever $c_1(\cP|_B) \neq 0$, we have $r = 1$, so $\hhat_{\cP}(x, \xi)$ is transcendental over $F_0$ and $\exp(\hhat_{\cP}(x,\xi))$ is transcendental over $\sP$.
Note that this argument allows $x$ or $\xi$ to have torsion components, and is insensitive to overall sign or normalization of the pairing.

If $A, x, \xi$ are defined over an arbitrary number field $K$, the same application of \Cref{thm:main} with $m = 1$ forms $T = \Res_{K/\Q}(A \times A^\vee)$ and the conjugate-averaged Poincar\'e class $D = [K:\Q]^{-1}\sum_{\sigma : K \hookrightarrow k} \pr_\sigma^* \cP^\sigma$, giving $\hhat_{\cP}(x,\xi) = 0 \iff c_1(D|_B) = 0$ on $B = (\overline{\Z(x,\xi)}^{\Zar})^\circ \subseteq T$.
\end{proof}

\subsection{Exact Transcendence Degrees of Height Matrices}\label{subsec:height-matrices}

We next prove \Cref{thm:silverman}(i), determining the exact transcendence degree of all height pairings generated by endomorphisms on $\Q$-simple abelian varieties and their products.

\begin{proof}[Proof of \Cref{thm:silverman}(i)]
Let $A/\Q$ be a $\Q$-simple abelian variety with a $\Q$-polarization $L$ (after clearing any positive integer denominator, which rescales all height pairings by a positive rational constant, represented by a symmetric ample line bundle $L \in \Pic(A)$ over $\Q$ with associated isogeny $\lambda = \phi_L : A \to A^\vee$), let $D = \End^0_{\Q}(A)$ (a finite-dimensional division algebra over $\Q$), and let $\dagger$ be the Rosati involution $u^\dagger = \lambda^{-1} u^\vee \lambda$ on $D$.
Let $P_1,\dots,P_s \in A(\Q)$ be left $D$-linearly independent in $A(\Q) \otimes_{\Z} \Q$, and put $P := (P_1,\dots,P_s) \in A^s(\Q)$.

\paragraph{Step 1: Zariski density of $\Z P$ in $A^s$.}
Let $B := (\overline{\Z P}^{\Zar})^\circ \subseteq A^s$, a $\Q$-abelian subvariety with inclusion $i : B \hookrightarrow A^s$.
Equip $A^s$ with the product $\Q$-polarization $\Lambda := \lambda^{\times s} : A^s \to (A^\vee)^s$.
The pullback $i^\vee \Lambda i : B \to B^\vee$ is a $\Q$-polarization and hence a $\Q$-isogeny, so $e := i(i^\vee \Lambda i)^{-1} i^\vee \Lambda \in \End^0_{\Q}(A^s)$ is an idempotent with image $B$ in the $\Q$-isogeny category.
If $B \subsetneq A^s$, then $1 - e \neq 0$, so composing $1 - e$ with at least one coordinate projection $\pr_j : A^s \to A$ produces a nonzero $\Q$-homomorphism $(d_1,\dots,d_s) \in D^s \setminus \{0\}$ vanishing on $B$.
Since $N P \in B(\Q)$ for some integer $N \ge 1$, this forces $\sum_{j=1}^s d_j P_j = 0$ in $A(\Q) \otimes_{\Z} \Q$, contradicting left $D$-independence of $P_1,\dots,P_s$.
Hence $B = A^s$.

\paragraph{Step 2: Spanning Hermitian matrices by symmetric line bundles.}
For any $d \in D$ and $x, y \in A(\Q)$, the identities $(d \times 1)^* \cP \simeq (1 \times d^\vee)^* \cP$, $\lambda d^\dagger = d^\vee \lambda$, and~\eqref{eq:poincare-height-id} give
\[
  \langle d x, y \rangle_L
  = \frac{1}{2}\hhat_{\cP}(d x, \lambda y)
  = \frac{1}{2}\hhat_{\cP}(x, d^\vee \lambda y)
  = \frac{1}{2}\hhat_{\cP}(x, \lambda d^\dagger y)
  = \langle x, d^\dagger y \rangle_L.
\]
Hence $\langle P_i, a P_j \rangle_L = \langle P_j, a^\dagger P_i \rangle_L$ for all $1 \le i,j \le s$ and $a \in D$.

Now consider the injective $\Q$-linear map
\[
  \NS(A^s/\Q)_{\Q} \longrightarrow \End^0_{\Q}(A^s) = M_s(D), \qquad M \longmapsto \Lambda^{-1} \phi_M,
\]
where $\NS(A^s/\Q)$ denotes $\Q$-rational classes; its image on symmetric classes lies in the $\Q$-vector space $\Herm_s(D, \dagger)$ of $s \times s$ matrices $(a_{ij})$ over $D$ satisfying $a_{ji} = a_{ij}^\dagger$.
Note that
\[
  \dim_{\Q} \Herm_s(D, \dagger) = s \dim_{\Q} D^{\dagger = 1} + \binom{s}{2}\dim_{\Q} D.
\]
For any row $f = (d_1,\dots,d_s) : A^s \to A$ with $d_j \in D$ (clearing denominators to make $f$ an honest $\Q$-morphism), the symmetric $\Q$-line bundle $f^* L$ satisfies $\Lambda^{-1} \phi_{f^* L} = \Lambda^{-1} f^\vee \lambda f = f^\dagger f$, whose $(i,j)$-entry is $d_i^\dagger d_j$, and its canonical height at $P$ is
\[
  \hhat_{f^* L}(P) = \hhat_L\Bigl(\sum_{i=1}^s d_i P_i\Bigr) = \sum_{i,j=1}^s \langle P_i, d_i^\dagger d_j P_j \rangle_L.
\]
The matrices $f^\dagger f$ span all of $\Herm_s(D, \dagger)$ over $\Q$:
\begin{itemize}
  \item For any $1 \le i \le s$ and $u \in D^{\dagger = 1}$, the matrix with $u$ in position $(i,i)$ and $0$ elsewhere is realized by $\frac{1}{4}((1+u)^\dagger(1+u) - (1-u)^\dagger(1-u))$ supported in slot $i$, corresponding to the height $\langle P_i, u P_i \rangle_L$.
  \item For any $1 \le i < j \le s$ and $a \in D$, taking $f$ with $1$ in slot $i$, $a$ in slot $j$, and $0$ elsewhere, and subtracting the two diagonal terms $(1)$ in slot $i$ and $(a)$ in slot $j$, yields the matrix with $a$ in position $(i,j)$, $a^\dagger$ in position $(j,i)$, and $0$ elsewhere, corresponding to the height $2\langle P_i, a P_j \rangle_L$.
\end{itemize}
Choosing a $\Q$-basis of $\Herm_s(D, \dagger)$ consisting of these diagonal and off-diagonal generators gives $\dim_{\Q} \Herm_s(D, \dagger)$ linearly independent symmetric $\Q$-line bundle classes in $\NS(A^s)_{\Q}$.
Since $B = A^s$, \Cref{thm:main} shows that the corresponding pairings are algebraically independent over $F_0$, and all algebraic relations among $\{\langle P_i, a P_j \rangle_L\}$ are generated by $\Q$-linearity in $a$ and $\langle P_i, a P_j \rangle_L = \langle P_j, a^\dagger P_i \rangle_L$.

\paragraph{Step 3: Products of pairwise $\Q$-non-isogenous $\Q$-simple factors.}
Let $A_1,\dots,A_t$ be pairwise $\Q$-non-isogenous $\Q$-simple abelian varieties over $\Q$, each equipped with a $\Q$-polarization $L_\alpha$ and left $D_\alpha$-independent points $P_{\alpha, 1},\dots,P_{\alpha, s_\alpha} \in A_\alpha(\Q)$ ($D_\alpha = \End^0_{\Q}(A_\alpha)$).
In the product $T = \prod_{\alpha=1}^t A_\alpha^{s_\alpha}$, the point $P = (P_{\alpha, j})$ again generates a Zariski-dense subgroup: any proper $\Q$-abelian subvariety $B \subsetneq T$ admits via its complementary projection a nonzero $\Q$-homomorphism $T \to A_\alpha$ vanishing on $B$ for some $\alpha$; since $\Hom_{\Q}(A_\beta, A_\alpha) = 0$ for $\beta \neq \alpha$, this morphism factors through $A_\alpha^{s_\alpha}$, contradicting Step~1 on the $\alpha$-th block.
(Notice that this holds even if some $A_\alpha$ and $A_\beta$ become isogenous over $k = \Qb$.)
Since $\NS(T)_{\Q} \supseteq \bigoplus_{\alpha=1}^t \NS(A_\alpha^{s_\alpha})_{\Q}$, applying \Cref{thm:main} on $T$ yields joint algebraic independence over $F_0$ of all blocks simultaneously.
\end{proof}

\begin{remark}[Qualitative Strengthening of Bertrand--Serre Orthogonality]\label{rem:serre-qualitative}
Taking $s = 1, 2$ in \Cref{thm:silverman}(i) gives a complete qualitative classification of height orthogonality on a $\Q$-simple polarized abelian variety $(A, L)/\Q$: if $x, y \in A(\Q)$ are left $D$-independent modulo torsion, then $\langle x, y \rangle_L$ is transcendental over $F_0$ (in particular nonzero); if $x$ is non-torsion and $y = u x$ in $A(\Q) \otimes \Q$ ($u \in D$), then $\langle x, y \rangle_L = \langle x, \frac{u + u^\dagger}{2} x \rangle_L$ vanishes if and only if $u + u^\dagger = 0$ (Rosati anti-symmetry).
In particular, when $\End^0_{\Q}(A) = \Q$, two non-torsion rational points are never orthogonal---generalizing Serre's question for elliptic curves over $\Q$~\cite{Ser89,Gei26} to all $\Q$-simple abelian varieties with trivial $\Q$-endomorphism algebra.
\end{remark}

\subsection{Silverman's Single-Value Question, General Divisors, and Regulators}\label{subsec:silverman}

We now prove parts~(ii) and~(iii) of \Cref{thm:silverman}, and record the reduction of arbitrary (non-symmetric) divisors to \Cref{thm:main}.

\begin{proof}[Proof of \Cref{thm:silverman}(ii) and~(iii)]
\emph{Part~(ii): Symmetric ample case.}
Let $A/K$ be an abelian variety over a number field $K$, $L$ a symmetric ample line bundle on $A$, and $P \in A(K)$ a non-torsion point.
By positive definiteness of the canonical height for symmetric ample bundles~\cite[Theorem~5.4]{Sil24}, we have $\hhat_L(P) > 0$.
Applying \Cref{thm:main} with $m = 1$ forces $r = 1$ (since $r = 0$ would imply $\hhat_L(P) = 0$), so $\hhat_L(P)$ is transcendental over $F_0$.
Notice that transcendence of $\exp(\hhat_L(P))$ over $k$ already follows without \Cref{thm:ll-schanuel}: if $\exp(\hhat_L(P)) \in k^\times$, then $\hhat_L(P) \in \cL \subset F_0$, contradicting transcendence over $F_0$; transcendence of $\exp(\hhat_L(P))$ over the larger field $\sP$ follows from \Cref{thm:ll-schanuel}(ii) since $\hhat_L(P) \in \Frac(P) \subset \sP$ and $\hhat_L(P) \notin \cL$.

\emph{Part~(ii): Zero-value counterexample for non-symmetric ample divisors.}
Under~\cite[Definition~5.3]{Sil24}, an arbitrary divisor $D$ has canonical height $\hhat_{A,D}(P) = \frac{1}{2}\hhat_{A, D + D^-}(P) + \frac{1}{2}\hhat_{A, D - D^-}(P)$ where $D^- = [-1]^* D$.
Let $E/K$ be an elliptic curve with origin $O$, let $R \in E(K)$ be any non-torsion point, and consider the ample divisor $D := [R] = t_{-R}^* [O]$ of degree $1$.
Then $D + D^- = [R] + [-R] \sim 2[O]$, while $\frac{1}{2}(D - D^-) = \frac{1}{2}([R] - [-R]) \sim [R] - [O] = t_{-R}^*[O] - [O] = \phi_{[O]}(-R)$.
By~\eqref{eq:poincare-height-id} and~\eqref{eq:poincare-antisym},
\[
  \hhat_{E, [R]}(P)
  = \hhat_{E, [O]}(P) + \bigl(\hhat_{E, [O]}(P - R) - \hhat_{E, [O]}(P) - \hhat_{E, [O]}(R)\bigr)
  = \hhat_{E, [O]}(P - R) - \hhat_{E, [O]}(R).
\]
Evaluating at the non-torsion point $P = 2R$ gives $\hhat_{E, [R]}(2R) = \hhat_{E,[O]}(R) - \hhat_{E,[O]}(R) = 0$ and $\exp(\hhat_{E,[R]}(2R)) = 1$.
Thus the symmetry assumption in~\cite[Supplementary Material~5.7]{Sil24} cannot be omitted when keeping the linear term of~\cite[Definition~5.3]{Sil24}.

\emph{Part~(iii): Arbitrary-rank regulators.}
Let $A/K$ be an abelian variety, $L$ a symmetric ample line bundle on $A$, and $P_1,\dots,P_m \in A(K)$ ($m \ge 1$) linearly independent modulo torsion.
By positive definiteness of $\langle \cdot, \cdot \rangle_L$ on $(A(K)/A(K)_{\tors}) \otimes \R$, the Gram matrix $Y = (\langle P_i, P_j \rangle_L)_{1 \le i,j \le m}$ is real symmetric positive definite, so $R = \det Y > 0$.
Each entry $Y_{ij} = \frac{1}{2}(\hhat_L(P_i + P_j) - \hhat_L(P_i) - \hhat_L(P_j))$ is a $\Q$-linear combination of symmetric canonical heights on $A$.
Applying \Cref{thm:main} to the finite collection of heights $\{\hhat_L(P_i), \hhat_L(P_i + P_j) : 1 \le i \le j \le m\}$ yields a $\Q$-basis $t_1,\dots,t_r$ of the $\Q$-span of the entries $Y_{ij}$ that is algebraically independent over $F_0$ (with $r \ge 1$ since $R > 0$).
Writing each $Y_{ij}$ as a $\Q$-linear form in $t_1,\dots,t_r$, the determinant $R = Q(t_1,\dots,t_r)$ is the evaluation of a homogeneous polynomial $Q \in \Q[T_1,\dots,T_r]$ of degree $m \ge 1$.
Since $Q(t_1,\dots,t_r) = R > 0$, we have $Q \neq 0$.
Because $t_1,\dots,t_r$ are algebraically independent over $F_0$ and $Q$ is nonconstant, $R = Q(t_1,\dots,t_r)$ is transcendental over $F_0$ (any nonzero $F(Z) \in F_0[Z]$ of degree $d \ge 1$ yields $F(Q(T)) \in F_0[T_1,\dots,T_r]$ with nonzero leading homogeneous term of degree $md$).
Finally, $R \in \Frac(P) \subset \sP$ and $R \notin F_0 \supset \cL$, so \Cref{thm:ll-schanuel}(ii) shows that $\exp(R)$ is transcendental over $\sP$.
\end{proof}

\begin{proposition}[Reduction of Arbitrary Non-Symmetric Divisors to \texorpdfstring{\Cref{thm:main}}{Theorem 1.1}]\label{prop:general-divisors}
Let $(A_i, P_i, D_i)_{i=1}^m$ be any finite family of abelian varieties $A_i/k$, points $P_i \in A_i(k)$, and arbitrary (possibly non-symmetric) rational line bundles $D_i \in \Pic(A_i)\otimes\Q$.
Decompose $D_i = D_{i,+} + D_{i,-}$ into symmetric and anti-symmetric parts, and choose a positive integer $n_i$ so that $\xi_i := n_i D_{i,-} \in \Pic^0(A_{i,k}) = A_i^\vee(k)$.
Then on $A_i \times A_i^\vee$, the symmetric rational line bundle $\widetilde{D}_i := p_1^* D_{i,+} + n_i^{-1} \cP_{A_i}$ satisfies
\[
  \hhat_{D_i}(P_i) = \hhat_{\widetilde{D}_i}(P_i, \xi_i).
\]
Consequently, \Cref{thm:main} applies verbatim to $(\hhat_{D_1}(P_1),\dots,\hhat_{D_m}(P_m))$ via the data $(A_i \times A_i^\vee, (P_i, \xi_i), \widetilde{D}_i)_{i=1}^m$; in particular, every general canonical height $\hhat_D(P)$ is either $0$ or transcendental over $F_0$ (in which case $\exp(\hhat_D(P))$ is transcendental over $\sP$).
\end{proposition}

\begin{proof}
Immediate from~\eqref{eq:poincare-antisym} and $\Q$-linearity of canonical heights:
\[
  \hhat_{D_i}(P_i)
  = \hhat_{D_{i,+}}(P_i) + \frac{1}{n_i} \hhat_{\xi_i}(P_i)
  = \hhat_{D_{i,+}}(P_i) + \frac{1}{n_i} \hhat_{\cP_{A_i}}(P_i, \xi_i)
  = \hhat_{\widetilde{D}_i}(P_i, \xi_i).
\]
Equivalently, choosing a symmetric ample bundle $L_i$ on $A_i$ and $(m_i, R_i) \in \Z_{\ge 1} \times A_i(k)$ with $\phi_{L_i}(R_i) = m_i D_{i,-}$ realizes $\hhat_{D_i}(P_i)$ on $A_i \times A_i$ at $(P_i, R_i)$ via $p_1^* D_{i,+} + m_i^{-1}(\mu^* L_i - p_1^* L_i - p_2^* L_i)$.
\end{proof}

\subsection{Joint Exponentials, Relation Ideals, and Polynomials of Heights}\label{subsec:silverman-multi}

We now complete the proof of \Cref{thm:main} (the exponential equations~\eqref{eq:main-exp-trdeg} and the Laurent ideal) and record its extension to arbitrary polynomials of heights, thereby providing the exact replacement for Silverman's~\cite[Question~5.8]{Sil24}.

\begin{proof}[Completion of the proof of \Cref{thm:main}]
Let $y_1,\dots,y_m$, $d_1,\dots,d_m$, $r$, and $\Lambda = \{a \in \Z^m : \sum_{i=1}^m a_i d_i = 0\}$ be as in \Cref{thm:main}.
By \Cref{sec:main-relations}, every $y_i$ lies in $\Frac(P) \subset \sP$, and $\trdeg_{F_0} F_0(y_1,\dots,y_m) = r$.
We first compute the $\Q$-rank $r_{\cL}(y) = \dim_{\Q} \Span_{\Q}\{y_1 + \cL,\dots,y_m + \cL\}$ in $\C/\cL$.
If $a \in \Q^m$ satisfies $\sum_{i=1}^m a_i y_i \in \cL$, then since $\cL \subset F_0$, the linear form $\sum_{i=1}^m a_i y_i$ lies in $F_0$; by the height ideal of \Cref{thm:main}, this forces $\sum_{i=1}^m a_i d_i = 0$ (and $\sum_{i=1}^m a_i y_i = 0$).
Hence $r_{\cL}(y) = \dim_{\Q}\langle d_1,\dots,d_m\rangle = r$.
Because every $y_i \in \sP$ is trivially algebraic over $\sP(e^{y_1},\dots,e^{y_m})$, \Cref{thm:ll-schanuel}(ii) gives
\[
  \trdeg_{\sP} \sP(e^{y_1},\dots,e^{y_m}) = r_{\cL}(y) = r.
\]
Since $k(y_1,\dots,y_m) \subseteq \sP$, the additivity of transcendence degree gives the lower bound
\[
  \trdeg_k k(y, e^y)
  = \trdeg_k k(y) + \trdeg_{k(y)} k(y, e^y)
  \ge r + \trdeg_{\sP} \sP(e^y)
  = 2r.
\]
Conversely, after relabeling so that $d_1,\dots,d_r$ form a $\Q$-basis of $\Span_{\Q}\{d_1,\dots,d_m\}$, each $y_j$ ($j > r$) is a $\Q$-linear combination of $y_1,\dots,y_r$, so there is a positive integer $N$ such that $e^{N y_j}$ is a Laurent monomial in $e^{y_1},\dots,e^{y_r}$.
Hence $k(y, e^y)$ is algebraic over $k(y_1,\dots,y_r, e^{y_1},\dots,e^{y_r})$, giving $\trdeg_k k(y, e^y) \le 2r$ and proving~\eqref{eq:main-exp-trdeg}.

Finally, consider the evaluation homomorphism
\[
  \mathrm{ev} : F_0[T_1,\dots,T_m, U_1^{\pm 1},\dots,U_m^{\pm 1}] \longrightarrow \C,
  \qquad T_i \longmapsto y_i, \quad U_i \longmapsto e^{y_i}.
\]
Because $\Lambda = \ker(\Z^m \to H^2(B(\C),\Q))$ is the kernel of a map into a torsion-free group, $\Lambda$ is a saturated sublattice of $\Z^m$ of rank $m - r$, so $\Z^m/\Lambda \simeq \Z^r$ is free.
Choose a $\Z$-basis $v_1,\dots,v_{m-r}$ of $\Lambda$ and extend it to a $\Z$-basis $v_1,\dots,v_m$ of $\Z^m$, defining a unimodular matrix $M \in \GL_m(\Z)$ whose rows are $v_1,\dots,v_m$.
Applying the simultaneous linear change of variables $T' = M T$ and Laurent monomial automorphism $U' = U^M$ of $F_0[T, U^{\pm 1}]$, the ideal $I := (\sum_i a_i T_i,\; U^a - 1 : a \in \Lambda)$ transforms to
\[
  I' = (T'_1,\dots,T'_{m-r},\; U'_1 - 1,\dots,U'_{m-r} - 1).
\]
For every $a \in \Lambda$, we have $a \cdot y = 0$ in $\R$ and hence $e^{a \cdot y} = e^0 = 1$, so $I \subseteq \ker(\mathrm{ev})$.
Passing to the quotient by $I'$ leaves the Laurent polynomial ring $F_0[T'_{m-r+1},\dots,T'_m, (U'_{m-r+1})^{\pm 1},\dots,(U'_m)^{\pm 1}]$ in $2r$ variables, which evaluates at $r$ independent heights $y'_1,\dots,y'_r$ (algebraically independent over $F_0$) and their exponentials $e^{y'_1},\dots,e^{y'_r}$ (algebraically independent over $\sP \supseteq F_0(y'_1,\dots,y'_r)$).
Hence no further polynomial relation holds, so $\ker(\mathrm{ev}) = I$.
In the ordinary polynomial ring $F_0[T_1,\dots,T_m, U_1,\dots,U_m]$, the relation ideal is the contraction $I \cap F_0[T, U]$.
\end{proof}

\begin{remark}[Sufficient Conditions for Full Rank $r = \sum_i r_i$ in Silverman's Question~5.8]\label{rem:silverman-58-sufficient}
In~\cite[Question~5.8]{Sil24}, one takes abelian varieties $A_1,\dots,A_n$ over a number field $K$, ample (say symmetric) divisors $D_1,\dots,D_n$, and $\Z$-linearly independent points $P_{i,1},\dots,P_{i,r_i} \in A_i(K)$.
While the literal $\Z$-independence hypothesis fails both for CM curves over $\Q(i)$~\cite[\S15]{Gei26} and for non-CM curves over $\Q(\sqrt{7})$ (\Cref{thm:silverman}(iv), verified in \Cref{subsec:witness-noncm}), \Cref{thm:main} yields the maximum possible transcendence degree $\sum_i r_i$ (and $2\sum_i r_i$ with exponentials) under clean geometric conditions:
\begin{enumerate}
  \item Over $K = \Q$, if $A_1,\dots,A_n$ are pairwise $\Q$-non-isogenous $\Q$-simple abelian varieties and each tuple $(P_{i,1},\dots,P_{i,r_i})$ is left $\End^0_{\Q}(A_i)$-linearly independent modulo torsion, then \Cref{thm:silverman}(i) gives $r = \sum_i r_i$.
  \item Over an arbitrary number field $K$, if each $A_i$ is geometrically simple, the conjugates $\{A_i^\sigma\}_{1 \le i \le n,\, \sigma : K \hookrightarrow k}$ are pairwise geometrically non-isogenous, and each tuple $(P_{i,1},\dots,P_{i,r_i})$ is left $\End^0_k(A_i)$-linearly independent modulo torsion, then the same projection argument on $T_k = \prod_{i,\sigma} (A_i^\sigma)^{r_i}$ gives $B = T$ and $r = \sum_i r_i$.
\end{enumerate}
\end{remark}

\begin{corollary}[Exponentials of Arbitrary Height Polynomials]\label{cor:poly-exponentials}
In the setting of \Cref{thm:main}, let $\Lambda^\perp := \{v \in \C^m : a \cdot v = 0\ \forall a \in \Lambda\}$, and let $p_1,\dots,p_\ell \in F_0[T_1,\dots,T_m]$ be polynomials whose restrictions $p_1|_{\Lambda^\perp},\dots,p_\ell|_{\Lambda^\perp}$ are $\Q$-linearly independent modulo constants $F_0$.
Then $\exp(p_1(y)),\dots,\exp(p_\ell(y))$ are algebraically independent over $\sP$.
\end{corollary}

\begin{proof}
Every $p_j(y)$ lies in $F_0(y) \subseteq \sP$.
If $c_1,\dots,c_\ell \in \Q$ are not all zero, then $q := \sum_{j=1}^\ell c_j p_j$ has nonconstant restriction to $\Lambda^\perp$.
Since the evaluation kernel of $y$ in $F_0[T_1,\dots,T_m]$ is the ideal of $\Lambda^\perp$, $q(y)$ is transcendental over $F_0 \supset \cL$, and in particular $q(y) \notin \cL$.
Hence $r_{\cL}(p_1(y),\dots,p_\ell(y)) = \ell$, and \Cref{thm:ll-schanuel}(ii) gives $\trdeg_{\sP} \sP(e^{p_1(y)},\dots,e^{p_\ell(y)}) = \ell$.
\end{proof}

\subsection{Bertrand's Single Real-Place Question}\label{subsec:bertrand-real}

We now prove \Cref{thm:bertrand}(ii), answering Bertrand's single real-place question~\cite[Slide~6]{Ber17}.
Unlike the global height theorem over a number field, this statement operates at a \emph{single} real embedding $w : K \hookrightarrow \R$ without averaging over conjugates, and does not extend to an arbitrary complex place (compare~\cite[Slide~8]{Ber17}).

\begin{proof}[Proof of \Cref{thm:bertrand}(ii)]
Embed $K \hookrightarrow \R$ via the given real place $w$, and let $B = (\overline{\Z(x,\xi)}^{\Zar})^\circ \subseteq A \times A^\vee$ (an abelian subvariety defined over $K$).
We may assume $c_1(\cP|_B) \neq 0$ (otherwise there is nothing to prove); in particular, $\dim B = g \ge 1$.
Let $N := [\overline{\Z(x,\xi)}^{\Zar} : B] \ge 1$, so that $b := (Nx, N\xi) \in B(K)$ generates a Zariski-dense subgroup of $B$; hence $b$ has infinite order ($b \neq 0$), and every lift of $b$ to a $\G_m$-extension of $B$ is distinct from $1$.
We first transport $s \in G_\xi(K)$ to a point above $Nx$ in $G_{N\xi}(K)$ using the two directions of the Poincar\'e biextension:
\begin{enumerate}
  \item Multiplying by $N$ inside the group $G_\xi(K)$ yields $s' := N \cdot_{G_\xi} s \in G_\xi(K)$ above $Nx \in A(K)$, with $\lambda_w^{(\xi)}(s') = N \lambda_w^{(\xi)}(s)$ by additivity of $\lambda_w^{(\xi)}$.
  \item In $\Ext^1_K(A, \G_m) \simeq A^\vee(K)$, the extension $G_{N\xi}$ is the pushout $[N]_* G_\xi$ along $z \mapsto z^N$ on $\G_m$, equipped with a canonical morphism of $K$-algebraic groups $\pi_N : G_\xi \to G_{N\xi}$ covering $\id_A$ and inducing $z \mapsto z^N$ on $\G_m$.
  Set $s'' := \pi_N(s') \in G_{N\xi}(K)$ above $Nx$.
  On $\R^\times = K_w^\times$, the composite $\lambda_w^{(N\xi)} \circ \pi_N : G_\xi(\R) \to \R$ equals $N \log|\cdot|_w$.
  Since $G_\xi(\R)/\R^\times = A(\R)$ (by Hilbert's Theorem~90) is compact, the continuous extension of $N \log|\cdot|_w$ to $G_\xi(\R)$ is unique, so $\lambda_w^{(N\xi)} \circ \pi_N = N \lambda_w^{(\xi)}$ and hence
  \[
    \lambda_w^{(N\xi)}(s'') = N^2 \lambda_w^{(\xi)}(s).
  \]
\end{enumerate}

Let $a : B \to A$ and $c : B \to A^\vee$ denote the two coordinate projections, and let $G_B := a^* G_{N\xi} \in \Ext^1_K(B, \G_m)$ be the pullback extension, classified by $a^\vee(N\xi) = a^\vee(c(b)) \in B^\vee(K)$.
The pair $(b, s'')$ defines a point $\tilde{s} \in G_B(K)$ above $b \in B(K)$.
Because the canonical morphism $\tilde{a} : G_B \to G_{N\xi}$ restricts to the identity on $\G_m$ and $B(\R)$ is compact, uniqueness of $\lambda_w$ gives $\lambda_w^{(G_B)}(\tilde{s}) = \lambda_w^{(N\xi)}(s'') = N^2 \lambda_w^{(\xi)}(s)$.

Now apply the real-place construction of \Cref{subsec:real-formula} directly over the real subfield $w(K) \subset \R$: choose $K$-bases of invariant $1$-forms $\omega_1,\dots,\omega_g$ on $B$ and $\theta$ on $G_B$ (restricting to $dz/z$ on $\G_m$), a $\Q$-basis $a_1,\dots,a_g$ of $H_1(B(\C),\Q)^{\kappa=+1}$ with unique $\kappa$-invariant lifts $\widetilde{a}_k \in H_1(G_B(\C),\Q)^{\kappa=+1}$, and $\kappa$-invariant relative chains $\delta \in H_1(B(\C), \{0, b\}; \Q)$ and $\gamma \in H_1(G_B(\C), \{1, \tilde{s}\}; \Q)$.
Exactly as in \Cref{lem:height-period-formula}, we obtain
\[
  N^2 \lambda_w^{(\xi)}(s) = \lambda_w^{(G_B)}(\tilde{s}) = m - q \Omega^{-1} u,
\]
where $\Omega, q, u$ belong to pure or two-weight objects in $F_0$ and $m = \int_\gamma \theta$.

Form the joint Mumford--Tate group $M$ of $H_1(G_B, \{1, \tilde{s}\})$, $\Q(1)$, and any finite list of coefficient objects from $F_0$.
Because $\Z b$ is Zariski dense in $B$, the proof of \Cref{lem:central-commutators}(i) gives for every $v_1 \in H_1(B,\C)$ a weight-$(-1)$ element $X_{v_1} \in \mathfrak{u}_{\C,-1}$ acting as $1 \mapsto v_1$ on $\gr^W_0 \to \gr^W_{-1}$.
The Cartier dual of $[0 \to G_B]$ is $[\Z \xrightarrow{1 \mapsto a^\vee c(b)} B^\vee]$, and the morphism $(\id_{\Z}, a^\vee c) : [\Z \xrightarrow{1 \mapsto b} B] \to [\Z \xrightarrow{1 \mapsto a^\vee c(b)} B^\vee]$ yields the pairing $N \otimes H_1(G_B) \to \Q(1)$ whose middle block on $H_1(B) \otimes H_1(B)$ is
\[
  (v_1, v_2) \longmapsto \epsilon_1 \langle v_2, (a^\vee c)_* v_1 \rangle_{B \times B^\vee} = \epsilon_1 \langle a_* v_2, c_* v_1 \rangle_{\cP},
\]
where $\langle \cdot, \cdot \rangle_{\cP}$ is the canonical duality pairing between $H_1(A)$ and $H_1(A^\vee)$.
Therefore $X_{v_1}$ acts on $H_1(G_B)_{\C}$ via $v_2 \mapsto \epsilon \langle a_* v_2, c_* v_1 \rangle_{\cP} T$, and for any $v_1, v_2 \in H_1(B,\C)$ the commutator $[X_{v_1}, X_{v_2}] \in \mathfrak{u}_{\C,-2}$ kills all of $F_0$ as well as $\Omega, q, u$, while acting on $\gamma$ by
\[
  [X_{v_1}, X_{v_2}](\gamma) = \epsilon \bigl(\langle a_* v_2, c_* v_1 \rangle_{\cP} - \langle a_* v_1, c_* v_2 \rangle_{\cP}\bigr) T.
\]
On $A \times A^\vee$, $c_1(\cP) \in H^2(A \times A^\vee, \Q)$ lies purely in the K\"unneth cross-term $H^1(A) \otimes H^1(A^\vee)$ (as $\cP$ is trivial along both axes), where it coincides with $\langle \cdot, \cdot \rangle_{\cP}$.
Pulling back along $(a, c) : B \to A \times A^\vee$, the alternating form $c_1(\cP|_B)(v_1, v_2)$ equals $\pm(\langle a_* v_2, c_* v_1 \rangle_{\cP} - \langle a_* v_1, c_* v_2 \rangle_{\cP})$.
Thus, if $c_1(\cP|_B) \neq 0$, then exponentiating $[X_{v_1}, X_{v_2}]$ translates $m$ (and hence $\lambda_w^{(\xi)}(s)$) by an arbitrary complex number while fixing $q, \Omega, u$ and all periods in $F_0$.
By \Cref{lem:subquotient-orbit}, $\lambda_w^{(\xi)}(s)$ is transcendental over $F_0$, contradicting $\lambda_w^{(\xi)}(s) \in F_0$.
Hence $c_1(\cP|_B) = 0$.
\end{proof}

\subsection{Bertrand's Complex Elliptic-Function Conjecture (b)}\label{subsec:bertrand-complex}

We now prove \Cref{thm:bertrand}(iii) (Bertrand's~\cite[Slide~8, Conjecture~(b)]{Ber17}) and its multi-point generalization.
Recall the setting: $E/k$ is an elliptic curve with algebraic Weierstrass model and invariant differential $\omega$, uniformized by $\exp_E : \C/\Lambda \xrightarrow{\sim} E(\C)$ with $\exp_E^* \omega = dz$, Weierstrass functions $\wp, \zeta, \sigma$ (normalized by $\sigma'(0) = 1$), algebraic points $P = \exp_E(u)$ and $Q = \exp_E(v)$ with $u, v, u+v \notin \Lambda$, and a nonzero homology class $a \in H_1(E(\C),\Z)\setminus\{0\}$ with period $\omega_a = \int_a \omega$ and quasi-period $\eta_a = \zeta(z + \omega_a) - \zeta(z)$.

\begin{proof}[Proof of \Cref{thm:bertrand}(iii)]
We divide the argument into three steps.

\paragraph{Step 1: Period representation of $F_a(u, v)$.}
Consider Serre's meromorphic function (see~\cite[(1.6)--(1.10)]{Ber19})
\[
  f_v(z) := \frac{\sigma(z + v)}{\sigma(v)\sigma(z)} e^{-\zeta(v) z},
\]
which satisfies the logarithmic derivative and quasi-periodicity identities
\[
  \frac{f'_v(z)}{f_v(z)} = \zeta(z + v) - \zeta(z) - \zeta(v) = \frac{1}{2}\frac{\wp'(z) - \wp'(v)}{\wp(z) - \wp(v)},
  \qquad
  f_v(z + \omega_a) = f_v(z) e^{\eta_a v - \omega_a \zeta(v)}.
\]
Let $L := \cO_E([0] - [-Q]) \in \Pic^0(E_k)$ rigidified at $0$, and let $G := L^\times \in \Ext^1_k(E, \G_m)$ be the corresponding semiabelian extension.
Choose the rational section $s$ of $L$ with divisor $[0] - [-Q]$ normalized at $0$ so that $\lim_{z \to 0} z^{-1} s(\exp_E z)$ equals the rigidification at $0$.
Since $f_v(z) = z^{-1} + O(z)$ near $z = 0$ and has a simple zero at $z = -v$, the map
\[
  \exp_G : \C^2 \longrightarrow G(\C), \qquad (t, z) \longmapsto e^t f_v(z)\, s(\exp_E z)
\]
extends holomorphically across $z \in \Lambda$ and $z \in -v + \Lambda$, sends $(0, 0)$ to the identity $1 \in G(k)$, and is a surjective group homomorphism with invertible differential: indeed, for $(t_1, z_1), (t_2, z_2) \in \C^2$, the ratio of $\exp_G(t_1,z_1)\exp_G(t_2,z_2)$ to $\exp_G(t_1+t_2, z_1+z_2)$ is a nowhere-vanishing holomorphic function of $(z_1, z_2)$ whose quasi-periodicity multipliers cancel, hence descends to the compact variety $E(\C)^2$ and equals $1$ by evaluating at $z_1 = 0$.
In the fiber coordinate $w$ along the rational trivialization $s$, the algebraic $1$-form
\[
  \theta := \frac{dw}{w} - \frac{f'_v(z)}{f_v(z)}\, dz
\]
pulls back under $\exp_G$ to $dt$ (an invariant regular $1$-form on $G$, defined over $k$ without requiring $\zeta(v)$ to be algebraic).

Because $u, v, u+v \notin \Lambda$, the point $s(P) \in G(k)$ is well-defined and nonzero.
For any chosen branch of $\log\frac{\sigma(u+v)}{\sigma(u)\sigma(v)}$, set
\[
  m := \zeta(v) u - \log\frac{\sigma(u+v)}{\sigma(u)\sigma(v)},
  \qquad
  q := \omega_a \zeta(v) - \eta_a v.
\]
Then $\exp_G(m, u) = s(P)$ and $\exp_G(q, \omega_a) = 1$, so we obtain a relative path $\gamma \in H_1(G(\C), \{1, s(P)\}; \Z)$ lifting $u$ with $\int_\gamma \theta = m$ and a closed loop $\widetilde{a} \in H_1(G(\C), \Z)$ lifting $a$ with $\int_{\widetilde{a}} \theta = q$.
Consequently,
\begin{equation}\label{eq:Fa-period}
  -F_a(u, v) = -\log\frac{\sigma(u+v)}{\sigma(u)\sigma(v)} + \frac{\eta_a}{\omega_a} u v = m - q\,\frac{u}{\omega_a},
\end{equation}
which in particular places $F_a(u, v)$ in $\Frac(P) \subset \sP$.

\paragraph{Step 2: Quadratic variation under weight-$(-1)$ unipotent lifts.}
Put $B := (\overline{\Z(P, Q)}^{\Zar})^\circ \subseteq E^2$, let $V := H_1(E(\C), \Q)$, let $l : V_{\C} \to \C$ be integration of $\omega$, and let $\psi \in \bigwedge^2 V^\vee$ be the alternating form of the principal polarization on $E$.
Form the joint Mumford--Tate group $M$ of $H_1(G, \{1, s(P)\})$, $H_1(E^2, \{(0,0), (P,Q)\})$, $\Q(1)$, and any finite list of coefficient objects from $F_{\ev}$ (classes~(1) and~(3) of \Cref{def:F0}(i)).
Exactly as in \Cref{lem:central-commutators}(i), the image of $\mathfrak{u}_{\C,-1}$ on $H_1(E^2, \{(0,0), (P,Q)\})_{\C}$ is precisely $H_1(B)_{\C} \subseteq V_{\C} \oplus V_{\C}$: the quotient by $H_1(B)$ splits rationally because a positive multiple of $(P, Q)$ lies in $B$, whereas no proper abelian subvariety $B' \subsetneq B$ can split the extension.

Fix any $x = (x_1, x_2) \in H_1(B)_{\C}$ and lift it to an element $X \in \mathfrak{u}_{\C, -1}$.
Since $G$ is classified by $\cO_E([0] - [-Q]) = -\phi_{[O]}(Q) \in E^\vee(k)$, its Cartier dual $[\Z \xrightarrow{1 \mapsto \cO_E([0]-[-Q])} E^\vee]$ is identified with $[\Z \xrightarrow{1 \mapsto Q} E]$ via $-\phi_{[O]} : E \xrightarrow{\sim} E^\vee$, so on $H_1(G, \{1, s(P)\})_{\C}$ the operator $X$ induces the adjacent graded maps $1 \mapsto x_1$ and $v \mapsto \epsilon \psi(x_2, v) T$ for a fixed sign $\epsilon \in \{\pm 1\}$.
Apply $\exp(t X) = 1 + t X + \frac{1}{2} t^2 X^2$ ($t \in \C$) to all chains:
\begin{itemize}
  \item Every object in $F_{\ev}$ is either pure (killed by $\mathfrak{u}$) or has only even weights (killed by the odd-weight operator $X \in \mathfrak{u}_{\C, -1}$), so $\exp(t X)$ fixes all of $F_{\ev}$ as well as $\omega_a = l(a)$.
  \item We have $u(t) = u + t\,l(x_1)$, $q(t) = q + t\,\epsilon \tau \psi(x_2, a)$, and $X^2 \gamma = \epsilon \psi(x_2, x_1) T$, so $[t^2]\, m(t) = \frac{1}{2}\epsilon \tau \psi(x_2, x_1)$.
\end{itemize}
Substituting into~\eqref{eq:Fa-period}, the coefficient of $t^2$ in $-F_a(u, v)(t)$ is
\begin{equation}\label{eq:Fa-quad}
  [t^2]\bigl(-F_a(u, v)(t)\bigr)
  = \epsilon \tau \left(\frac{1}{2}\psi(x_2, x_1) - \psi(x_2, a)\frac{l(x_1)}{l(a)}\right).
\end{equation}
If $F_a(u, v)$ were algebraic over $F_{\ev}$, then by \Cref{lem:subquotient-orbit}, $F_a(u, v)(t)$ would take values in the finite root set of a fixed nonzero polynomial over $\C$ for all $t \in \C$, forcing the polynomial $F_a(u,v)(t)$ to be constant in $t$ and hence~\eqref{eq:Fa-quad} to vanish for every $(x_1, x_2) \in H_1(B)_{\C}$.

\paragraph{Step 3: Nonvanishing in all geometric cases.}
Because both $P$ and $Q$ are non-torsion, $B \subseteq E^2$ projects surjectively onto both factors, so $\dim B \in \{1, 2\}$.
\begin{itemize}
  \item \emph{Case 1: $\dim B = 2$, so $B = E^2$.} Take $x_1 = a$ and choose $x_2 \in V$ with $\psi(x_2, a) \neq 0$. Then~\eqref{eq:Fa-quad} equals $-\frac{1}{2}\epsilon\tau \psi(x_2, a) \neq 0$.
  \item \emph{Case 2: $\dim B = 1$.} Then $B$ is the graph (in the isogeny category) of a nonzero $\alpha \in \End^0_k(E)$, so $H_1(B) = \{(v, \alpha v) : v \in V\}$.
  \begin{itemize}
    \item If $\alpha \notin \Q$, then $\alpha a$ cannot be a $\Q$-multiple of $a$: otherwise $(\alpha - q)a = 0$ for some $q \in \Q$, contradicting the fact that the nonzero endomorphism $\alpha - q \in \End^0_k(E)$ is an isogeny and therefore acts invertibly on $V$.
    Hence $\psi(\alpha a, a) \neq 0$, and taking $(x_1, x_2) = (a, \alpha a)$ makes~\eqref{eq:Fa-quad} equal $-\frac{1}{2}\epsilon\tau \psi(\alpha a, a) \neq 0$.
    \item If $\alpha \in \Q^\times$, pick $b \in V$ linearly independent from $a$ (so $\psi(b, a) \neq 0$) and set $(x_1, x_2) = (b, \alpha b)$. Then $\psi(\alpha b, b) = 0$, while $l(b) \neq 0$ (since $l : V_{\R} \xrightarrow{\sim} \C$ is an $\R$-isomorphism), so~\eqref{eq:Fa-quad} equals $-\epsilon\tau \alpha \psi(b, a) \frac{l(b)}{l(a)} \neq 0$.
  \end{itemize}
\end{itemize}
In every case we reach a contradiction, so $F_a(u, v)$ is transcendental over $F_{\ev}$.
Since $F_a(u, v) \in \sP$ and $F_a(u, v) \notin F_{\ev} \supset \cL$, \Cref{thm:ll-schanuel}(ii) implies that $\exp(F_a(u, v))$ is transcendental over $\sP$.
\end{proof}

\begin{remark}[Reconciling the CM Anti-Symmetric Case with~\cite{Ber17}]\label{rem:bertrand-cm-antisym}
When $E$ has CM and $Q = \alpha P$ with $\alpha \in \End^0_k(E)$ anti-symmetric, Bertrand~\cite[Slides~8 and~15, comment~(c)]{Ber17} notes that $\log\frac{\sigma(u+v)}{\sigma(u)\sigma(v)} - s_2 u v \in \cL$ for the algebraic Hecke constant $s_2 \in k$.
This does not conflict with \Cref{thm:bertrand}(iii): in $F_a(u, v)$, the multiplier of $uv$ is $\eta_a/\omega_a$ rather than $s_2$, and for a CM curve $\eta_a/\omega_a - s_2 \in k^\times \tau / \omega_a^2 \neq 0$, so $F_a(u, v)$ retains a nontrivial multiple of $u v \tau / \omega_a^2$ that is transcendental over $F_{\ev}$ (since elliptic logarithms $u$ do not lie in $F_{\ev}$).
\end{remark}

For $\End^0_k(E)$-independent points, the central commutator argument upgrades \Cref{thm:bertrand}(iii) to joint independence over the full field $F_0$.

\begin{proposition}[Multi-Point Complex Elliptic Functions]\label{prop:bertrand-multi}
Let $E/k$ and $a \in H_1(E(\C),\Z)\setminus\{0\}$ be as in \Cref{thm:bertrand}(iii), and let $P_1,\dots,P_s \in E(k)$ be $\End^0_k(E)$-linearly independent modulo torsion, with chosen elliptic logarithms $u_i \in \C$ ($\exp_E(u_i) = P_i$, $u_i, u_i + u_j \notin \Lambda$).
Then the $\binom{s+1}{2}$ numbers
\[
  \bigl\{F_a(u_i, u_j) : 1 \le i \le j \le s\bigr\}
\]
are algebraically independent over $F_0$, and their exponentials are algebraically independent over $\sP$.
\end{proposition}

\begin{proof}
Assume $s \ge 1$ (the case $s = 0$ is vacuous).
Because $P_1,\dots,P_s$ are $\End^0_k(E)$-linearly independent modulo torsion, the tuple $(P_1,\dots,P_s)$ generates a Zariski-dense subgroup of $E^s$, so the image of $\mathfrak{u}_{\C, -1}$ on $H_1(E^s, \{0, (P_1,\dots,P_s)\})_{\C}$ is all of $V_{\C}^s$.
For $x = (x_1,\dots,x_s)$ and $y = (y_1,\dots,y_s)$ in $V_{\C}^s$, the commutator $[X_x, X_y] \in \mathfrak{u}_{\C,-2}$ fixes all of $F_0$ (including every $q_j$, $u_i$, and $\omega_a$) and acts on the relative path $\gamma_{ij}$ for $(P_i, P_j)$ by
\[
  [X_x, X_y](\gamma_{ij}) = \epsilon\bigl(\psi(x_j, y_i) - \psi(y_j, x_i)\bigr) T_{ij}.
\]
Choosing $v_0, w_0 \in V$ with $\psi(v_0, w_0) = 1$ and taking $x$ supported in slot $j$ with value $v_0$ and $y$ supported in slot $i$ with value $w_0$ ($i \le j$) produces a shift supported purely on the $(i, j)$-entry (with coefficient $\epsilon$ if $i < j$ and $2\epsilon$ if $i = j$) among the upper-triangular indices $1 \le i \le j \le s$.
Hence all $\binom{s+1}{2}$ values $F_a(u_i, u_j)$ translate independently over $F_0$, giving algebraic independence over $F_0$ by \Cref{lem:subquotient-orbit}, and algebraic independence of their exponentials over $\sP$ by \Cref{thm:ll-schanuel}(ii).
\end{proof}

\section{Non-Periodicity and Exact Semialgebraic Volume Degrees}\label{sec:periods-volumes}

In this section we establish the ordinary-period exclusion and exact semialgebraic volume degree assertions of \Cref{thm:nonperiod}: specifically, we prove that $P \cap \acl(\cH) = k$, that $\Frac(P) \cap \acl(\cH) = \cH$, and that $\vdeg(\Omega_T R) = [K:\Q]g + r + 1$.
(The remaining intersection $P^* \cap \acl(\cH_{\exp}) = \cC$ and the extension from $\cH$ to $\cH_{\exp}$ are proved in \Cref{sec:cm-extended}.)

The proof uses two tools.
First, in \Cref{subsec:cocharacter-bounds}, we show that the Deligne Hodge cocharacter $a(t)$ converts every $m$-dimensional semialgebraic volume into a polynomial in $t$ of degree at most $m - 1$, while scaling canonical heights linearly as $t y_i$.
Second, in \Cref{subsec:cocharacter-poles}, we compose $a(t)$ with weight-$(-1)$ unipotent lifts $U_x = \exp(X_x)$ ($x \in V^{-1,0}$) to produce simple poles $t^{-1} R_i(x)$ spanning $\C^r$, ruling out any nonconstant algebraic expression in heights inside $P$.
Finally, in \Cref{subsec:volume-regulator}, we combine the Schur complement determinant identity for $\Omega_A R$ with piecewise Nash-arc replacement and regular grid averaging to realize $\Omega_A R$ as a compact semialgebraic volume in $\R^{g+r+1}$, matching the $a(t)$-degree lower bound.

\subsection{Cocharacter Degree Bounds for Semialgebraic Volumes}\label{subsec:cocharacter-bounds}

Let $\mathbf{H}$ be any finite joint system of rational mixed Hodge structures coming from separated finite-type algebraic pairs over $k$ and Tate twists, and let $a : \G_{m,\C} \to \MT(\mathbf{H})_{\C}$ be the cocharacter of~\eqref{eq:cocharacters}, acting on $I^{p,q}$ as $t^{-p}$ (both on cohomology and, via the contragredient convention of \Cref{subsec:mhs-fields}, on homology).

\begin{lemma}[Polynomial Bound for Volumes and Linear Scaling of Heights]\label{lem:cocharacter-scaling}
\leavevmode
\begin{enumerate}
  \item Let $z \in V_m$ ($m \ge 1$) be a finite $m$-dimensional semialgebraic volume over $\Ralg$, realized via \Cref{prop:vol-integral} as a $k$-linear combination of period integrals on pairs $(U_\alpha, D_\alpha)$ with $U_\alpha$ smooth quasi-projective of dimension at most $m - 1$ and $D_\alpha$ empty or strict normal crossings.
  Include $\bigoplus_\alpha H^*(U_\alpha, D_\alpha; \Q)$ in $\mathbf{H}$.
  Then for any fixed element $g_0 \in \MT(\mathbf{H})(\C)$, the value $z(g_0 a(t))$ along the comparison orbit $c \cdot (g_0 a(t))$ is a polynomial in $t$ of degree at most $m - 1$ (in particular, regular at $t = 0$).
  The same regularity at $t = 0$ (for some finite degree bound) holds for every element $z \in P$.
  \item In the setting of \Cref{subsec:real-formula}, under the action of $a(t)$ alone on the chains, every $F^1$-period scales linearly by $t$:
  \begin{align*}
    \tau(t) &= t\tau, &
    \Omega(t) &= t\Omega, &
    q_i(t) &= t q_i, \\
    u(t) &= t u, &
    m_i(t) &= t m_i, &
    \lambda_{i,p}(s_i; t) &= t \lambda_{i,p}(s_i),
  \end{align*}
  and consequently the rational expression~\eqref{eq:global-height-period} satisfies
  \begin{equation}\label{eq:height-a-scaling}
    \hhat_{L_i}(b; a(t)) = t\,\hhat_{L_i}(b) \qquad (1 \le i \le r).
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part~(i).}
Let $U$ be smooth quasi-projective over $k$ of dimension $d \le m - 1$ and $D = \bigcup_{\nu} D_\nu \subset U$ a strict normal crossings divisor (or empty).
Choose a smooth projective compactification $\overline{U}$ of $U$ with strict normal crossings boundary $\partial U$.
Because the logarithmic de~Rham complex $\Omega^\bullet_{\overline{U}}(\log \partial U)$ is concentrated in degrees $[0, d]$, the Hodge filtration on $H^j(U; \C)$ satisfies $F^0 H^j(U) = H^j(U)$ and $F^{d+1} H^j(U) = 0$; hence $I^{p,q}(H^j(U)) = 0$ outside $0 \le p \le d$.
The same holds for every stratum intersection $D_I = \bigcap_{\nu \in I} D_\nu$ (each smooth of dimension at most $d - 1$ for nonempty $I$), so by the Mayer--Vietoris spectral sequence and strictness of morphisms of mixed Hodge structures~\cite[\S3]{PS08}, $I^{p,q}(H^j(U, D)) = 0$ outside $0 \le p \le d$.
Dualizing to homology, every nonzero $I^{p', q'}(H_j(U, D))$ satisfies $-(m-1) \le -d \le p' \le 0$.
Therefore $\rho_{\mathrm{hom}}(a(t))$ acts on $H_j(U, D; \C)$ with eigenvalues $t^{-p'} \in \{1, t, \dots, t^{m-1}\}$, so every matrix entry of $\rho_{\mathrm{hom}}(g_0 a(t)) = \rho_{\mathrm{hom}}(g_0)\rho_{\mathrm{hom}}(a(t))$ is a polynomial in $t$ of degree at most $m - 1$.
For an arbitrary $z \in P$, separating real and imaginary parts expresses each part as a difference of two elements of $V_m$ for some finite $m \ge 1$~\cite[\S1.1]{KZ01} (writing $0 = 1 - 1$ if a part vanishes); adjoining the corresponding pairs from \Cref{prop:vol-integral} to $\mathbf{H}$ gives the same polynomiality.

\emph{Part~(ii).}
On each of the homology realizations $\Q(1)$, $V = H_1(B)$, $N = H_1(B, \{0, b\})$, $H_i = H_1(G_i)$, $M_i = H_1(G_i, \{1, s_i\})$, and $K_p = H_1(\G_m, \{1, p\})$, the nonzero $I^{p', q'}$ occur exclusively with $p' \in \{0, -1\}$.
Moreover, the subspace $\bigoplus_{q'} I^{0, q'} = F^0$ is precisely the kernel of integration against $F^1$-differentials (namely $\omega_1,\dots,\omega_g$, $\theta_i$, and $dz/z$).
Hence $\rho_{\mathrm{hom}}(a(t))$ acts as $1$ on $F^0$ (which integrates to $0$ against all $F^1$-forms) and as $t$ on $\bigoplus_{q'} I^{-1, q'}$, multiplying every $F^1$-period by $t$.
Substituting into~\eqref{eq:global-height-period} gives
\[
  2\hhat_{L_i}(b; a(t))
  = -t m_i + (t q_i)(t \Omega)^{-1}(t u) - t \sum_{p<\infty} \lambda_{i,p}(s_i)
  = 2t\,\hhat_{L_i}(b). \qedhere
\]
\end{proof}

\subsection{Poles Along Unipotent Deformations and Proof of \texorpdfstring{$P \cap \acl(\cH) = k$}{P cap acl(H) = k}}\label{subsec:cocharacter-poles}

Keep the dense-point setup of \Cref{prop:core-dense}: $B/\Q$ of dimension $g \ge 1$, dense point $b \in B(\Q)$, independent symmetric line bundles $L_1,\dots,L_r \in \Pic(B)$, and heights $y_i = \hhat_{L_i}(b)$ ($1 \le i \le r$).
Write $V_{\C} = V^{-1,0} \oplus V^{0,-1}$, and let $\kappa : V_{\C} \to V_{\C}$ be the $\C$-linear extension of topological complex conjugation on $V = H_1(B(\C), \Q)$.
Recall that $\kappa$ swaps $V^{-1,0}$ and $V^{0,-1}$, and that $\psi_i(\kappa u, \kappa v) = -\psi_i(u, v)$ for all $u, v \in V_{\C}$ because $L_i$ is defined over $\Q \subset \R$ while $\kappa$ acts as $-1$ on $\Q(1)$.

\begin{lemma}[Residue Formula and Full Span]\label{lem:pole-residue}
For every $x \in V^{-1,0}$, let $X_x \in \mathfrak{u}_{\C,-1}$ be a weight-$(-1)$ lift as in \Cref{lem:central-commutators}(i) and set $U_x := \exp(X_x) \in R_u(M)(\C)$.
Then under the chain action of $U_x a(t)$ (first $a(t)$, then $U_x$), the heights $y_1,\dots,y_r$ satisfy
\begin{equation}\label{eq:pole-laurent}
  y_i(U_x a(t)) = t^{-1} \epsilon \pi i\, R_i(x) + O(1) \qquad (t \to 0),
  \qquad
  R_i(x) := \psi_i(x, \kappa x).
\end{equation}
Moreover, the image of $x \mapsto (R_1(x),\dots,R_r(x))$ as $x$ varies over $V^{-1,0}$ spans $\C^r$.
\end{lemma}

\begin{proof}
Compute the action of $\rho_{\mathrm{hom}}(U_x)\rho_{\mathrm{hom}}(a(t))$ on each chain in~\eqref{eq:global-height-period}:
\begin{enumerate}
  \item On $V$, $U_x$ acts trivially, so $\Omega(U_x a(t)) = \Omega(a(t)) = t\Omega$.
  \item Decompose $\delta = \delta^{0,0} + \delta^{-1,0} + \delta^{0,-1} \in N_{\C}$ in Deligne's bigrading, with $\delta^{0,0}$ projecting to $1 \in \gr^W_0 N_{\C}$.
  Then $a(t)\delta = \delta^{0,0} + t\delta^{-1,0} + \delta^{0,-1}$, and applying $U_x = 1 + X_x$ adds $x \in V^{-1,0}$, giving $u(U_x a(t)) = t u + \omega(x)$, whence $u(0) = \omega(x)$.
  \item On $H_{i,\C}$, write $\widetilde{a}_{ij} = \widetilde{a}_{ij}^{-1,0} + \widetilde{a}_{ij}^{0,-1} + \widetilde{a}_{ij}^{-1,-1}$, where $\widetilde{a}_{ij}^{0,-1}$ projects to $a_j^{0,-1} \in V^{0,-1}$.
  Applying $a(t)$ gives $t\widetilde{a}_{ij}^{-1,0} + \widetilde{a}_{ij}^{0,-1} + t\widetilde{a}_{ij}^{-1,-1}$, whose projection to $V_{\C}$ is $t a_j^{-1,0} + a_j^{0,-1}$.
  Applying $U_x = 1 + X_x$ adds $\epsilon \psi_i(x, t a_j^{-1,0} + a_j^{0,-1}) T_i$.
  Because $x \in V^{-1,0}$ and $\psi_i$ has Hodge type $(1,1)$ (hence vanishes on $V^{-1,0} \times V^{-1,0}$), we have $\psi_i(x, a_j^{-1,0}) = 0$, leaving
  \[
    q_i(U_x a(t))_j = t q_{ij} + \epsilon \tau \psi_i(x, a_j^{0,-1}),
  \]
  so $q_i(0)_j = \epsilon \tau \psi_i(x, a_j^{0,-1})$.
  \item Both $m_i(U_x a(t))$ and $\lambda_{i,p}(s_i; U_x a(t))$ are polynomials in $t$ (no poles at $t = 0$) because $a(t)$ acts polynomially on chains and $U_x$ is independent of $t$.
\end{enumerate}

We next identify $\sum_{j=1}^g (\Omega^{-1}\omega(x))_j a_j^{0,-1}$.
Set $c := \Omega^{-1}\omega(x) \in \C^g$.
Since $\omega$ vanishes on $V^{0,-1}$ and maps $V^{-1,0}$ isomorphically onto $\C^g$, we have
\[
  \omega(x) = \Omega c = \sum_{j=1}^g c_j \omega(a_j) = \omega\Bigl(\sum_{j=1}^g c_j a_j^{-1,0}\Bigr)
  \implies x = \sum_{j=1}^g c_j a_j^{-1,0}.
\]
Because $a_j \in V^{\kappa=+1}$ and $\kappa$ swaps $V^{-1,0}$ and $V^{0,-1}$, decomposing $a_j = a_j^{-1,0} + a_j^{0,-1}$ gives $\kappa(a_j^{-1,0}) = a_j^{0,-1}$.
By $\C$-linearity of $\kappa$,
\begin{equation}\label{eq:kappa-x-id}
  \sum_{j=1}^g \bigl(\Omega^{-1}\omega(x)\bigr)_j a_j^{0,-1}
  = \sum_{j=1}^g c_j \kappa(a_j^{-1,0})
  = \kappa x.
\end{equation}
Substituting these evaluations into~\eqref{eq:global-height-period}, the $t^{-1}$-coefficient of $2 y_i(U_x a(t))$ is
\[
  q_i(0) \Omega^{-1} u(0)
  = \epsilon \tau \sum_{j=1}^g \psi_i(x, a_j^{0,-1}) (\Omega^{-1}\omega(x))_j
  = \epsilon \tau \psi_i(x, \kappa x),
\]
and dividing by $2$ (using $\tau/2 = \pi i$) gives~\eqref{eq:pole-laurent}.

To prove that the residue vectors span $\C^r$, define $b_i(x, y) := \psi_i(x, \kappa y)$ on $V^{-1,0} \times V^{-1,0}$.
Using skew-symmetry of $\psi_i$ and $\psi_i(\kappa u, \kappa v) = -\psi_i(u, v)$, we have
\[
  b_i(y, x) = \psi_i(y, \kappa x) = -\psi_i(\kappa y, x) = \psi_i(x, \kappa y) = b_i(x, y),
\]
so each $b_i$ is symmetric on $V^{-1,0}$.
If $\lambda_1,\dots,\lambda_r \in \C$ satisfy $\sum_{i=1}^r \lambda_i R_i(x) = 0$ for all $x \in V^{-1,0}$, then $\sum_{i=1}^r \lambda_i b_i(x, x) = 0$ identically; by polarization, $\sum_{i=1}^r \lambda_i \psi_i(x, \kappa y) = 0$ for all $x, y \in V^{-1,0}$.
Because $\kappa(V^{-1,0}) = V^{0,-1}$ and every $\psi_i$ vanishes on $V^{-1,0} \times V^{-1,0}$ and $V^{0,-1} \times V^{0,-1}$, this forces $\sum_{i=1}^r \lambda_i \psi_i = 0$ on all of $V_{\C} \times V_{\C}$.
Linear independence of $\psi_1,\dots,\psi_r$ yields $\lambda_1 = \dots = \lambda_r = 0$.
\end{proof}

We now prove the height-field part of \Cref{thm:nonperiod}(i) (and also record the polynomial descent for $P^*$, which will be used in \Cref{sec:cm-extended}).

\begin{proposition}[Ordinary Periods and Fraction Field Intersections with $\acl(\cH)$]\label{prop:NP-heights}
In $\C$, we have
\[
  P \cap \acl(\cH) = k,
  \qquad
  \Frac(P) \cap \acl(\cH) = \cH.
\]
More precisely, for any dense-point tuple of independent heights $y = (y_1,\dots,y_r)$ as in \Cref{prop:core-dense}:
\begin{enumerate}
  \item every $z \in \Frac(P) \cap \acl(k(y))$ lies in $k(y)$;
  \item every $z \in P^* \cap \acl(k(y))$ is a polynomial $p(y)$ with $p \in k[Y_1,\dots,Y_r]$;
  \item every $z \in P \cap \acl(k(y))$ lies in $k$.
\end{enumerate}
\end{proposition}

\begin{proof}
Since any element $z \in \acl(\cH)$ is algebraic over a finitely generated subfield of $\cH$, \Cref{subsec:weil-reduction} reduces the global equalities to statements~(i)--(iii) for a single dense-point tuple $y = (y_1,\dots,y_r)$ as in \Cref{prop:core-dense}.

Let $z \in \Frac(P)$ satisfy $F(y, z) = 0$ for a nonzero polynomial $F(Y, Z) \in k[Y_1,\dots,Y_r, Z]$.
Write $z = z_1 / z_2$ with $z_1, z_2 \in P$ ($z_2 \neq 0$), and include the algebraic-pair presentations of $z_1, z_2$ (\Cref{prop:vol-integral}) in the joint system $\mathbf{H}$ of~\eqref{eq:joint-system}.
By \Cref{lem:central-commutators}(iii) and \Cref{rem:adjoin-H}, the central unipotent family $C_w \in R_u(M)(\C)$ ($w \in \C^r$, $C_0 = 1$) sends $y \mapsto y + w$ while acting polynomially in $w$ on $z_1$ and $z_2$ (since $\sum_\ell w_\ell Z_\ell$ is nilpotent on $\mathbf{H}_{\C}$).
Hence $z(C_w) = A(w)/B(w)$ for polynomials $A, B \in \C[W_1,\dots,W_r]$ with $B(0) = z_2 \neq 0$.
Define the rational function $R_0(Y) := A(Y - y)/B(Y - y) \in \C(Y_1,\dots,Y_r)$.
Clearing denominators in $F(y, z) = 0$ and applying \Cref{lem:subquotient-orbit} along $C_w$ yields $F(y + w, z(C_w)) = 0$ for all $w$ with $B(w) \neq 0$, whence
\[
  F\bigl(Y, R_0(Y)\bigr) = 0 \qquad \text{in } \C(Y_1,\dots,Y_r).
\]
Write $R_0(Y) = P_1(Y)/Q_1(Y)$ in lowest terms with $P_1, Q_1 \in \C[Y_1,\dots,Y_r]$ coprime and one nonzero coefficient of $Q_1$ normalized to $1$.
For every automorphism $\sigma \in \Aut(\C/k)$, applying $\sigma$ coefficientwise fixes $F \in k[Y, Z]$, so $R_0^\sigma(Y) = P_1^\sigma(Y)/Q_1^\sigma(Y)$ is also a root of the nonzero univariate polynomial $F(Y, Z) \in \C(Y)[Z]$.
Because $F(Y, Z)$ has at most $\deg_Z F$ roots in $\C(Y)$, the $\Aut(\C/k)$-orbit of $R_0(Y)$ is finite.
By uniqueness of the normalized coprime representation, every coefficient of $P_1$ and $Q_1$ has a finite $\Aut(\C/k)$-orbit and therefore lies in $k = \Qb$.
Since $y_1,\dots,y_r$ are algebraically independent over $k$ (\Cref{prop:core-dense}) and $Q_1 \neq 0$, we have $Q_1(y) \neq 0$.
Evaluating the polynomial identity $Q_1(y + w) z_1(C_w) = P_1(y + w) z_2(C_w)$ at $w = 0$ yields $z = P_1(y)/Q_1(y) \in k(y)$, proving~(i).

If $z \in P^* = P[\tau^{-1}]$, we may take $z_2 = \tau^N$.
Because $C_w$ fixes $\tau$, $z(C_w)$ is a polynomial in $w$, so $R_0(Y) = p(Y) \in \C[Y_1,\dots,Y_r]$ is a polynomial; the same finite-orbit argument gives $p \in k[Y_1,\dots,Y_r]$ and $z = p(y)$, proving~(ii).

Finally, assume $z \in P$, so $z = p(y)$ with $p \in k[Y_1,\dots,Y_r]$, and suppose for contradiction that $d := \deg p \ge 1$.
Write $p = p_d + p_{d-1} + \cdots + p_0$ into homogeneous components with $p_d \neq 0$.
Consider the joint group element $C_w U_x a(t) \in M(\C)$ for $x \in V^{-1,0}$, $w \in \C^r$, and $t \in \C^\times$.
Because $a(t)$ acts as $1$ on $\gr^W_0 M_{i,\C}$ and $U_x$ is unipotent, the chain $U_x a(t)\gamma_i$ still projects to $1 \in \gr^W_0 M_{i,\C}$, so applying $C_w$ shifts $y_i(U_x a(t))$ by $w_i$ (independently of $t$):
\[
  y\bigl(C_w U_x a(t)\bigr) = y(U_x a(t)) + w.
\]
On the other hand, by \Cref{lem:cocharacter-scaling}(i) (with $g_0 = C_w U_x$, which depends polynomially on $w$), the competing period representation $z(C_w U_x a(t))$ is a polynomial in $(t, w)$ with no pole at $t = 0$.
Applying \Cref{lem:subquotient-orbit} to $z = p(y)$ (after clearing $(\det\Omega)^d$, which transforms to $t^{gd}(\det\Omega)^d \neq 0$ for $t \neq 0$) gives
\[
  z\bigl(C_w U_x a(t)\bigr) = p\bigl(y(U_x a(t)) + w\bigr) \qquad (t \in \C^\times,\; w \in \C^r).
\]
Consequently, every $w$-homogeneous component of $p(y(U_x a(t)) + w)$ must be regular at $t = 0$.
By Taylor expansion, the homogeneous component of degree $d - 1$ in $w$ is
\[
  p_{d-1}(w) + \sum_{i=1}^r (\partial_i p_d)(w)\, y_i(U_x a(t)).
\]
By \Cref{lem:pole-residue}, its $t^{-1}$-residue is $\epsilon \pi i \sum_{i=1}^r (\partial_i p_d)(w)\, R_i(x)$, which must vanish for every $x \in V^{-1,0}$ and every $w \in \C^r$.
Since $\{R(x) : x \in V^{-1,0}\}$ spans $\C^r$, we obtain $\partial_i p_d \equiv 0$ for all $1 \le i \le r$, contradicting $d = \deg p_d \ge 1$.
Thus $p \in k$, proving~(iii).
\end{proof}

\subsection{Exact Semialgebraic Volume Degree of \texorpdfstring{$\Omega_T R$}{Omega\_T R}}\label{subsec:volume-regulator}

We now prove \Cref{thm:nonperiod}(ii).
We first isolate the general upper-bound construction converting products of $1$-form integrals into compact semialgebraic volumes, as it will be reused in \Cref{sec:min-pi-power,sec:faltings}.

\begin{lemma}[Piecewise Nash Arcs and Darboux Grid Averaging]\label{lem:nash-volume}
Let $S \subset \C$ be the $k$-linear span of $k$ and all integrals $\int_\gamma \eta$, where $X/k$ is a smooth quasi-projective variety, $\eta \in H^0(U, \Omega^1_{U/k})$ is a closed regular $1$-form on an affine open $U \subseteq X$, and $\gamma$ is a continuous $1$-chain in $U(\C)$ with algebraic endpoints (possibly a closed cycle).
\begin{enumerate}
  \item For every element $\alpha \in S$, both $\operatorname{Re}(\alpha)$ and $\operatorname{Im}(\alpha)$ are expressible as $\int_0^1 f(t)\,dt$ for a bounded piecewise continuous semialgebraic function $f : [0, 1] \to \R$ defined over $\Ralg$.
  \item Let $z > 0$ be a real number expressible as a finite sum of products of at most $d \ge 0$ elements of $S$.
  Then $z$ is the $(d+1)$-dimensional Lebesgue volume of a compact semialgebraic subset of $\R^{d+1}$ defined over $\Ralg$; in particular, $z \in P$ and $\vdeg(z) \le d + 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part~(i).}
It suffices to treat $\int_\gamma \eta$ for a single path $\gamma : [0, 1] \to U(\C)$ between points in $U(k)$ (for a closed cycle, first deform it by a small homotopy to pass through a point of the dense subset $U(k) \subset U(\C)$ and treat it as a path with equal endpoints; constants $c \in k$ are $\int_0^1 c\,dt$).
Viewing $U(\C)$ as a smooth real algebraic manifold of dimension $2n$ over $\Ralg$ (via real and imaginary coordinates), every point $p \in \gamma([0,1])$ has an affine Zariski open neighborhood admitting an \'etale morphism $\varphi_p$ to $\A^{2n}_{\Ralg}$ that restricts to a real-analytic (hence Nash) diffeomorphism from a compact semialgebraic neighborhood $V_p \subset U(\C)$ (containing $p$ in its interior $\operatorname{int}(V_p)$) onto a closed Euclidean ball $B_p \subset \R^{2n}$ centered at a point of $\Ralg^{2n}$ with rational radius; since $\varphi_p$ is \'etale over $\Ralg$, we have $\varphi_p^{-1}(\Ralg^{2n}) \cap V_p \subseteq U(k)$.
By compactness of $\gamma([0,1])$ and the Lebesgue number lemma applied to the open cover $\{\operatorname{int}(V_p)\}$, finitely many charts $V_1,\dots,V_N$ cover $\gamma$ sequentially along a partition $0 = t_0 < t_1 < \cdots < t_N = 1$ with $\gamma([t_{\nu-1}, t_\nu]) \subset \operatorname{int}(V_\nu)$.
Using density of $\Ralg^{2n}$ in $\R^{2n}$, choose for each $1 \le \nu \le N - 1$ an algebraic point $q_\nu \in \operatorname{int}(V_\nu) \cap \operatorname{int}(V_{\nu+1}) \cap U(k)$ lying in the same connected component of $V_\nu \cap V_{\nu+1}$ as $\gamma(t_\nu)$ (and put $q_0 = \gamma(0)$, $q_N = \gamma(1)$).
In each convex ball $B_\nu$, connect $\varphi_\nu(q_{\nu-1})$ to $\varphi_\nu(q_\nu)$ by a straight line segment and lift it via $\varphi_\nu^{-1}|_{B_\nu}$ to a compact Nash arc $\widetilde{\gamma}_\nu \subset V_\nu$.
Because each $B_\nu$ is contractible, the concatenated piecewise Nash path $\widetilde{\gamma} = \widetilde{\gamma}_1 \cdots \widetilde{\gamma}_N$ is homotopic to $\gamma$ relative to endpoints in $U(\C)$.
Since $\eta$ is closed, $\int_\gamma \eta = \int_{\widetilde{\gamma}} \eta$.
Parametrizing the $N$ pieces over subintervals of $[0, 1]$ expresses $\widetilde{\gamma}^*\eta = (f_1(t) + i f_2(t))\,dt$ with $f_1, f_2 : [0, 1] \to \R$ smooth (hence bounded and continuous) on each open subinterval and semialgebraic over $\Ralg$.

\emph{Part~(ii).}
If $d = 0$, then $z \in \Ralg \cap \R_{>0}$ is the $1$-dimensional volume of $[0, z] \subset \R$.
Assume $d \ge 1$.
Applying~(i) to the real and imaginary parts of each factor, multiplying, padding products of fewer than $d$ factors by $\int_0^1 1\,dx = 1$, and taking the real part expresses $z$ as a single integral
\[
  z = \int_{[0,1]^d} f(x)\, dx
\]
for a bounded piecewise continuous semialgebraic function $f : [0,1]^d \to \R$ defined over $\Ralg$.
Because $f$ is continuous away from a semialgebraic subset of dimension at most $d - 1$ (which has Jordan measure zero), $f$ is Riemann integrable on $[0, 1]^d$.
For each integer $m \ge 1$, define the regular grid average on $[0, 1]^d$:
\[
  f_m(x) := m^{-d} \sum_{a \in \{0,\dots,m-1\}^d} f\Bigl(\frac{a + x}{m}\Bigr).
\]
Then $f_m$ is semialgebraic over $\Ralg$, satisfies $\int_{[0,1]^d} f_m(x)\,dx = \int_{[0,1]^d} f(x)\,dx = z$, and for every $x \in [0, 1]^d$ is sandwiched between the lower and upper Darboux sums $L(f, \mathcal{P}_m) \le f_m(x) \le U(f, \mathcal{P}_m)$ on the uniform $m^d$-subcube partition $\mathcal{P}_m$.
Since $L(f, \mathcal{P}_m) \to z > 0$ as $m \to \infty$, there exists $m \ge 1$ such that $f_m(x) \ge L(f, \mathcal{P}_m) > 0$ for all $x \in [0, 1]^d$.
Put $K_0 := \{(x, y) \in [0, 1]^d \times \R : 0 \le y \le f_m(x)\}$.
Then its closure $K := \overline{K_0} \subset \R^{d+1}$ is a compact semialgebraic set over $\Ralg$, and since $K \setminus K_0 \subseteq \partial K_0$ is a semialgebraic set of dimension at most $d$, it has $(d+1)$-dimensional Lebesgue measure zero; hence $\operatorname{vol}_{d+1}(K) = \operatorname{vol}_{d+1}(K_0) = \int_{[0,1]^d} f_m(x)\,dx = z$.
\end{proof}

\begin{proof}[Proof of \Cref{thm:nonperiod}(ii)]
First consider the base case $K = \Q$: let $A/\Q$ have dimension $g \ge 1$, $L/\Q$ be a symmetric ample line bundle, and $P_1,\dots,P_r \in A(\Q)$ ($r \ge 0$) be linearly independent modulo torsion, with height matrix $Y = (\langle P_i, P_j \rangle_L)_{1 \le i,j \le r}$ and regulator $R = \det Y > 0$ ($R = 1$ if $r = 0$).

\paragraph{Upper bound $\vdeg(\Omega_A R) \le g + r + 1$.}
When $r = 0$, $\Omega_A = |\det \Omega|$ is a sum of products of $g$ one-form integrals on $A$, so \Cref{lem:nash-volume}(ii) gives $\Omega_A \in P$ and $\vdeg(\Omega_A) \le g + 1$.
Now assume $r \ge 1$.
For each $1 \le i \le r$, let $G_i$ be the $\G_m$-extension of $A$ classified by $\phi_L(P_i) \in A^\vee(\Q)$, equipped with an invariant $1$-form $\theta_i$ restricting to $dz/z$ on $\G_m$.
Fix a $\Q$-basis $\omega_1,\dots,\omega_g$ of $H^0(A, \Omega^1_{A/\Q})$ and a $\Q$-basis $a_1,\dots,a_g$ of $H_1(A(\C), \Q)^{\kappa = +1}$ giving $\Omega \in \GL_g(\R)$ and unique $\kappa$-invariant lifts $\widetilde{a}_{ik} \in H_1(G_i(\C), \Q)^{\kappa=+1}$, with $q_{ik} = \int_{\widetilde{a}_{ik}} \theta_i$ forming the $i$-th row of the $r \times g$ matrix $Q$.
For each $1 \le j \le r$, choose a single $\kappa$-invariant relative chain $\delta_j \in H_1(A(\C), \{0, P_j\}; \Q)$ with period column $u_j = \int_{\delta_j} \omega$ forming the $j$-th column of the $g \times r$ matrix $U$.
For every pair $(i, j)$, choose a rational point $s_{ij} \in G_i(\Q)$ above $P_j$ and a $\kappa$-invariant relative chain $\gamma_{ij} \in H_1(G_i(\C), \{1, s_{ij}\}; \Q)$ projecting onto $\delta_j$.
Set
\[
  M_{ij} := \int_{\gamma_{ij}} \theta_i + \sum_{p < \infty} \lambda_{i,p}(s_{ij}).
\]
Applying the proof of \Cref{lem:height-period-formula} to $G_i$ at $z = P_j$ gives
\[
  -2\langle P_i, P_j \rangle_L = \sum_v \lambda_{i,v}(s_{ij}) = M_{ij} - q_i \Omega^{-1} u_j,
\]
that is, $-2Y = M - Q \Omega^{-1} U$.
By the Schur complement determinant identity,
\begin{equation}\label{eq:schur-regulator}
  (-2)^r \det \Omega \cdot \det Y = \det \begin{pmatrix} M & Q \\ U & \Omega \end{pmatrix}.
\end{equation}
Since $\log p = \int_1^p \frac{dt}{t}$ is a $1$-form integral on $\G_m$, every entry of the $(g+r) \times (g+r)$ matrix in~\eqref{eq:schur-regulator} belongs to the space $S$ of \Cref{lem:nash-volume}.
(Indeed, choosing a hyperplane section $D \subset A$ avoiding $\{0, P_1,\dots,P_r\}$ produces smooth affine opens $U_A = A \setminus D$ and $G_i|_{U_A}$ into which all $1$-chains deform without changing closed-form integrals.)
Expanding the determinant expresses $\Omega_A R = |\det\Omega|\det Y > 0$ as a finite sum of products of $g + r$ elements of $S$.
By \Cref{lem:nash-volume}(ii), $\Omega_A R$ is the volume of a compact semialgebraic set in $\R^{g+r+1}$ over $\Ralg$, so $\Omega_A R \in P$ and $\vdeg(\Omega_A R) \le g + r + 1$.

\paragraph{Lower bound $\vdeg(\Omega_A R) \ge g + r + 1$.}
Suppose $\Omega_A R \in V_m$ for some integer $m \ge 1$.
Include the algebraic-pair presentation of $\Omega_A R$ from \Cref{prop:vol-integral} together with the realizations of $A, G_i$, and the Kummer pairs for $\log p$ in a joint system $\mathbf{H}$.
Applying the cocharacter $a(t)$ of \Cref{lem:cocharacter-scaling} multiplies $\det\Omega$ by $t^g$ and each entry of $Y$ by $t$ (hence $\det Y$ by $t^r$), so
\[
  (\Omega_A R)(a(t)) = t^{g+r} \Omega_A R.
\]
Since $\Omega_A R > 0$, this is a nonzero monomial of degree $g + r$ in $t$.
By \Cref{lem:cocharacter-scaling}(i) and \Cref{lem:subquotient-orbit}, $(\Omega_A R)(a(t))$ must equal a polynomial in $t$ of degree at most $m - 1$, forcing $m - 1 \ge g + r$, i.e., $m \ge g + r + 1$.
Thus $\vdeg(\Omega_A R) = g + r + 1$.

\paragraph{Extension to an arbitrary number field $K$.}
Let $A/K$ have dimension $g \ge 1$, put $T := \Res_{K/\Q} A$ (of dimension $g_T = [K:\Q]g$ over $\Q$), and let $\widetilde{L} := \bigotimes_{\sigma : K \hookrightarrow k} \pr_\sigma^* L^\sigma \in \Pic(T)$ be the symmetric ample line bundle descended to $\Q$ by \Cref{lem:weil-descent}.
The isomorphism $A(K) \xrightarrow{\sim} T(\Q)$ carries $P_1,\dots,P_r$ to $\Z$-linearly independent points $x_1,\dots,x_r \in T(\Q)$ modulo torsion, and $\langle x_i, x_j \rangle_{\widetilde{L}} = [K:\Q] \langle P_i, P_j \rangle_L$.
Hence $\Reg_{\widetilde{L}}(x_1,\dots,x_r) = [K:\Q]^r R$.
Because multiplying a positive real number by a positive rational number $[K:\Q]^r$ preserves $\vdeg$ (by rescaling a single coordinate), applying the $\Q$-case to $(T, \widetilde{L}, x_1,\dots,x_r)$ yields $\Omega_T R \in P$ and $\vdeg(\Omega_T R) = g_T + r + 1 = [K:\Q]g + r + 1$.
\end{proof}

\section{Localization at \texorpdfstring{$2\pi i$}{2 pi i} and the Complex Multiplication Criterion}\label{sec:cm-extended}

While the Hodge cocharacter $a(t)$ of \Cref{sec:periods-volumes} excludes every nonconstant canonical height expression from the ordinary period ring $P$, it also scales $\tau = 2\pi i$ by $t$ and therefore cannot distinguish which height expressions lie in the extended period ring $P^* = P[\tau^{-1}]$.
In this section we prove \Cref{thm:cm} and complete \Cref{thm:nonperiod}(i): membership in $P^*$ is governed precisely by complex multiplication.

Our strategy proceeds in five steps:
\begin{enumerate}
  \item In \Cref{subsec:in-group-pole}, we probe \emph{inside} the pure Mumford--Tate group $G = \MT(H_1(B))$ along unipotent $(-1, 1)$-deformations $D_s = \exp(s\widetilde{E})$ that fix $\tau$, proving that $c \cdot y \in P^*$ forces $c \in \sL$ (\Cref{prop:L-necessary}).
  \item In \Cref{subsec:torsor-regularity}, we show conversely that whenever $c \in \sL$, the rational function representing $c \cdot y$ extends regularly to the entire comparison torsor; faithful flatness descends regularity to $k$, and block determinants in $k^\times \tau^{\Z}$ yield $c \cdot y \in P^*$ (\Cref{prop:L-sufficient}).
  \item In \Cref{subsec:poly-upgrade}, we upgrade linear membership to arbitrary polynomials via a gradient induction, establishing \Cref{thm:cm}(iii).
  \item In \Cref{subsec:galois-descent-L}, we translate the condition $c \in \sL$ into a linear system in algebraic de~Rham homology $H_{1,\dR}(B/\Q)$ and geometric endomorphisms $\End^0_k(B)$, proving $\Gal(k/\Q)$-invariance of $\sL$, descent to a $\Q$-basis, and transfer to CM-type abelian subvarieties.
  \item In \Cref{subsec:cm-consequences}, we deduce the single-height and regulator CM criteria (\Cref{thm:cm}(i)--(ii)) and complete the proof of \Cref{thm:nonperiod}(i) with exponentials adjoined.
\end{enumerate}

\thmcm*

Throughout \Cref{subsec:in-group-pole,subsec:torsor-regularity,subsec:poly-upgrade,subsec:galois-descent-L}, fix $B/\Q$ of dimension $g \ge 1$, a Zariski-dense rational point $b \in B(\Q)$, a $\Q$-polarization $\lambda : B \to B^\vee$ with alternating form $\psi$ on $V = H_1(B(\C),\Q)$, and $\NS(B)_{\Q}$-independent symmetric line bundles $L_1,\dots,L_r \in \Pic(B)$ over $\Q$, with $y_i = \hhat_{L_i}(b)$ and $f_i = \lambda^{-1}\phi_{L_i} \in \End^0_{\Q}(B)$.
Write $V_{\C} = W \oplus \overline{W}$ with $W = V^{-1,0}$ and $\overline{W} = V^{0,-1}$, let $G := \MT(V) \subseteq \GSp(V, \psi)$ be the pure Mumford--Tate group of $V$, and recall
\[
  \mathfrak{n} := \Lie(G)_{\C} \cap \Hom(\overline{W}, W),
  \qquad
  f_c := \sum_{i=1}^r c_i f_i,
  \qquad
  \sL := \{c \in k^r : f_c E = 0 \text{ for all } E \in \mathfrak{n}\},
\]
where elements of $\Hom(\overline{W}, W)$ are viewed as endomorphisms of $V_{\C}$ vanishing on $W$.

\subsection{In-Group Pole Test and Necessity of \texorpdfstring{$c \in \sL$}{c in L}}\label{subsec:in-group-pole}

Let $\kappa : V_{\C} \to V_{\C}$ be the $\C$-linear extension of topological complex conjugation on $V$, and let $\rho : V_{\C} \to V_{\C}$ be coefficientwise complex conjugation with respect to $V \subset V_{\C}$ (which is $\C$-antilinear).
Because $\kappa$ is defined over $\Q$, $\kappa$ and $\rho$ commute.
Both $\kappa$ and $\rho$ swap $W$ and $\overline{W}$, so $j := \kappa\rho = \rho\kappa$ is a $\C$-antilinear involution ($j^2 = 1$) preserving both $W$ and $\overline{W}$.
Let $W^j := \{x \in W : j x = x\}$ be the resulting real form of $W$.

\begin{lemma}[Real Structure and Spectral Decomposition on $W$]\label{lem:real-structure-T}
\leavevmode
\begin{enumerate}
  \item Topological conjugation $\kappa$ normalizes $G = \MT(V)$, and the involution $E \mapsto j E j$ defines a real structure on the complex vector space $\mathfrak{n}$, so $\mathfrak{n} = \mathfrak{n}^{j\text{-}\mathrm{real}} \otimes_{\R} \C$.
  \item Choose the sign $\epsilon_p \in \{+1, -1\}$ so that the symmetric $\C$-bilinear form
  \[
    b_0(x, y) := \epsilon_p i\,\psi(x, \kappa y) \qquad (x, y \in W)
  \]
  is real-valued and positive definite on $W^j$.
  For every $E \in \mathfrak{n}^{j\text{-}\mathrm{real}}$, the operator $T := E\kappa|_W \in \End(W)$ preserves $W^j$ and is self-adjoint with respect to $b_0$; hence $W^j$ admits a $b_0$-orthogonal eigenbasis for $T$.
  \item For every $c \in \C^r$, the endomorphism $f_c|_W$ commutes with $T$ and is $b_0$-self-adjoint; in particular, $f_c$ preserves every eigenspace of $T$ on $W$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part~(i).}
Let $h : \C^\times \to \GL(V_{\R})$ be the Hodge homomorphism acting as $z$ on $W$ and $\bar{z}$ on $\overline{W}$.
Because $\kappa$ is $\C$-linear and swaps $W$ and $\overline{W}$, we have $\kappa h(z) \kappa^{-1} = h(\bar{z})$ for all $z \in \C^\times$.
Since $\kappa \in \GL(V)$ is $\Q$-rational, $\kappa G \kappa^{-1}$ is a $\Q$-algebraic subgroup containing $h(\C^\times)$, so minimality of $G = \MT(V)$ forces $\kappa G \kappa^{-1} = G$.
Because $G$ is defined over $\Q \subset \R$, $\rho$ also stabilizes $\Lie(G)_{\C}$, so $E \mapsto j E j = \kappa (\rho E \rho) \kappa$ preserves $\Lie(G)_{\C}$.
Since $j$ preserves $W$ and $\overline{W}$, $j E j$ vanishes on $W$ and maps $\overline{W}$ to $W$, defining a $\C$-antilinear involution on $\mathfrak{n}$.

\emph{Part~(ii).}
By \Cref{lem:pole-residue}, $b_0$ is symmetric on $W$.
For $x \in W^j$, we have $\kappa x = \rho x = \bar{x}$, so $b_0(x, y) = \epsilon_p i \psi(x, \bar{y})$, which by the Riemann bilinear relations for the polarization $\psi$ is real and positive definite on $W^j$ for one fixed choice of $\epsilon_p \in \{\pm 1\}$.
Since $j \kappa j = \kappa$, for $E \in \mathfrak{n}^{j\text{-}\mathrm{real}}$ we have $j T j = (j E j)(j \kappa j) = E \kappa = T$, so $T(W^j) \subseteq W^j$.
Moreover, since $G \subseteq \GSp(V, \psi)$ and the similitude character $\mu : G \to \G_m$ is pure of Hodge type $(0,0)$, its differential $d\mu$ vanishes on the $(-1,1)$-subspace $\mathfrak{n}$, so $\psi(E u, v) + \psi(u, E v) = 0$ for all $u, v \in V_{\C}$.
Hence for all $x, y \in W$,
\[
  b_0(T x, y) = \epsilon_p i \psi(E \kappa x, \kappa y) = -\epsilon_p i \psi(\kappa x, E \kappa y) = \epsilon_p i \psi(E \kappa y, \kappa x) = b_0(x, T y).
\]
By the spectral theorem on the real Euclidean space $(W^j, b_0)$, $T$ has a $b_0$-orthogonal eigenbasis in $W^j$.

\emph{Part~(iii).}
Each $f_i \in \End^0_{\Q}(B)$ commutes with $G = \MT(V)$ (hence with $E$), commutes with $\kappa$ (being defined over $\Q \subset \R$), preserves $W$, and is Rosati self-adjoint ($\psi(f_i u, v) = \psi(u, f_i v)$).
The same holds for every $\C$-linear combination $f_c = \sum_i c_i f_i$, so $f_c$ commutes with $T = E\kappa|_W$ and satisfies $b_0(f_c x, y) = b_0(x, f_c y)$ on $W$.
\end{proof}

\begin{proposition}[Necessity of $c \in \sL$]\label{prop:L-necessary}
Let $\mathbf{H}$ be any joint system of rational mixed Hodge structures containing~\eqref{eq:joint-system}, with Mumford--Tate group $M = \MT(\mathbf{H})$.
For each $E \in \mathfrak{n}^{j\text{-}\mathrm{real}}$, pick a lift $\widetilde{E} \in \Lie(M)_{\C}^{-1,1}$ of $E$, set $D_s := \exp(s\widetilde{E}) \in M(\C)$ ($s \in \C$), and for each $x \in W$ pick $X_x \in \mathfrak{u}_{\C,-1}$ (\Cref{lem:central-commutators}(i)) and set $U_{ux} := \exp(u X_x) \in R_u(M)(\C)$ ($u \in \C$).
\begin{enumerate}
  \item For any complex vector $c = (c_1,\dots,c_r) \in \C^r$, if for every $E \in \mathfrak{n}^{j\text{-}\mathrm{real}}$ and every $x \in W$ the formal linear combination $(s, u) \mapsto \sum_{i=1}^r c_i y_i(U_{ux} D_s)$ has no poles in $s \in \C$, then $f_c E = 0$ for every $E \in \mathfrak{n}$.
  \item Consequently, if $c \in k[\pi, \pi^{-1}]^r$ and $c \cdot y = \sum_{i=1}^r c_i y_i \in P^*$, then $f_c E = 0$ for every $E \in \mathfrak{n}$; in particular, if $c \in k^r$ and $c \cdot y \in P^*$, then $c \in \sL$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Part~(i).}
Fix $E \in \mathfrak{n}^{j\text{-}\mathrm{real}}$ and put $T := E \kappa|_W$.
Because $E^2 = 0$ and $d\mu(E) = 0$, $p_s := \exp(sE) = I + sE \in G(\C)$ ($s \in \C$) is a $1$-parameter unipotent subgroup fixing $\Q(1)$.
Since the surjection $\Lie(M) \twoheadrightarrow \Lie(G)$ is a morphism of rational mixed Hodge structures, its complexification respects Deligne's bigrading, so $E \in \Lie(G)_{\C}^{-1,1}$ indeed lifts to an element $\widetilde{E} \in \Lie(M)_{\C}^{-1,1}$.
On every finite-dimensional object in $\langle \mathbf{H} \rangle^\otimes$, $\widetilde{E}$ maps $I^{p,q}$ to $I^{p-1,q+1}$ and is therefore nilpotent; in particular, $\widetilde{E}$ acts as $0$ on $\Q(1)$ (which is $1$-dimensional of type $(-1,-1)$) and on $\Q(0)$.
Thus $D_s = \exp(s\widetilde{E}) \in M(\C)$ depends polynomially on $s$, fixes $\tau = 2\pi i$, and restricts to $p_s = I + sE$ on $V_{\C}$.

Fix $x \in W$ and consider the chain action of $U_{ux} D_s \in M(\C)$ ($u, s \in \C$):
\begin{enumerate}
  \item Let $A : \C^g \xrightarrow{\sim} W$ map the $k$-th standard basis vector to $a_k^{-1,0}$, so $a_k = a_k^{-1,0} + \kappa a_k^{-1,0}$.
  Then $p_s(a_k) = (a_k^{-1,0} + s E \kappa a_k^{-1,0}) + \kappa a_k^{-1,0} = (I + s T)a_k^{-1,0} + \kappa a_k^{-1,0}$.
  Since $U_{ux}$ acts trivially on $V$ and $\omega$ annihilates $\overline{W}$, we obtain
  \[
    \Omega(s, u) = \Omega(s) = \omega \circ (I + s T) \circ A.
  \]
  \item On $N_{\C}$, $D_s \delta$ still projects to $1 \in \gr^W_0 N_{\C}$ (since $\widetilde{E}$ kills $\Q(0)$), so $U_{ux} D_s \delta = D_s \delta + u x$, giving $u_{\mathrm{per}}(s, u) = u_{\mathrm{per}}(s, 0) + u\,\omega(x)$ (writing $u_{\mathrm{per}}$ for the period column $u$ of~\eqref{eq:q-u-m-def}).
  \item On $H_{i,\C}$, $D_s \widetilde{a}_{ik}$ projects to $p_s(a_k) = (I + sT)a_k^{-1,0} + \kappa a_k^{-1,0}$ in $V_{\C}$.
  Applying $U_{ux} = 1 + u X_x$ adds $u \epsilon \psi_i(x, p_s(a_k)) T_i = u \epsilon \psi_i(x, \kappa a_k^{-1,0}) T_i$ (as $\psi_i(W, W) = 0$).
  Hence $[u]\, q_i(s, u)_k = \epsilon \tau \psi_i(x, \kappa a_k^{-1,0}) = \epsilon \tau \psi(f_i x, \kappa a_k^{-1,0})$, with uniform sign $\epsilon$ independent of $i$.
  \item Both $m_i(s, u)$ and $\lambda_{i,p}(s_i; s, u)$ are polynomials in $(s, u)$ (no poles in $s$).
\end{enumerate}

Substituting into~\eqref{eq:global-height-period}, the $[u^2]$-coefficient of $2 \sum_{i=1}^r c_i y_i(U_{ux} D_s)$ equals a polynomial in $s$ plus
\[
  \sum_{i=1}^r c_i \bigl([u]\, q_i(s, u)\bigr) \Omega(s)^{-1} \bigl([u]\, u_{\mathrm{per}}(s, u)\bigr)
  = \epsilon \tau \sum_{k=1}^g \psi(f_c x, \kappa a_k^{-1,0}) \bigl(A^{-1}(I + sT)^{-1} x\bigr)_k.
\]
Setting $v := (I + sT)^{-1} x \in W$, we have $v = \sum_k (A^{-1} v)_k a_k^{-1,0}$ and hence $\kappa v = \sum_k (A^{-1} v)_k \kappa a_k^{-1,0}$, so the last sum simplifies to
\begin{equation}\label{eq:z2-pole-formula}
  \epsilon \tau\,\psi\bigl(f_c x, \kappa(I + sT)^{-1} x\bigr)
  = \frac{\epsilon \tau}{\epsilon_p i}\, b_0\bigl(f_c x, (I + sT)^{-1} x\bigr).
\end{equation}
By hypothesis, the $[u^2]$-coefficient has no poles in $s \in \C$, so~\eqref{eq:z2-pole-formula} has no poles in $s \in \C$ for every $x \in W$.

Let $\mu \in \R \setminus \{0\}$ be any nonzero eigenvalue of $T$ on $W^j$, with complexified eigenspace $W_\mu \subseteq W$.
For every $x \in W_\mu$, $(I + sT)^{-1} x = (1 + s\mu)^{-1} x$, so absence of a pole at $s = -1/\mu$ forces $b_0(f_c x, x) = 0$ for all $x \in W_\mu$.
By polarization of the symmetric form $(x, y) \mapsto b_0(f_c x, y)$ on $W_\mu$, $b_0(f_c x, y) = 0$ for all $x, y \in W_\mu$.
Since $f_c$ preserves $W_\mu$ and $b_0|_{W_\mu}$ is nondegenerate (\Cref{lem:real-structure-T}(ii)--(iii)), we conclude $f_c|_{W_\mu} = 0$.
As $T$ vanishes on $W_0$ and $W = \bigoplus_\mu W_\mu$, this yields $f_c T = 0$ on $W$.
Since $T = E\kappa|_W$ and $\kappa(W) = \overline{W}$, we obtain $f_c E = 0$ on all of $V_{\C}$.
Because this holds for all $E \in \mathfrak{n}^{j\text{-}\mathrm{real}}$ and $\mathfrak{n} = \mathfrak{n}^{j\text{-}\mathrm{real}} \otimes_{\R} \C$, we have $f_c \mathfrak{n} = 0$.

\emph{Part~(ii).}
Suppose $c \in k[\pi, \pi^{-1}]^r$, say $c_i = P_i(\pi)$ with $P_i \in k[T, T^{-1}]$, and $c \cdot y = z_0 / \tau^N \in P^*$ for some $z_0 \in P$ and $N \ge 0$.
Include an algebraic-pair presentation of $z_0$ (\Cref{prop:vol-integral}) in $\mathbf{H}$.
Clearing powers of $\tau$ and $\det\Omega$ in $\sum_{i=1}^r P_i(\pi) y_i = z_0 / \tau^N$ gives a polynomial relation over $k$ satisfied by the comparison matrix of $\mathbf{H}$.
By \Cref{lem:subquotient-orbit}, this relation remains valid along $U_{ux} D_s$ for all $(s, u)$ where $\det\Omega(s) \neq 0$.
Since both $D_s$ and $U_{ux}$ are unipotent polynomial families fixing $\tau$ (and hence fixing $\pi$ and each $c_i = P_i(\pi)$), the right-hand side $z_0(U_{ux} D_s)/\tau^N$ is a polynomial in $(s, u)$, so $\sum_{i=1}^r c_i y_i(U_{ux} D_s)$ has no poles in $s \in \C$.
Applying part~(i) yields $f_c \mathfrak{n} = 0$ (and hence $c \in \sL$ when $c \in k^r$).
\end{proof}

\subsection{Regularity on the Comparison Torsor and Sufficiency}\label{subsec:torsor-regularity}

We now establish the converse: every $c \in \sL$ produces a linear combination $c \cdot y \in P^*$.

\begin{proposition}[Sufficiency of $c \in \sL$]\label{prop:L-sufficient}
For every $c \in \sL$, we have $c \cdot y = \sum_{i=1}^r c_i y_i \in P^*$.
\end{proposition}

\begin{proof}
Replacing $\lambda$ by a positive integer multiple first (so $\lambda : B \to B^\vee$ is an honest polarization over $\Q$) and then scaling all $L_1,\dots,L_r$ (and hence $y_1,\dots,y_r$) by a single positive integer does not change $\sL$ or membership in $P^*$, so we may assume that every $f_i = \lambda^{-1}\phi_{L_i}$ is an honest endomorphism in $\End_{\Q}(B)$.
Let $G_\lambda$ be the semiabelian extension of $B$ classified by $\lambda(b) \in B^\vee(\Q)$, equipped with an invariant algebraic $1$-form $\theta$ restricting to $dz/z$ on $\G_m$.
By Rosati self-adjointness of $f_i$, we have
\[
  \phi_{L_i}(b) = \lambda f_i(b) = f_i^\vee \lambda(b),
\]
so we may choose $G_i = f_i^* G_\lambda$ and $\theta_i = \tilde{f}_i^* \theta$ via the pullback morphism $\tilde{f}_i : G_i \to G_\lambda$ over $\Q$.
For each $\kappa$-invariant basis vector $a_k \in V^+$, the image $(\tilde{f}_i)_* \widetilde{a}_{ik} \in H_1(G_\lambda, \Q)^{\kappa=+1}$ is the unique $\kappa$-invariant lift of $(f_i)_* a_k \in V^+$.
Because $\tilde{f}_i$ is an algebraic group homomorphism over $\Q$, its induced map on homology is equivariant for the joint Mumford--Tate group $M_{\mathrm{sys}}$ of
\begin{equation}\label{eq:Hsys-def}
  \mathbf{H}_{\mathrm{sys}} := \Q(1) \oplus V \oplus H_1(G_\lambda) \oplus \bigoplus_{i=1}^r H_1(G_i) \oplus N \oplus \bigoplus_{i=1}^r M_i \oplus \bigoplus_{p \in S_0} K_p.
\end{equation}
Hence for every $h \in M_{\mathrm{sys}}(\C)$,
\begin{equation}\label{eq:qi-pullback}
  q_i(h) = q(h) \circ f_i|_{V^+},
\end{equation}
where $q(h) : V^+_{\C} \to \C$ is the row vector of $\theta$-periods on $H_1(G_\lambda)$ along $h$ and $V^+_{\C} = V_{\C}^{\kappa=+1}$.

Now fix $c \in \sL$, put $f := f_c = \sum_i c_i f_i \in \End(V_{\C})$, and set $U := \im(f) \subseteq V_{\C}$.
Because $f$ commutes with $G = \MT(V)$, $\kappa$, and the Hodge decomposition, $U$ is stable under $G$, $\kappa$, and splits as $U = (U \cap W) \oplus (U \cap \overline{W})$ with $U \cap W = f(W)$ and $U \cap \overline{W} = f(\overline{W})$.
Moreover, $\Lie(G)_{\C}$ decomposes into $(0,0)$, $(-1,1)$ ($= \mathfrak{n}$), and $(1,-1)$ ($= \kappa \mathfrak{n} \kappa$) components:
\begin{itemize}
  \item Every $E \in \mathfrak{n}$ vanishes on $U = \im(f)$ because $E f = f E = 0$.
  \item Every $\kappa E \kappa \in \kappa \mathfrak{n} \kappa$ vanishes on $U$ because $\kappa E \kappa f = \kappa E f \kappa = \kappa (f E) \kappa = 0$.
  \item Every element of $\Lie(G)_{\C}^{0,0}$ preserves $W$ and $\overline{W}$ and commutes with $f$, hence preserves $U \cap W$ and $U \cap \overline{W}$.
\end{itemize}
Because $G$ is connected, every $p = h|_V \in G(\C)$ stabilizes $U \cap W$ and $U \cap \overline{W}$ individually.
Therefore, setting $U^+ := U \cap V^+_{\C}$, the restricted period map $\Omega(h)|_{U^+} : U^+ \to \omega(U \cap W)$ factors as the composite of three isomorphisms:
\[
  U^+ \xrightarrow[\sim]{\;\pr_W\;} U \cap W \xrightarrow[\sim]{\;p|_{U \cap W}\;} U \cap W \xrightarrow[\sim]{\;\omega\;} \omega(U \cap W),
\]
where the inverse of the first map is $x \mapsto x + \kappa x$.
In particular, $\Omega(h)|_{U^+}$ is invertible for \emph{every} $h \in M_{\mathrm{sys}}(\C)$.

Let $f_{\alg} \in \End(\Lie(B)_{\C})$ be the map induced by $f$ on the Lie algebra, so $\omega \circ f = f_{\alg} \circ \omega$ and $\im(f_{\alg}) = \omega(U \cap W)$.
Since $p = h|_V$ commutes with $f$, we have $\Omega(h) \circ f|_{V^+} = f_{\alg} \circ \Omega(h)$.
On the dense open subset of $M_{\mathrm{sys}}(\C)$ where $\Omega(h)$ is invertible, we therefore have $f|_{V^+} \circ \Omega(h)^{-1} = \Omega(h)^{-1} \circ f_{\alg} = (\Omega(h)|_{U^+})^{-1} \circ f_{\alg}$, and~\eqref{eq:qi-pullback} yields
\begin{equation}\label{eq:reg-torsor-id}
  \sum_{i=1}^r c_i q_i(h) \Omega(h)^{-1} = q(h) \bigl(\Omega(h)|_{U^+}\bigr)^{-1} f_{\alg}.
\end{equation}
Because $\det(\Omega(h)|_{U^+})$ vanishes nowhere on $M_{\mathrm{sys}}(\C)$, the right-hand side of~\eqref{eq:reg-torsor-id}---and hence $(c \cdot y)(h)$---is a \emph{regular} function on the entire complex comparison orbit $T_{c,\C} = c_{\mathrm{sys}} \cdot M_{\mathrm{sys}}(\C)$.

Let $T_c := \overline{\{c_{\mathrm{sys}}\}}^{k\text{-}\Zar} \subseteq \prod \GL(H_{\mathrm{block}})$ be the $k$-Zariski closure of $c_{\mathrm{sys}}$ (using the homology comparison matrix of each summand of $\mathbf{H}_{\mathrm{sys}}$), with $k$-coordinate ring $R := k[T_c]$.
By \Cref{lem:subquotient-orbit}, $(T_c)_{\C} = c_{\mathrm{sys}} \cdot M_{\mathrm{sys}}(\C)$.
From~\eqref{eq:global-height-period}, the function $(c \cdot y)$ is given by a quotient $a/d$ with $a, d \in R$ ($d = \det \Omega \neq 0$).
Regularity on $(T_c)_{\C}$ means $a/d \in R \otimes_k \C$, i.e., $a \in d(R \otimes_k \C) \cap R$.
By faithful flatness of $k \hookrightarrow \C$, we have $d(R \otimes_k \C) \cap R = d R$, so $a/d \in R$.

It remains to verify that every element of $R$ evaluates into $P^*$ at $c_{\mathrm{sys}}$.
Choose a very ample divisor $D \subset B$ over $\Q$ avoiding $\{0, b\}$; then $U_B := B \setminus D$, $G_\lambda|_{U_B}$, and $G_i|_{U_B}$ are smooth affine varieties over $\Q$.
Because $D$ has complex codimension $1$, the local cohomology group $H^1_D$ vanishes on $B$, $G_\lambda$, and $G_i$, so algebraic de~Rham cohomology $H^1_{\dR}$ of each summand in~\eqref{eq:Hsys-def} injects into the $H^1_{\dR}$ of the corresponding smooth affine open (with the marked points $\{0, b\}$ or $\{1, s_i\}$), where every class is represented by a global closed algebraic $1$-form and algebraic constants at the marked points, while every Betti $1$-chain deforms off the real-codimension-$2$ divisor into the affine open.
By \Cref{lem:nash-volume}(i), every matrix entry of $c_{\mathrm{sys}}$ lies in $S \subset P$.
Moreover, the determinant of each block of $c_{\mathrm{sys}}$ lies in $k^\times \tau^{\Z}$: on $V$, the polarization $\lambda$ yields a Betti/de~Rham-compatible isomorphism $\bigwedge^{2g} V \simeq \Q(g)$, so $\det(c_{\mathrm{hom}}|_V) \in k^\times \tau^g$; on $N, H_\lambda, H_i, M_i, K_p, \Q(1)$, the weight gradeds consist exclusively of $\Q(0)$, $V$, and $\Q(1)$, so every block determinant lies in $k^\times \tau^{\Z}$.
Since $R$ is generated over $k$ by the entries of $c_{\mathrm{sys}}$ and the inverses of the block determinants, evaluating $a/d \in R$ at $c_{\mathrm{sys}}$ yields $c \cdot y \in P^*$.
\end{proof}

\subsection{Polynomial Upgrade and Proof of \texorpdfstring{\Cref{thm:cm}(iii)}{Theorem 1.5(iii)}}\label{subsec:poly-upgrade}

\begin{proof}[Proof of the intersection formula in \Cref{thm:cm}(iii)]
By \Cref{prop:L-sufficient}, $k[c \cdot y : c \in \sL] \subseteq P^* \cap \acl(k(y))$.
Conversely, let $z \in P^* \cap \acl(k(y))$.
By \Cref{prop:NP-heights}(ii), $z = p(y)$ for a polynomial $p \in k[Y_1,\dots,Y_r]$.
We argue by induction on $d := \deg p$.
If $d = 0$, then $p \in k \subseteq k[c \cdot y : c \in \sL]$.
Suppose $d \ge 1$, and write $p = p_d + p_{d-1} + \cdots + p_0$ into homogeneous components.
Apply the joint group element $C_w U_{ux} D_s \in M(\C)$ for $w \in \C^r$, $x \in W$, $u, s \in \C$, where $D_s$ and $U_{ux}$ are as in \Cref{prop:L-necessary} and $C_w$ is as in \Cref{lem:central-commutators}(iii) and \Cref{rem:adjoin-H} (on a joint system $\mathbf{H}$ containing~\eqref{eq:joint-system} and a competing $P^*$-presentation of $z$).
Because $D_s$ and $U_{ux}$ act trivially on $\gr^W_0 M_{i,\C}$, applying $C_w$ shifts $y(U_{ux} D_s)$ by $w$:
\[
  y\bigl(C_w U_{ux} D_s\bigr) = y(U_{ux} D_s) + w.
\]
Meanwhile, $C_w$, $U_{ux}$, and $D_s$ are all unipotent polynomial families fixing $\tau$, so by \Cref{lem:subquotient-orbit}, $p(y(U_{ux} D_s) + w) = z(C_w U_{ux} D_s)$ is a polynomial in $(w, u, s)$ with no poles in $s$.
Extracting the $w$-homogeneous part of degree $d - 1$, namely
\[
  p_{d-1}(w) + \sum_{i=1}^r (\partial_i p_d)(w)\, y_i(U_{ux} D_s),
\]
we see that for every fixed $w \in k^r$, the formal linear combination $\nabla p_d(w) \cdot y(U_{ux} D_s)$ has no poles in $s \in \C$ for all $x \in W$ and all $E \in \mathfrak{n}^{j\text{-}\mathrm{real}}$.
By \Cref{prop:L-necessary}(i), this forces $\nabla p_d(w) \in \sL$ for every $w \in k^r$.

Choose a $k$-basis of $\sL$, extend it to a $k$-basis of $k^r$, and apply the corresponding invertible linear change of variables $Y \mapsto \widetilde{Y}$ so that $\sL$ is spanned by the first $\ell = \dim_k \sL$ coordinate functionals.
In these coordinates, $\frac{\partial p_d}{\partial \widetilde{Y}_j}(w) = 0$ for all $j > \ell$ and all $w \in k^r$; since $\operatorname{char} k = 0$, $p_d$ depends solely on $\widetilde{Y}_1,\dots,\widetilde{Y}_\ell$, so $p_d(y) \in k[c \cdot y : c \in \sL] \subseteq P^*$.
Then $z - p_d(y) = (p - p_d)(y) \in P^* \cap \acl(k(y))$ has degree strictly less than $d$, and the induction hypothesis completes the proof of $P^* \cap \acl(k(y)) = k[c \cdot y : c \in \sL]$.
\end{proof}

\subsection{Galois Descent of \texorpdfstring{$\sL$}{L} and Transfer to CM Subvarieties}\label{subsec:galois-descent-L}

It remains to show that $\sL$ admits a $\Q$-basis (so algebraic coefficients create no extra directions beyond rational CM directions) and to relate each rational direction $c \in \sL \cap \Q^r$ to a CM-type abelian subvariety.

\begin{proposition}[De~Rham Characterization and Galois Descent of $\sL$]\label{prop:galois-descent-L}
Let $\Pi_0 : V_{\C} \to V_{\C}$ be the projection onto $\overline{W}$ along $W$, let $A_B := \End^0_k(B)$, and let $D_B := H_{1,\dR}(B/\Q)$ (the dual of $H^1_{\dR}(B/\Q)$), with Hodge filtration $F^0 D_B \subset D_B$.
Then for every $c \in k^r$:
\begin{enumerate}
  \item $c \in \sL$ if and only if $f_c \Pi_0 \in \End_{G_{\C}}(V_{\C}) = A_B \otimes_{\Q} \C$;
  \item equivalently, $c \in \sL$ if and only if there exists $a \in A_B \otimes_{\Q} k$ such that
  \begin{equation}\label{eq:deRham-L}
    a_{\dR}(D_{B,k}) \subseteq F^0 D_{B,k}
    \qquad \text{and} \qquad
    a_{\dR}|_{F^0 D_{B,k}} = (f_c)_{\dR}|_{F^0 D_{B,k}};
  \end{equation}
  \item $\sL$ is invariant under $\Gal(k/\Q)$ and therefore admits a $\Q$-basis.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Part~(i).}
Since $G = \MT(V)$ is connected, $f_c \Pi_0 \in \End_{G_{\C}}(V_{\C})$ holds if and only if $f_c \Pi_0$ commutes with $\Lie(G)_{\C} = \Lie(G)_{\C}^{0,0} \oplus \mathfrak{n} \oplus \kappa \mathfrak{n} \kappa$.
Every element of $\Lie(G)_{\C}^{0,0}$ commutes with both $f_c$ and $\Pi_0$.
For $E \in \mathfrak{n}$ (which maps $\overline{W} \to W$ and kills $W$), we have $\Pi_0 E = 0$ and $E \Pi_0 = E$, so $[f_c \Pi_0, E] = -E f_c = -f_c E$.
For $\kappa E \kappa \in \kappa \mathfrak{n} \kappa$, conjugating by $\kappa$ (which commutes with $f_c$ and sends $\Pi_0$ to $1 - \Pi_0$) yields the identical vanishing condition $f_c E = 0$.
Thus $c \in \sL \iff f_c \Pi_0 \in \End_{G_{\C}}(V_{\C})$.
Moreover, $\End_G(V) = \End_{\mathbf{HS}}(V) = \End^0_{\C}(B_{\C})$ by Riemann's theorem for complex abelian varieties~\cite[Theorem~2.9]{Mil98}, and every geometric endomorphism of $B_{\C}$ is already defined over $k = \Qb$~\cite[Corollary~15.4(b)]{Mil98}, so $\End_{G_{\C}}(V_{\C}) = A_B \otimes_{\Q} \C$.

\emph{Part~(ii).}
Under the comparison isomorphism $V_{\C} \xrightarrow{\sim} D_{B,\C}$, the subspace $\overline{W} = V^{0,-1} = F^0 V_{\C}$ corresponds to $F^0 D_{B,\C}$.
If $a := f_c \Pi_0 \in A_B \otimes_{\Q} \C$, then $a_{\dR}(D_{B,\C}) \subseteq F^0 D_{B,\C}$ and $a_{\dR}|_{F^0 D_{B,\C}} = (f_c)_{\dR}|_{F^0 D_{B,\C}}$.
Because $D_B$, $F^0 D_B$, $f_1,\dots,f_r$, and every $\alpha_{\dR}$ ($\alpha \in A_B$) are defined over $k$ (with $c \in k^r$),~\eqref{eq:deRham-L} is a system of $k$-linear equations for the coordinates of $a$ in a $\Q$-basis of $A_B$; having a solution over $\C$ implies having a solution $a \in A_B \otimes_{\Q} k$.
Conversely, suppose $a \in A_B \otimes_{\Q} k$ satisfies~\eqref{eq:deRham-L}.
Because every element of $A_B = \End^0_k(B)$ preserves the Hodge decomposition $W \oplus \overline{W}$ in Betti homology, $a_B$ preserves both $W$ and $\overline{W}$.
The first condition of~\eqref{eq:deRham-L} translates on the Betti side to $a_B(V_{\C}) \subseteq \overline{W}$, forcing $a_B(W) \subseteq W \cap \overline{W} = 0$, while the second condition gives $a_B|_{\overline{W}} = f_c|_{\overline{W}}$; hence $a_B = f_c \Pi_0 \in A_B \otimes_{\Q} \C$.

\emph{Part~(iii).}
Because $B$, $D_B$, $F^0 D_B$, and each $f_i$ are defined over $\Q$, any $\gamma \in \Gal(k/\Q)$ acts semilinearly on $D_{B,k}$ preserving $F^0 D_{B,k}$ and acts on $A_B \otimes_{\Q} k$ via $\gamma(\sum_\nu \lambda_\nu \alpha_\nu) := \sum_\nu \gamma(\lambda_\nu) \alpha_\nu^\gamma$, satisfying $\gamma(a_{\dR}) = \gamma(a)_{\dR}$.
Applying $\gamma$ to~\eqref{eq:deRham-L} shows that $\gamma(a) \in A_B \otimes_{\Q} k$ solves~\eqref{eq:deRham-L} for $\gamma(c) \in k^r$.
Hence $\gamma(\sL) = \sL$ for all $\gamma \in \Gal(k/\Q)$.
By uniqueness of the reduced row echelon form, a $\Gal(k/\Q)$-stable subspace of $k^r$ admits a $\Q$-basis.
\end{proof}

\begin{lemma}[Rational Directions and Transfer to CM Subvarieties]\label{lem:cm-transfer}
Let $c \in \Q^r$, and let $C := \im(f_c) \subseteq B$ (an abelian subvariety defined over $\Q$ in the isogeny category).
\begin{enumerate}
  \item We have $c \in \sL$ if and only if $C$ is of CM type (meaning $\MT(H_1(C))$ is a torus, including $C = 0$).
  \item If $c \in \sL \cap \Q^r$, then $c \cdot y \in \cC$ (in fact, $c \cdot y$ is a $\Q$-linear combination of canonical heights of rational points on $C$ with respect to symmetric ample line bundles on $C$).
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part~(i).}
Since $c \in \Q^r$, $U_{\Q} := \im(f_c) = H_1(C, \Q) \subseteq V$ is a rational Hodge substructure, and $G = \MT(V)$ surjects onto $G_C := \MT(H_1(C))$.
By the proof of \Cref{prop:L-sufficient}, $c \in \sL$ holds if and only if both $\mathfrak{n}$ and $\kappa\mathfrak{n}\kappa$ vanish on $U_{\C}$, i.e., if and only if $\Lie(G_C)_{\C}$ is pure of Hodge type $(0,0)$.
If $\Lie(G_C)_{\C}$ has type $(0,0)$, then the Hodge homomorphism $h(\C^\times)$ commutes pointwise with the connected group $G_C$, so $h(\C^\times)$ lies in the center $Z(G_C)$; because $Z(G_C)$ is a $\Q$-algebraic subgroup, minimality of $G_C$ forces $G_C = Z(G_C)$, which is a connected reductive abelian group, hence a torus.
Conversely, if $G_C$ is a torus, $h(\C^\times)$ acts trivially on $\Lie(G_C)_{\C}$, so $\Lie(G_C)_{\C}$ has pure type $(0,0)$.

\emph{Part~(ii).}
If $f_c = 0$, then $c \cdot y = 0 \in \cC$.
Otherwise, clearing denominators, assume $f := f_c \in \End_{\Q}(B)$ corresponds to a symmetric line bundle $L \in \Pic(B)$ with $\phi_L = \lambda f$.
Let $i : C = \im(f) \hookrightarrow B$, and form the $\Q$-isogeny projection $p := (i^\vee \lambda i)^{-1} i^\vee \lambda : B \to C$ and idempotent $e := i p \in \End^0_{\Q}(B)$.
Then $e$ is Rosati self-adjoint ($e^\dagger = e$) and satisfies $e f = f$, hence $f e = (e f)^\dagger = f$.
Consequently,
\[
  \phi_{e^* L} = e^\vee \phi_L e = e^\vee \lambda f e = \lambda e f e = \lambda f = \phi_L,
\]
so $e^* L = L$ in $\NS(B)_{\Q}$.
Choosing a positive integer $m$ so that $m p : B \to C$ is an honest $\Q$-homomorphism gives $\hhat_L(b) = m^{-2} \hhat_{i^* L}((mp)b)$.
Writing the symmetric bundle $i^* L$ on the CM abelian variety $C$ as the difference of two symmetric ample line bundles places $\hhat_L(b)$---and hence $c \cdot y$---in $\cC$.
\end{proof}

\subsection{CM Criteria for Single Heights and Regulators, and Completion of \texorpdfstring{\Cref{thm:nonperiod}(i)}{Theorem 1.4(i)}}\label{subsec:cm-consequences}

\begin{proof}[Proof of \Cref{thm:cm}(i)--(ii) and \Cref{thm:nonperiod}(i)]
\emph{Proof of \Cref{thm:cm}(i).}
Let $A/K$ be an abelian variety, $L$ a symmetric ample line bundle over $K$, and $P \in A(K)$ non-torsion, with $B_P = (\overline{\Z P}^{\Zar})^\circ \subseteq A_k$.
Place $P$ into $T = \Res_{K/\Q} A$ with conjugate-averaged symmetric ample bundle $D$ and $B = (\overline{\Z x}^{\Zar})^\circ \subseteq T$ as in \Cref{subsec:weil-reduction}.
Because $D|_B$ is ample, its endomorphism $f = \lambda^{-1}\phi_{D|_B} \in \End^0_{\Q}(B)$ is an isogeny (invertible).
By \Cref{thm:cm}(iii) and \Cref{lem:cm-transfer}(i), $\hhat_L(P) \in P^*$ holds if and only if $\im(f) = B$ is of CM type.
Since $B_k \subseteq \prod_{\sigma : K \hookrightarrow k} B_P^\sigma$ projects dominantly onto each factor $B_P^\sigma$, and CM type is preserved under products, subvarieties, quotients, and $\Gal(k/\Q)$-conjugation (an abelian variety $C/k$ is of CM type if and only if $\End^0_k(C)$ contains a commutative semisimple $\Q$-subalgebra of dimension $2\dim C$, and every $\gamma \in \Gal(k/\Q)$ induces a $\Q$-algebra isomorphism $\End^0_k(C) \xrightarrow{\sim} \End^0_k(C^\gamma)$), $B$ is of CM type if and only if $B_P$ is of CM type.

\emph{Proof of \Cref{thm:cm}(ii).}
Let $P_1,\dots,P_r \in A(K)$ ($r \ge 1$) be linearly independent modulo torsion with symmetric ample bundle $L$ and positive-definite Gram matrix $Y = (\langle P_i, P_j \rangle_L)$.
If every $B_{P_i}$ is of CM type, then for every $i, j$, the sum $P_i + P_j$ lies in a torsion translate of the CM subvariety $B_{P_i} + B_{P_j}$, so $B_{P_i + P_j}$ is also of CM type; by part~(i) and polarization, every entry $Y_{ij}$ lies in $P^*$, whence $\det Y \in P^*$.

Conversely, suppose $\det Y \in P^*$.
Express all entries $Y_{ij}$ as $\Q$-linear combinations of a $\Q$-basis $y_1,\dots,y_m$ of their $\Q$-span, realized on a single dense-point variety $B/\Q$ via \Cref{subsec:weil-reduction}.
Write $Y(T)$ for the $r \times r$ symmetric matrix of $\Q$-linear forms in $T = (T_1,\dots,T_m)$ such that $Y(y) = Y$; note that the linear map $v \mapsto Y(v)$ from $\R^m$ to $\mathrm{Sym}_r(\R)$ is injective because $y_1,\dots,y_m$ lie in the $\Q$-span of the entries of $Y$.
By \Cref{thm:cm}(iii), the polynomial $\det Y(T)$ depends only on the linear forms in $\sL$.
Suppose for contradiction that $\sL \subsetneq k^m$.
By \Cref{prop:galois-descent-L}(iii), $\sL$ has a $\Q$-basis, so there exists a nonzero rational (hence real) vector $v \in \Q^m \setminus \{0\}$ annihilated by $\sL$.
Then $S := Y(v)$ is a nonzero real symmetric matrix, and $\det(Y + t S) = \det Y(y + t v) = \det Y$ must be constant in $t \in \R$.
However, $M := Y^{-1/2} S Y^{-1/2}$ is a nonzero real symmetric matrix and hence has a nonzero real eigenvalue $\mu$, making $\det(Y + t S) = (\det Y)\det(I + t M)$ vanish at $t = -1/\mu$, a contradiction.
Therefore $\sL = k^m$, so every entry $Y_{ij}$---in particular every diagonal entry $\hhat_L(P_i)$---lies in $P^*$, and part~(i) forces every $B_{P_i}$ to be of CM type.

\emph{Completion of \Cref{thm:nonperiod}(i).}
Combining \Cref{thm:cm}(iii), \Cref{prop:galois-descent-L}(iii), and \Cref{lem:cm-transfer}(ii) over all finite tuples of canonical heights yields $P^* \cap \acl(\cH) = \cC$.
Together with \Cref{prop:NP-heights}, this proves all three equalities of~\eqref{eq:intro-intersections} for $\cH$.
To include exponentials, let $z \in \Frac(P)$ be algebraic over $\cH_{\exp}$.
A witness polynomial involves finitely many heights $y_1,\dots,y_m$ and their exponentials.
Choosing a $\Q$-basis $y'_1,\dots,y'_r$ of $\Span_{\Q}\{y_1,\dots,y_m\}$ as in \Cref{subsec:silverman-multi}, every $e^{y_j}$ is algebraic over $k(e^{y'_1},\dots,e^{y'_r})$, so $z$ is algebraic over $\cH(e^{y'_1},\dots,e^{y'_r})$.
Let $Q(U_1,\dots,U_r, Z) \in \cH[U_1,\dots,U_r, Z]$ be a nonzero polynomial with $Q(e^{y'_1},\dots,e^{y'_r}, z) = 0$ and minimal number of nonzero monomials in $U$.
Since $e^{y'_1},\dots,e^{y'_r}$ are algebraically independent over $\sP \supseteq \cH(z)$ (\Cref{thm:main}), every coefficient of $Q$ as a polynomial in $U_1,\dots,U_r$ must vanish at $Z = z$.
At least one coefficient is a nonzero polynomial in $\cH[Z]$ (as $Q \neq 0$), so $z \in \acl(\cH)$.
Thus $\Frac(P) \cap \acl(\cH_{\exp}) = \Frac(P) \cap \acl(\cH) = \cH$, and intersecting with $P^*$ and $P$ immediately gives all three equalities of~\eqref{eq:intro-intersections}.
\end{proof}

\section{Minimum Power of \texorpdfstring{$\pi$}{pi}, Dual-Path Reduction, and Volume Formulas}\label{sec:min-pi-power}

By \Cref{thm:cm}, a polynomial $p(y)$ in canonical heights belongs to the extended period ring $P^* = P[\tau^{-1}]$ precisely when it depends solely on CM-type directions.
In this section we prove \Cref{thm:minpi}, determining the \emph{exact} minimal nonnegative integer $n$ such that $\pi^n p(y) \in P$ together with the exact semialgebraic volume degree of $\pi^n |p(y)|$, the minimal $\pi$-power for CM regulators, and the full classification when $\pi$, heights, and exponentials are adjoined simultaneously.

The engine of the proof is a decomposition $y_i = Z_i + \nu \tau^{-1} R_i(\xi)$ (\Cref{prop:cm-height-decomp}) in which both $Z_i$ and the Betti coordinates of $\xi \in W$ lie in the space $S$ of $1$-form integrals from \Cref{lem:nash-volume}.
Eliminating an apparent quadratic de~Rham term $\psi_{\dR}(\eta, (f_i \Pi_W)_{\dR}\eta)$ into $S$ requires our dual-path reduction (\Cref{lem:dual-path-reduction}), which evaluates the Cartier duality pairing on a pair of dual $1$-motives attached to a point in the Poincar\'e torsor above $(ab, \lambda b)$.

\thmminpi*

\subsection{Decomposing CM Heights into Linear Periods and a Shared Quadratic Form}\label{subsec:cm-decomp}

Throughout \Cref{subsec:cm-decomp,subsec:dual-path,subsec:minpi-proof}, assume $B/\Q$ is a CM-type abelian variety of dimension $g \ge 1$ with a Zariski-dense rational point $b \in B(\Q)$, a $\Q$-polarization $\lambda : B \to B^\vee$ (replaced by a positive integer multiple so $\lambda$ is an honest polarization over $\Q$) with alternating form $\psi$ on $V = H_1(B(\C),\Q)$, and $\NS(B)_{\Q}$-independent symmetric line bundles $L_1,\dots,L_m \in \Pic(B)$ over $\Q$, scaled so that every $f_i := \lambda^{-1}\phi_{L_i}$ lies in $\End_{\Q}(B)$.
(The trivial constant case $m = 0$ of \Cref{thm:minpi}(i) reduces immediately to $\vdeg(\pi^n |c|) = n + 1$ for $c \in \Ralg^\times$, proved directly by \Cref{lem:nash-volume}(ii) and \Cref{lem:cocharacter-scaling}(i); see also~\cite[Theorem~1.1]{Twi26}.)
Recall that $W = V^{-1,0}$, $\overline{W} = V^{0,-1}$, and $R_i(x) = \psi(f_i x, \kappa x)$ for $x \in W$.

Recall from \Cref{lem:nash-volume} the $k$-vector space $S \subset \C$ spanned by $k$ and all integrals of closed regular algebraic $1$-forms along continuous $1$-chains with algebraic endpoints on smooth affine opens of smooth quasi-projective varieties over $k$.
Observe first that for \emph{any} smooth quasi-projective variety $X/k$ and any finite set $Y \subset X(k)$, every comparison entry of $H_1(X, Y; \Q)$ lies in $S$: choosing a hypersurface $D \subset X$ over $k$ avoiding $Y$ and at least one point on each irreducible component of $X$ so that $U := X \setminus D$ is smooth affine with $\operatorname{codim}_X D \ge 1$, local cohomology $H^1_D(X)$ vanishes, so $H^1_{\dR}(X, Y) \hookrightarrow H^1_{\dR}(U, Y)$ is injective; because $U$ is affine, $H^1_{\dR}(U, Y)$ is computed by the global complex $\cO(U) \to \Omega^1(U) \oplus \bigoplus_{y \in Y} k \to \Omega^2(U)$, so every class is represented by a single global closed $1$-form $\eta \in \Omega^1(U)$ together with algebraic constants at $Y$, while every $1$-chain in $H_1(X, Y)$ deforms off the real-codimension-$2$ set $D(\C)$ into $U(\C)$.
In particular, $\tau = \int_T dz/z \in S$, $\log p \in S$, and every comparison entry of $H_1(B)$, $H_1(B, \{0, b\})$, $H_1(G_\lambda)$, $H_1(G_i, \{1, s_i\})$, and the dual $1$-motives of \Cref{subsec:dual-path} lies in $S$.

For any rational mixed Hodge structure $X$ arising from such a pair, write $X_D$ for its algebraic de~Rham realization over $k$ and $C_X : X_B \otimes_{\Q} \C \xrightarrow{\sim} X_D \otimes_k \C$ for the homology comparison isomorphism, normalized on $\Q(1)$ by $C_{\Q(1)}(T) = \tau T_D$ (where $T_D$ is dual to $dz/z$).
Put $N := H_1(B, \{0, b\})$ and $H := H_1(G_\lambda)$, where $G_\lambda \in \Ext^1_{\Q}(B, \G_m)$ is classified by $\lambda(b)$ and carries the invariant $1$-form $\theta$ restricting to $dz/z$ on $\G_m$.
Let $P_B : N \otimes H \to \Q(1) \simeq \Q$ (identified via $T$) be the Cartier duality pairing of~\cite[(10.2.10)--(10.2.14)]{Del74}, normalized so that $P_B(\delta, T) = 1$ on $\gr^W_0 N \otimes \gr^W_{-2} H$ and $P_B(v_1, v_2) = -\epsilon \psi(v_1, v_2)$ on $V \otimes V$, where $\epsilon = -\epsilon_1/\epsilon_0 \in \{\pm 1\}$ is the universal sign of \Cref{lem:central-commutators}.
Define the corresponding de~Rham pairing $P_D : N_D \otimes H_D \to k$ (with target $\Q(1)_D = k T_D \simeq k$) by transporting $P_B$ along $C_N$ and $C_H$:
\begin{equation}\label{eq:PD-def}
  P_D(C_N n, C_H h) = \tau P_B(n, h) \qquad (n \in N_{\C},\; h \in H_{\C}).
\end{equation}
Because $P_B : N \otimes H \to \Q(1)$ is a morphism of mixed Hodge structures, the transported pairing is fixed by $\MT(N \oplus H \oplus \Q(1))_{\C}$, hence constant on the $k$-defined comparison torsor of \Cref{lem:subquotient-orbit}, and therefore defined over $k$ (equivalently, it is the algebraic de~Rham Cartier pairing of~\cite{Del74}).
On $W_{-1} N_D \otimes \gr^W_{-1} H_D = V_D \otimes V_D$, $P_D$ induces $-\epsilon \psi_D$, where $\psi_D(C_V x, C_V y) = \tau \psi(x, y)$ is a nondegenerate alternating $k$-bilinear form on $V_D$.

We first record the single-$\pi$ coordinate bound for $\xi = \tau \omega^{-1} u \in W$ (which also establishes that $\tau (c \cdot y)$ is a sum of products of at most two elements of $S$, giving $\vdeg(\pi |c \cdot y|) = 3$ for any nonzero real linear combination).

\begin{lemma}[Rationality of $W$ and Linear-Period Coordinates of $\xi$]\label{lem:xi-in-S}
Because $B$ is of CM type:
\begin{enumerate}
  \item The Hodge summands $W$ and $\overline{W}$ are defined over $k$ in rational Betti coordinates $V_k = V \otimes_{\Q} k$, and the projections $\Pi_W : V_{\C} \to W$ and $\Pi_0 : V_{\C} \to \overline{W}$ belong to $\End^0_k(B) \otimes_{\Q} k$.
  \item Let $v := \omega^{-1} u \in W$ (where $u = \int_\delta \omega$ as in~\eqref{eq:q-u-m-def}), and put $\xi := \tau v \in W$. Then every coordinate of $\xi$ in a $k$-basis of $W_k$ lies in $S$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part~(i).}
Since $B$ is of CM type, $G = \MT(V)$ is a torus, so $G_k$ is a split torus over $k$.
In the weight-space decomposition $V_k = \bigoplus_{\chi \in X^*(G_k)} V_{k,\chi}$, the Hodge homomorphism $h(z) \in G(\C)$ acts as a scalar ($z$ or $\bar{z}$) on each $V_{k,\chi} \otimes_k \C$.
Thus $W$ and $\overline{W}$ are direct sums of $k$-defined weight spaces $W_k \subset V_k$ and $\overline{W}_k \subset V_k$.
Furthermore, applying \Cref{prop:galois-descent-L}(i)--(ii) to $f_c = 1$ (which satisfies $1 \cdot \mathfrak{n} = 0$ since $\mathfrak{n} = 0$ for a CM abelian variety) shows that $\Pi_0$---and hence $\Pi_W = 1 - \Pi_0$---belongs to $\End^0_k(B) \otimes_{\Q} k$.

\emph{Part~(ii).}
Let $\beta \in V_k$ be arbitrary, and put $w := \Pi_0(\beta) \in \overline{W}_k$.
Lift $w$ to a Betti vector $\widetilde{w} \in H_k = H_1(G_\lambda, k)$.
Because $w \in \overline{W} = F^0 V_{\C}$ is killed by all holomorphic $1$-forms $\omega_1,\dots,\omega_g$ on $B$, the vector
\[
  s(w) := \widetilde{w} - \frac{\int_{\widetilde{w}} \theta}{\tau} T \in H_{\C}
\]
is killed by $\omega_1,\dots,\omega_g$ and $\theta$, and therefore lies in $F^0 H_{\C}$.
Likewise, $e := \delta - v \in N_{\C}$ satisfies $\int_e \omega = u - \omega(v) = 0$, so $e \in F^0 N_{\C}$.
Since $P_B : N \otimes H \to \Q(1)$ respects the Hodge filtration and $F^0 \Q(1) = 0$, we have $P_B(e, s(w)) = 0$.
Expanding $P_B(\delta - v, \widetilde{w} - \frac{\int_{\widetilde{w}}\theta}{\tau} T) = 0$ (using $P_B(\delta, T) = 1$, $P_B(v, T) = 0$, and $P_B(v, \widetilde{w}) = -\epsilon \psi(v, w)$) and multiplying by $\tau$ yields
\[
  -\epsilon \tau \psi(v, w) = \tau P_B(\delta, \widetilde{w}) - \int_{\widetilde{w}} \theta.
\]
Since $v \in W$, $\beta - w \in W$, and $\psi(W, W) = 0$, we have $\psi(\xi, \beta) = \tau \psi(v, \beta) = \tau \psi(v, w) = -\epsilon(\tau P_B(\delta, \widetilde{w}) - \int_{\widetilde{w}} \theta)$.
Because $P_B(\delta, \widetilde{w}) \in k$, $\tau \in S$, and $\int_{\widetilde{w}}\theta \in S$, we obtain $\psi(\xi, \beta) \in S$ for every $\beta \in V_k$.
Nondegeneracy of the $\Q$-bilinear form $\psi$ on $V_k$ implies that every coordinate of $\xi$ in a $k$-basis of $V_k$ (and hence of $W_k$) lies in $S$.
\end{proof}

We now derive the key decomposition of $y_1,\dots,y_m$, deferring the dual-path reduction of the single term $\psi_D(\eta, (f_i \Pi_W)_D \eta)$ to \Cref{subsec:dual-path}.

\begin{proposition}[Quadratic Decomposition of CM Canonical Heights]\label{prop:cm-height-decomp}
Assuming \Cref{lem:dual-path-reduction} below, there exist elements $Z_1,\dots,Z_m \in S$, the vector $\xi = \tau \omega^{-1} u \in W$ (whose $W_k$-coordinates lie in $S$), and the uniform constant $\nu := \epsilon/2 \in k^\times$ such that
\begin{equation}\label{eq:cm-decomp}
  y_i = Z_i + \nu \tau^{-1} R_i(\xi) \qquad (1 \le i \le m).
\end{equation}
\end{proposition}

\begin{proof}
Because $P_D$ identifies $N_D \xrightarrow{\sim} H_D^\vee(1)$ compatibly with Hodge filtrations ($F^0(H_D^\vee(1)) = F^1 H_D^\vee$), there is a unique element $d_0 \in N_D(k)$ satisfying $P_D(d_0, -) = \theta \in F^1 H_D^\vee(k)$.
Then $d_0 \in F^0 N_D(k)$, and $P_D(d_0, T_D) = \langle \theta, T_D \rangle = 1$, so $d_0$ has top coordinate $1$ in $\gr^W_0 N_D = k$.
Since $C_N \delta$ also has top coordinate $1$, the difference
\[
  \eta := C_N \delta - d_0
\]
lies in $W_{-1} N_D \otimes_k \C = V_D \otimes_k \C$, and all its coordinates in a $k$-basis of $V_D$ belong to $S$.
Moreover, because $\delta - v \in F^0 N_{\C}$ and $d_0 \in F^0 N_D$, we have
\[
  \eta - C_V v = C_N(\delta - v) - d_0 \in (F^0 N_D \otimes_k \C) \cap (V_D \otimes_k \C) = F^0 V_D \otimes_k \C = C_V(\overline{W}).
\]
Applying $(\Pi_W)_D$ (which kills $C_V(\overline{W})$ and fixes $C_V(W)$) yields
\begin{equation}\label{eq:CV-v-eta}
  C_V v = (\Pi_W)_D \eta.
\end{equation}

For every $a \in V$, let $s_\delta(a) \in H$ be the unique rational lift of $a$ satisfying $P_B(\delta, s_\delta(a)) = 0$ (uniquely determined because $\ker(H \to V) = \Q T$ and $P_B(\delta, T) = 1$), and extend $s_\delta$ $\C$-linearly to $V_{\C}$.
Compute $\int_{s_\delta(a)} \theta$ for two choices of $a$:
\begin{enumerate}
  \item For $a = f_i v \in W$: since $P_D(C_N \delta, C_H s_\delta(a)) = \tau P_B(\delta, s_\delta(a)) = 0$, we obtain
  \begin{align}
    \int_{s_\delta(f_i v)} \theta
    &= P_D\bigl(d_0, C_H s_\delta(f_i v)\bigr)
     = P_D\bigl(d_0 - C_N\delta, C_H s_\delta(f_i v)\bigr) \notag \\
    &= -P_D\bigl(\eta, C_H s_\delta(f_i v)\bigr)
     = \epsilon \psi_D\bigl(\eta, C_V(f_i v)\bigr)
     = \epsilon \psi_D\bigl(\eta, (f_i \Pi_W)_D \eta\bigr), \label{eq:int-sdelta-W}
  \end{align}
  using~\eqref{eq:CV-v-eta} and the fact that $\eta \in W_{-1} N_D$ pairs via $P_D$ only with the $\gr^W_{-1}$-projection $C_V(f_i v)$.
  \item For $w := \kappa f_i v \in \overline{W}$: put $q_w := \int_{s_\delta(w)} \theta$.
  Then $s_\delta(w) - (q_w/\tau) T \in F^0 H_{\C}$ and $\delta - v \in F^0 N_{\C}$, so $P_B(\delta - v, s_\delta(w) - (q_w/\tau) T) = 0$.
  Using $P_B(\delta, s_\delta(w)) = 0$, $P_B(\delta, T) = 1$, $P_B(v, T) = 0$, and $P_B(v, s_\delta(w)) = -\epsilon \psi(v, w)$ gives
  \begin{equation}\label{eq:int-sdelta-Wbar}
    q_w = \epsilon \tau \psi(v, \kappa f_i v)
        = \epsilon \tau \psi(f_i v, \kappa v)
        = \epsilon \tau^{-1} \psi(f_i \xi, \kappa \xi)
        = \epsilon \tau^{-1} R_i(\xi),
  \end{equation}
  where we used Rosati self-adjointness and $\kappa$-commutativity of $f_i$.
\end{enumerate}

Now compare $s_\delta$ with the $\kappa$-invariant lift $\widetilde{\,\cdot\,} : V^+ \to H^{\kappa=+1}$.
Because both are $\Q$-linear sections of $H \to V$ on $V^+$, their difference has the form $\widetilde{z} - s_\delta(z) = \ell(z) T$ for a $\Q$-linear functional $\ell : V^+ \to \Q$ (extended $\C$-linearly to $V^+_{\C}$).
As checked in~\eqref{eq:kappa-x-id}, the vector in $V^+_{\C}$ with coordinate column $\Omega^{-1} u$ is $(1 + \kappa) v$.
Using the uniform pullback $q_i = q \circ f_i|_{V^+}$ of~\eqref{eq:qi-pullback} and $f_i \kappa = \kappa f_i$, we obtain
\begin{align*}
  q_i \Omega^{-1} u
  &= \int_{\widetilde{(1+\kappa) f_i v}} \theta
   = \int_{s_\delta(f_i v)} \theta + \int_{s_\delta(\kappa f_i v)} \theta + \tau \ell\bigl((1+\kappa) f_i v\bigr) \\
  &= \epsilon \psi_D\bigl(\eta, (f_i \Pi_W)_D \eta\bigr) + \epsilon \tau^{-1} R_i(\xi) + \ell\bigl((1+\kappa) f_i \xi\bigr).
\end{align*}
Since $\ell$ and $(1+\kappa)f_i$ are $\Q$-linear and the Betti coordinates of $\xi$ lie in $S$ (\Cref{lem:xi-in-S}(ii)), we have $\ell((1+\kappa) f_i \xi) \in S$.
By \Cref{lem:xi-in-S}(i), $f_i \Pi_W$ is a $k$-linear combination of geometric endomorphisms $a \in \End_k(B)$, so \Cref{lem:dual-path-reduction} implies $\psi_D(\eta, (f_i \Pi_W)_D \eta) \in S$.
Finally, $m_i \in S$ and $\sum_{p<\infty} \lambda_{i,p}(s_i) \in S$, so dividing~\eqref{eq:global-height-period} by $2$ yields~\eqref{eq:cm-decomp} with $\nu = \epsilon/2$ and $Z_i \in S$.
\end{proof}

\subsection{Dual-Path Degree Reduction}\label{subsec:dual-path}

We now prove the key lemma reducing $\psi_D(a_D \eta, \eta)$ to $S$.

\begin{lemma}[Dual-Path Reduction]\label{lem:dual-path-reduction}
For every geometric endomorphism $a \in \End_k(B)$, we have
\begin{equation}\label{eq:dual-path-claim}
  \psi_D(a_D \eta, \eta) \in S.
\end{equation}
\end{lemma}

\begin{proof}
If $a = 0$, the claim is trivial.
Assume $a \neq 0$.
Because $\ker(a)$ is a proper algebraic subgroup of $B_k$ and $\Z b$ is Zariski dense in $B$, we have $a b \neq 0$; likewise, because $\lambda : B \to B^\vee$ is an isogeny and $b$ is non-torsion, $\lambda b \neq 0$.

Choose a nonzero $k$-rational point $s_a$ in the fiber of the Poincar\'e $\G_m$-torsor $\cP^\times$ on $B \times B^\vee$ over $(a b, \lambda b) \in (B \times B^\vee)(k)$.
By Deligne's Cartier duality for $1$-motives~\cite[(10.2.10)--(10.2.14)]{Del74}, the point $s_a$ simultaneously determines a pair of Cartier-dual $1$-motives over $k$:
\[
  \cM := \bigl[\Z \xrightarrow{\;1 \mapsto s_a\;} G_{\lambda b}\bigr],
  \qquad
  \cM' := \bigl[\Z \xrightarrow{\;1 \mapsto s_a\;} G'_{ab}\bigr],
\]
where $G_{\lambda b} \in \Ext^1_k(B, \G_m)$ is classified by $\lambda b \in B^\vee(k)$ (with $s_a$ lying above $ab \in B(k)$) and $G'_{ab} \in \Ext^1_k(B^\vee, \G_m)$ is classified by $ab \in B(k) = (B^\vee)^\vee(k)$ (with $s_a$ lying above $\lambda b \in B^\vee(k)$).
Write $M := H_1(G_{\lambda b}, \{1, s_a\}; \Q)$ and $M' := H_1(G'_{ab}, \{1, s_a\}; \Q)$ for their Betti realizations, and let $P'_B : M \otimes M' \to \Q(1) \simeq \Q$ and $P'_D : M_D \otimes M'_D \to k$ be their Cartier duality pairings satisfying $P'_D(C_M m, C_{M'} m') = \tau P'_B(m, m')$.
On the middle graded $\gr^W_{-1} M \otimes \gr^W_{-1} M' = H_1(B) \otimes H_1(B^\vee)$, the pairing $P'_B$ is the canonical duality pairing $\langle \cdot, \cdot \rangle_{\cP}$ (up to a sign $\pm 1$), so for $x, y \in V_D$,
\[
  P'_D(x, \lambda_D y) = \pm \psi_D(x, y).
\]

Let $N_{ab} := H_1(B, \{0, ab\})$ and $N_{\lambda b} := H_1(B^\vee, \{0, \lambda b\})$ be the quotients of $M$ and $M'$ by $W_{-2} = \Q(1)$.
Lift $a_* \delta \in N_{ab}$ to a relative rational $1$-chain $\gamma \in M$ (lifting $a_* \delta$ to $G_{\lambda b}$ and joining its endpoint to $s_a$ inside the connected fiber $\C^\times$), and similarly lift $\lambda_* \delta \in N_{\lambda b}$ to a relative rational $1$-chain $\gamma' \in M'$.
On the algebraic de~Rham side, because $M_D \twoheadrightarrow N_{ab, D}$ and $M'_D \twoheadrightarrow N_{\lambda b, D}$ are surjective maps of $k$-vector spaces, choose $k$-rational lifts $d_a \in M_D(k)$ of $a_D(d_0) \in N_{ab, D}(k)$ and $d'_a \in M'_D(k)$ of $\lambda_D(d_0) \in N_{\lambda b, D}(k)$.
Because $a : (B_k, \{0, b\}) \to (B_k, \{0, ab\})$ and $\lambda : (B_k, \{0, b\}) \to (B^\vee_k, \{0, \lambda b\})$ induce the identity on $\gr^W_0$, the projections of $C_M \gamma - d_a$ to $N_{ab, D} \otimes \C$ and of $C_{M'} \gamma' - d'_a$ to $N_{\lambda b, D} \otimes \C$ are respectively
\[
  C_{N_{ab}}(a_* \delta) - a_D(d_0) = a_D(C_N \delta - d_0) = a_D \eta \in V_D \otimes_k \C,
\]
\[
  C_{N_{\lambda b}}(\lambda_* \delta) - \lambda_D(d_0) = \lambda_D(C_N \delta - d_0) = \lambda_D \eta \in V^\vee_D \otimes_k \C.
\]
In particular, both $C_M \gamma - d_a \in W_{-1} M_D \otimes_k \C$ and $C_{M'} \gamma' - d'_a \in W_{-1} M'_D \otimes_k \C$ have zero $\gr^W_0$-component.
Because $P'_D : M_D \otimes M'_D \to \Q(1)_D$ respects the weight filtration and $W_{-3} \Q(1)_D = 0$, $P'_D$ vanishes on $(W_{-2} \otimes W_{-1}) + (W_{-1} \otimes W_{-2})$, so $P'_D(C_M \gamma - d_a, C_{M'} \gamma' - d'_a)$ depends solely on the $\gr^W_{-1}$-images $a_D \eta$ and $\lambda_D \eta$:
\[
  P'_D\bigl(C_M \gamma - d_a,\; C_{M'} \gamma' - d'_a\bigr)
  = \pm \psi_D(a_D \eta, \eta).
\]
Expanding the left-hand side gives
\[
  \pm \psi_D(a_D \eta, \eta)
  = \tau P'_B(\gamma, \gamma')
    - P'_D(d_a, C_{M'} \gamma')
    - P'_D(C_M \gamma, d'_a)
    + P'_D(d_a, d'_a).
\]
Examine each of the four terms on the right: $\tau P'_B(\gamma, \gamma') \in \Q \tau \subset S$; $P'_D(d_a, -) \in (M'_D)^\vee(k)$ paired with $C_{M'} \gamma'$ is a $k$-linear combination of comparison entries of $M' = H_1(G'_{ab}, \{1, s_a\})$, hence in $S$; $P'_D(-, d'_a) \in M_D^\vee(k)$ paired with $C_M \gamma$ is a $k$-linear combination of comparison entries of $M = H_1(G_{\lambda b}, \{1, s_a\})$, hence in $S$; and $P'_D(d_a, d'_a) \in k \subset S$.
Therefore $\psi_D(a_D \eta, \eta) \in S$.
\end{proof}

\subsection{Proof of \texorpdfstring{\Cref{thm:minpi}}{Theorem 1.6}}\label{subsec:minpi-proof}

\begin{proof}[Proof of \Cref{thm:minpi}]
\emph{Part~(i).}
Let $0 \neq p \in k[Y_1,\dots,Y_m]$ have total degree $d = \deg p$, and expand
\[
  p\bigl(Y + s R(x)\bigr) = \sum_{j=0}^{D(p)} s^j p_j(Y, x),
\]
where each $p_j(Y, x)$ has degree at most $d - j$ in $Y$ and is homogeneous of degree $2j$ in $x \in W$ (written in a $k$-basis of $W_k$, using \Cref{lem:xi-in-S}(i)), with $p_{D(p)}(Y, x) \not\equiv 0$.
Substituting~\eqref{eq:cm-decomp} ($y_i = Z_i + \nu \tau^{-1} R_i(\xi)$) gives
\begin{equation}\label{eq:tau-n-expansion}
  \tau^n p(y) = \sum_{j=0}^{D(p)} \nu^j \tau^{n-j} p_j(Z, \xi).
\end{equation}
Suppose $n \ge D(p)$.
Then every exponent $n - j \ge 0$, and every monomial in $\tau^{n-j} p_j(Z, \xi)$ is a product of at most $(n - j) + (d - j) + 2j = n + d$ elements of $S$ (since $\tau$, $Z_i$, and the $W_k$-coordinates of $\xi$ all lie in $S$).
Dividing by $(2i)^n \in k^\times$ shows $\pi^n p(y) \in P$.
When $p \in \Ralg[Y_1,\dots,Y_m]$, we have $\pi^n |p(y)| > 0$ (as $y_1,\dots,y_m$ are algebraically independent over $k$ and $p \neq 0$), so \Cref{lem:nash-volume}(ii) realizes $\pi^n |p(y)|$ as the volume of a compact semialgebraic set in $\R^{n+d+1}$ over $\Ralg$, giving $\vdeg(\pi^n |p(y)|) \le n + d + 1$.

Conversely, suppose $\pi^n p(y) \in P$ for some integer $n \ge 0$.
Include a competing ordinary-period presentation of $\pi^n p(y)$ in the joint system $\mathbf{H}$ and act on the chains by $C_w U_x a(t)$ ($x \in W$, $w \in \C^m$, $t \in \C^\times$).
By \Cref{lem:cocharacter-scaling}(ii) and \Cref{lem:pole-residue}, we have $\pi(C_w U_x a(t)) = t \pi$ and
\[
  y\bigl(C_w U_x a(t)\bigr) = t^{-1}\alpha R(x) + y_0(x) + w + O(t) \qquad (t \to 0),
\]
where $\alpha := \epsilon \pi i = \nu \tau \in \C^\times$ is uniform across all $m$ coordinates.
Substituting into $\pi^n p(y)$ yields
\[
  (\pi^n p(y))\bigl(C_w U_x a(t)\bigr)
  = t^{n - D(p)}\Bigl(\pi^n \alpha^{D(p)} p_{D(p)}\bigl(y_0(x) + w, x\bigr) + O(t)\Bigr).
\]
Because $p_{D(p)}(Y, x) \not\equiv 0$, we may choose $x \in W$ such that $p_{D(p)}(Y, x)$ is not identically zero in $Y$, and then choose $w \in \C^m$ such that $p_{D(p)}(y_0(x) + w, x) \neq 0$.
If $n < D(p)$, this produces a pole at $t = 0$, contradicting \Cref{lem:cocharacter-scaling}(i) and \Cref{lem:subquotient-orbit} for the competing $P$-presentation.
Hence $n \ge D(p)$.

Finally, for the volume lower bound when $p \in \Ralg[Y]$ and $n \ge D(p)$, act by $a(t)$ alone:
\[
  (\pi^n |p(y)|)(a(t)) = \pm t^n \pi^n p(t y) = \pm t^{n+d} \pi^n p_d(y) + O(t^{n+d-1}),
\]
where $p_d$ is the top homogeneous part of $p$.
Since $p_d \neq 0$ and $y_1,\dots,y_m$ are algebraically independent over $k$, we have $p_d(y) \neq 0$, so $(\pi^n |p(y)|)(a(t))$ is a polynomial in $t$ of exact degree $n + d$.
By \Cref{lem:cocharacter-scaling}(i), any representation in $V_\ell$ requires $\ell - 1 \ge n + d$, i.e., $\ell \ge n + d + 1$, giving $\vdeg(\pi^n |p(y)|) = n + d + 1$.

\emph{Part~(ii).}
Let $A/K$ carry a symmetric ample bundle $L/K$, let $P_1,\dots,P_r \in A(K)$ ($r \ge 1$) be linearly independent modulo torsion with every $B_{P_i}$ of CM type, and set $T = \Res_{K/\Q} A$, $x_0 = (P_1,\dots,P_r) \in T^r(\Q)$, and $B = (\overline{\Z x_0}^{\Zar})^\circ \subseteq T^r$, with projections $p_i : B \to T$ and $W_B = H_1(B,\C)^{-1,0}$.
Choose $N \ge 1$ so that $b = N x_0 \in B(\Q)$ is dense in $B$, and let $\widetilde{L} = \bigotimes_\sigma \pr_\sigma^* L^\sigma \in \Pic(T)$ be the $\Q$-descended polarization on $T$ with alternating form $\psi_T$ and positive-definite symmetric form $b_T(u, v) = \epsilon_p i \psi_T(u, \kappa v)$ on $W_T^j$ (\Cref{lem:real-structure-T}(ii)).
Choose a $\Q$-basis $y_1,\dots,y_m$ of the $\Q$-span of the entries of the Gram matrix $Y = (\langle P_i, P_j \rangle_L)_{1 \le i,j \le r}$, and write $Y(X)$ for the symmetric matrix of $\Q$-linear forms in formal variables $X = (X_1,\dots,X_m)$ such that $Y(y) = Y$, so $\mathcal{R} = p(y)$ where $p(X) = \det Y(X)$ is homogeneous of degree $r$.

For each pair $(i, j)$, the entry $Y_{ij} = \langle P_i, P_j \rangle_L = \frac{1}{[K:\Q]} \langle p_i(x_0), p_j(x_0) \rangle_{\widetilde{L}}$ is realized on $B$ at $b = N x_0$ by the symmetric $\Q$-line bundle $\frac{1}{2 N^2 [K:\Q]}((p_i + p_j)^*\widetilde{L} - p_i^* \widetilde{L} - p_j^* \widetilde{L})$, whose alternating form on $H_1(B)$ is
\[
  \psi_{ij}(u, v) = \frac{1}{2 N^2 [K:\Q]}\bigl(\psi_T(p_i u, p_j v) + \psi_T(p_j u, p_i v)\bigr).
\]
Evaluating at $(u, v) = (x, \kappa x)$ for $x \in W_B$ and using symmetry of $b_T$ gives
\[
  Y(R(x))_{ij} = \psi_{ij}(x, \kappa x) = \frac{1}{N^2 [K:\Q]}\psi_T(p_i x, \kappa p_j x) = \beta\, b_T(p_i x, p_j x),
\]
where $\beta := (\epsilon_p i N^2 [K:\Q])^{-1} \in \C^\times$ is independent of $i, j, x$.
Thus $p(X + s R(x)) = \det(Y(X) + s \beta B(x))$, where $B(x) := (b_T(p_i x, p_j x))_{1 \le i,j \le r}$.

For every $x \in W_B$, $B(x)$ is the Gram matrix of the columns $p_1 x,\dots,p_r x \in W_T$ under $b_T$, so $\rank_{\C} B(x) \le \rank_{\C}[p_1 x \cdots p_r x] \le D_{\mathcal{R}}$; by multilinearity of the determinant, $\deg_s \det(Y(X) + s \beta B(x)) \le D_{\mathcal{R}}$.
Conversely, because the real form $W_B^j$ is Zariski dense in $W_B$, there exists $x_1 \in W_B^j$ attaining $\rank_{\R}[p_1 x_1 \cdots p_r x_1] = \rank_{\C}[p_1 x_1 \cdots p_r x_1] = D_{\mathcal{R}}$.
Since every $p_i : B \to T$ is defined over $\Q$, we have $p_i x_1 \in W_T^j$, and positive definiteness of $b_T$ on $W_T^j$ implies that $B(x_1)$ is a real symmetric positive-semidefinite matrix of rank \emph{exactly} $D_{\mathcal{R}}$.
Specializing $X$ to the actual height tuple $y$ (so $Y(y) = Y$ is real symmetric positive definite), we have
\[
  \det\bigl(Y + s \beta B(x_1)\bigr) = (\det Y) \det\bigl(I + s \beta\, Y^{-1/2} B(x_1) Y^{-1/2}\bigr).
\]
Since $Y^{-1/2} B(x_1) Y^{-1/2}$ is real symmetric positive semidefinite of rank $D_{\mathcal{R}}$ and $\beta \neq 0$, the product $\beta Y^{-1/2} B(x_1) Y^{-1/2}$ has exactly $D_{\mathcal{R}}$ nonzero eigenvalues, so $\deg_s \det(Y + s \beta B(x_1)) = D_{\mathcal{R}}$.
Hence $D(p) = D_{\mathcal{R}}$, and part~(i) yields $\vdeg(\pi^n \mathcal{R}) = n + r + 1$ for every $n \ge D_{\mathcal{R}}$.

\emph{Part~(iii).}
Let $y = (y_1,\dots,y_r)$ be independent canonical heights on $B/\Q$ (not necessarily CM), let $c^{(1)},\dots,c^{(\ell)}$ be a $\Q$-basis of $\sL$ (\Cref{prop:galois-descent-L}(iii)), set $y' = (y'_1,\dots,y'_\ell)$ with $y'_\alpha := c^{(\alpha)} \cdot y$, and put $E = k(\pi, y_1,\dots,y_r, e^{y_1},\dots,e^{y_r})$.
First, exactly as in the completion of \Cref{thm:nonperiod}(i) at the end of \Cref{sec:cm-extended}, because $e^{y_1},\dots,e^{y_r}$ are algebraically independent over $\sP \supseteq \Frac(P)(\pi, y)$, any $z \in \Frac(P) \cap \acl(E)$ is already algebraic over $k(\pi, y)$.

Suppose $z \in \Frac(P)$ is algebraic over $k(\pi, y)$.
Act on a joint system by $C_w a(t)$ ($w \in \C^r$, $t \in \C^\times$; using \Cref{rem:adjoin-H}), which transforms $(\pi, y) \mapsto (t\pi, ty + w)$.
Setting $T = t\pi$ and $Y = ty + w$ (so $t = T/\pi$ and $w = Y - (T/\pi) y$), $z(C_w a(t))$ becomes a rational function $R_0(T, Y) \in \C(T, Y)$---and if $z \in P^*$, a Laurent polynomial in $\C[T, T^{-1}, Y]$, since $C_w a(t)$ acts polynomially on ordinary periods and multiplies $\tau$ by $t$.
By the same finite $\Aut(\C/k)$-orbit argument as in \Cref{prop:NP-heights}, $R_0$ has $k$-coefficients.
Because $\pi \in F_0$ is transcendental over $k$ and $y_1,\dots,y_r$ are algebraically independent over $F_0$ (\Cref{thm:main}), $(\pi, y_1,\dots,y_r)$ are algebraically independent over $k$, so the denominator of $R_0$ does not vanish at $(\pi, y)$, yielding $\Frac(P) \cap \acl(E) = k(\pi, y)$ and $P^* \cap \acl(E) \subseteq k[\pi, \pi^{-1}, y]$.

Now let $z = P_0(\pi, y) \in P^*$ with $P_0 \in k[T, T^{-1}, Y]$.
Specialize $T = \pi$ and write $P_0(\pi, Y) = \sum_{j=0}^d Q_j(\pi, Y)$ into $Y$-homogeneous parts.
Along $C_w U_{ux} D_s$ (which fixes $\pi$ and hence acts on the $k$-relation $z = P_0(\pi, y)$ by \Cref{lem:subquotient-orbit}), the gradient test of \Cref{subsec:poly-upgrade} applied to the $w$-homogeneous degree-$(d-1)$ part shows that $\nabla_Y Q_d(\pi, w) \cdot y(U_{ux} D_s)$ has no poles in $s \in \C$ for all $x \in W$ and $E \in \mathfrak{n}^{j\text{-}\mathrm{real}}$, so \Cref{prop:L-necessary}(i) forces $f_{\nabla_Y Q_d(\pi, w)} \mathfrak{n} = 0$.
By \Cref{prop:galois-descent-L}(i)--(ii), the complex subspace $\{v \in \C^r : f_v \mathfrak{n} = 0\}$ is defined by the $k$-linear system~\eqref{eq:deRham-L} and therefore equals $\sL \otimes_k \C$, so $\nabla_Y Q_d(\pi, w) \in \sL \otimes_k \C$ for every $w \in k^r$.
Changing to a $\Q$-basis of $\sL$ completed to a $\Q$-basis of $\Q^r$, every coefficient in $Q_d(\pi, Y)$ involving a disallowed coordinate is a Laurent polynomial in $\pi$ over $k$ that vanishes at $\pi$, hence vanishes identically.
Thus $Q_d(\pi, y) \in k[\pi, \pi^{-1}, y'] \subseteq P^*$; subtracting $Q_d(\pi, y)$ and inducting on $d$ gives $P^* \cap \acl(E) = k[\pi, \pi^{-1}, y']$.

Finally, let $z = \sum_{n \in \Z} \pi^n p_n(y') \in P^* \cap \acl(E)$ (finite sum, $p_n \in k[Y']$).
If $\ell = 0$, then $y'$ is empty and $z = \sum_n c_n \pi^n \in k[\pi, \pi^{-1}]$: acting by $a(t)$ (which sends $\pi \mapsto t\pi$) rules out all negative powers $n < 0$ when $z \in P$ (\Cref{lem:cocharacter-scaling}(i)), yielding $P \cap \acl(E) = k[\pi]$, and for any nonzero real $z = \sum_{n \ge 0} c_n \pi^n$ of degree $M$, \Cref{lem:cocharacter-scaling}(i) and \Cref{lem:nash-volume}(ii) give $\vdeg(|z|) = M + 1$.
Assume now $\ell \ge 1$.
Let $C_\alpha := \im(f_{c^{(\alpha)}}) \subseteq B$ ($1 \le \alpha \le \ell$), which are CM-type abelian subvarieties over $\Q$ by \Cref{lem:cm-transfer}(i), and form their sum $C := \sum_{\alpha=1}^\ell C_\alpha \subseteq B$, which is a CM-type abelian subvariety over $\Q$ (being a quotient of $\prod_\alpha C_\alpha$).
With inclusion $i_C : C \hookrightarrow B$, Rosati self-adjoint projection $p_C := (i_C^\vee \lambda i_C)^{-1} i_C^\vee \lambda : B \to C$, and idempotent $e_C := i_C p_C \in \End^0_{\Q}(B)$, clearing denominators of $p_C$ by $m_0 \in \Z_{\ge 1}$ gives a point $b_C := (m_0 p_C)(b) \in C(\Q)$ generating a Zariski-dense subgroup of $C$ (as $p_C : B \to C$ is surjective and $\Z b$ is dense in $B$).
As in the proof of \Cref{lem:cm-transfer}(ii), each $g_\alpha := f_{c^{(\alpha)}}$ satisfies $e_C g_\alpha = g_\alpha e_C = g_\alpha$ and $e_C \kappa = \kappa e_C$, so $y'_1,\dots,y'_\ell$ are realized on $(C, b_C)$ as independent heights with the same quadratic residue forms $R'_\alpha(x) = \psi(g_\alpha x, \kappa x) = \psi(g_\alpha (e_C x), \kappa(e_C x))$ for $x \in W_B$; hence $D(p_n)$ computed on $C$ agrees with $D(p_n)$ computed on $B$.

Sufficiency of $n \ge D(p_n)$ (for all $p_n \neq 0$) to have $z \in P$ now follows term-by-term from part~(i) applied on $(C, b_C)$.
Conversely, assume $z \in P$, and set
\[
  h := \max_{n : p_n \neq 0} \bigl(D(p_n) - n\bigr).
\]
Suppose for contradiction that $h > 0$ (which in particular occurs if any $n < 0$ has $p_n \neq 0$).
Acting on the CM system for $(C, b_C)$ by $C_w U_x a(t)$ ($x \in W_C$, $w \in \C^\ell$, $t \in \C^\times$) transforms $\pi^n p_n(y')$ to $t^{n - D(p_n)} (\pi^n \alpha^{D(p_n)} [s^{D(p_n)}] p_n(y'_0(x) + w + s R'(x)) + O(t))$, so the $t^{-h}$-coefficient of $z(C_w U_x a(t))$ is
\[
  \sum_{n : D(p_n) - n = h} \pi^n \alpha^{D(p_n)} [s^{D(p_n)}] p_n\bigl(y'_0(x) + w + s R'(x)\bigr).
\]
Setting $Y' := y'_0(x) + w$ (independent of $x$ as $w$ is free), the $n$-th summand is a nonzero polynomial in $(Y', x)$ that is homogeneous in $x$ of degree $2 D(p_n) = 2(n + h)$.
For distinct $n$, these $x$-degrees are pairwise distinct, so the sum cannot vanish identically in $(Y', x)$, producing a pole at $t = 0$ and contradicting $z \in P$.
Hence $h \le 0$, i.e., $n \ge D(p_n) \ge 0$ for every $n$ with $p_n \neq 0$.

If moreover $z = \sum_n \pi^n p_n(y') \in P \cap \R \setminus \{0\}$, comparing $z$ with $\bar{z}$ and using algebraic independence of $(\pi, y')$ over $k$ shows that every $p_n$ has coefficients in $\Ralg$.
Set $M := \max_{p_n \neq 0}(n + \deg p_n)$.
By~\eqref{eq:tau-n-expansion} on $(C, b_C)$, each term $\pi^n p_n(y')$ is a sum of products of at most $n + \deg p_n \le M$ elements of $S$, so \Cref{lem:nash-volume}(ii) gives $\vdeg(|z|) \le M + 1$.
Under $a(t)$ alone, the $t^M$-coefficient of $z(a(t))$ is $\sum_{n + \deg p_n = M} \pi^n p_{n,\mathrm{top}}(y')$, which is a nonzero polynomial over $k$ in the algebraically independent tuple $(\pi, y')$ and therefore nonzero; \Cref{lem:cocharacter-scaling}(i) gives $\vdeg(|z|) \ge M + 1$, completing the proof.
\end{proof}

\begin{table}[htbp]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.22}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{3.4cm}>{\raggedright\arraybackslash}p{3.2cm}>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Ambient Field $F$} & \textbf{$P \cap \acl(F)$} & \textbf{$P^* \cap \acl(F)$} & \textbf{$\Frac(P) \cap \acl(F)$} \\
\midrule
$\cH$ or $\cH_{\exp}$ & $k$ & $\cC$ (CM heights algebra) & $\cH$ \\
$k(y)$ (indep.\ heights on $B/\Q$) & $k$ & $k[c \cdot y : c \in \sL]$ & $k(y)$ \\
$k(\pi, y, e^y)$ & $\bigl\{\sum_{n \ge D(p_n)} \pi^n p_n(y')\bigr\}$ & $k[\pi, \pi^{-1}, y']$ & $k(\pi, y)$ \\
\midrule
\multicolumn{4}{@{}p{\linewidth}@{}}{\textbf{Exact Volume Degrees (real positive values, compactly attained):}} \\
\multicolumn{4}{@{}p{\linewidth}@{}}{$\bullet$\; $\vdeg(\Omega_T R) = [K:\Q]g + r + 1$ for $r \ge 0$ independent points on $g$-dim $A/K$ (\Cref{thm:nonperiod}(ii)).} \\
\multicolumn{4}{@{}p{\linewidth}@{}}{$\bullet$\; $\vdeg(\pi^n |p(y')|) = n + \deg p + 1$ for CM $p \in \Ralg[Y']\setminus\{0\}$ and $n \ge D(p)$ (\Cref{thm:minpi}(i)).} \\
\multicolumn{4}{@{}p{\linewidth}@{}}{$\bullet$\; $\vdeg(\pi^n \mathcal{R}) = n + r + 1$ for CM regulator $\mathcal{R}$ and $n \ge D_{\mathcal{R}} = \max_{x \in W_B}\rank_{\C}[p_1 x \cdots p_r x]$ (\Cref{thm:minpi}(ii)).} \\
\multicolumn{4}{@{}p{\linewidth}@{}}{$\bullet$\; $\vdeg(Z_A) = 2gd + 1$ for semistable $g$-dim $A/K$ of degree $d = [K:\Q]$ (\Cref{thm:faltings}(i)).} \\
\bottomrule
\end{tabularx}
\caption{Summary of exact period-ring intersections and semialgebraic volume degrees established in \Cref{sec:periods-volumes,sec:cm-extended,sec:min-pi-power,sec:faltings}.}
\label{tab:periods-summary}
\end{table}

\begin{example}[CM Regulators in Dimension $1$ and Dimension $g$]\label{ex:cm-regulators}
\leavevmode
\begin{enumerate}
  \item On a CM elliptic curve $E/\Q$, we have $\dim W_T = 1$, so for any $r \ge 1$ independent rational points $P_1,\dots,P_r \in E(\Q)$, the matrix $[p_1 x \cdots p_r x]$ has $1$ row and is non-identically zero, giving $D_{\mathcal{R}} = 1$ and $\vdeg(\pi \mathcal{R}) = r + 2$, matching~\cite[Theorem~B]{Gei26}.
  An explicit rank-$2$ witness ($E : y^2 = x^3 - 34^2 x$) where $D(\hhat(P)\hhat(Q)) = 2$ drops to $D(\mathcal{R}) = 1$ is verified in \Cref{subsec:witness-cm}.
  \item On a $g$-dimensional CM abelian variety $A/\Q$, if $P_1,\dots,P_r \in A(\Q)$ generate a Zariski-dense subgroup of $A^r$, then $W_B = W_A^r$ and the projections $p_1 x,\dots,p_r x \in W_A$ can be chosen independently, yielding $D_{\mathcal{R}} = \min(g, r)$ and $\vdeg(\pi^{\min(g,r)} \mathcal{R}) = r + \min(g, r) + 1$.
\end{enumerate}
\end{example}

\section{Stable Faltings Heights and Conjugate-Isogeny Classes}\label{sec:faltings}

We now turn from N\'eron--Tate heights of points on abelian varieties to the stable Faltings height $h_F(A)$ of an abelian variety $A/k$ itself, proving \Cref{thm:faltings}.
Whereas canonical heights lie inside $\Frac(P)$ and have exponentials transcendental over $\sP$, the stable Faltings height occupies the dual position in the period hierarchy: $e^{-2d h_F(A)}$ is an effective pure period in $P$, while $h_F(A)$ itself is transcendental over $\sP$.

The section is organized as follows.
In \Cref{subsec:faltings-area}, we express $Z_A = e^{-2d h_F(A)}$ as a polynomial in pure abelian periods via conjugate cycles $\kappa_\sigma$ and prove \Cref{thm:faltings}(i) for arbitrary positive-dimensional abelian varieties.
In \Cref{subsec:faltings-isogeny}, we record invariance under conjugation and the $k^\times$-ratio property under isogeny.
In \Cref{subsec:faltings-mt}, we determine the structure of the joint pure Mumford--Tate group of a family of elliptic curves---separating distinct non-CM geometric isogeny blocks via $G^{\mathrm{der}} \twoheadrightarrow \prod \SL_2$ and distinct CM imaginary quadratic fields via $Z_1 \twoheadrightarrow \prod T^1_{K_j}$.
Finally, in \Cref{subsec:faltings-proof}, we verify nonconstancy of each $Z_{E_i}$ on its own independent group factor across all conjugation and isogeny configurations and apply \Cref{thm:ll-schanuel} to complete \Cref{thm:faltings}(ii).

\thmfaltings*

\subsection{Pure-Period Formula for \texorpdfstring{$Z_A$}{Z\_A} and Proof of \texorpdfstring{\Cref{thm:faltings}(i)}{Theorem 1.7(i)}}\label{subsec:faltings-area}

Let $A/k$ be an abelian variety of dimension $g \ge 1$.
By Grothendieck's semistable reduction theorem, $A$ admits a model over a number field $K \subset k$ of degree $d = [K:\Q]$ having semistable reduction at every finite place of $K$.
Let $\cA / \cO_K$ be its N\'eron model, let $M := 0^* \Omega^g_{\cA/\cO_K}$ be the invertible $\cO_K$-module of invariant top differentials, choose any nonzero $m \in M$, and put $I := \#(M / \cO_K m) \in \Z_{\ge 1}$.

For each field embedding $\sigma : K \hookrightarrow \C$, let $m_\sigma$ denote the image of $m$ in $H^0(A^\sigma, \Omega^g_{A^\sigma/\C})$, and define the positive fundamental-domain volume
\begin{equation}\label{eq:area-sigma}
  \cA_\sigma(m) := 2^{-g} i^{g^2} \int_{A^\sigma(\C)} m_\sigma \wedge \overline{m_\sigma} > 0.
\end{equation}
(Indeed, in holomorphic coordinates $z_1,\dots,z_g$ where $m_\sigma = dz_1 \wedge \cdots \wedge dz_g$, rearranging $(dz_1 \wedge \cdots \wedge dz_g) \wedge (d\bar{z}_1 \wedge \cdots \wedge d\bar{z}_g)$ into $\bigwedge_{j=1}^g (dz_j \wedge d\bar{z}_j)$ introduces $(-1)^{g(g-1)/2}$, and since $dz_j \wedge d\bar{z}_j = -2i\, dx_j \wedge dy_j$, the prefactor $2^{-g} i^{g^2} (-1)^{g(g-1)/2} (-2i)^g = (-1)^{g(g+1)} = +1$ yields the positive Euclidean volume of a fundamental domain of the period lattice $\Lambda_\sigma \subset \C^g$; see~\cite[\S26, pp.~98--102]{Mil98}.)
In the fundamental-domain normalization of Faltings~\cite{Fal83} and Milne~\cite[Lemma~26.3 and pp.~99--102]{Mil98}, the stable logarithmic Faltings height $h_F(A)$ satisfies $h_F(A) = \frac{1}{d} \log(I / \prod_{\sigma : K \hookrightarrow \C} \cA_\sigma(m)^{1/2})$ (independent of $m$ by the product formula and independent of the semistable field $K$ by~\cite[Lemma~26.3]{Mil98}), whence
\begin{equation}\label{eq:ZA-def}
  Z_A := e^{-2d h_F(A)} = I^{-2} \prod_{\sigma : K \hookrightarrow \C} \cA_\sigma(m).
\end{equation}

\begin{remark}[Alternative Faltings Height Normalizations]\label{rem:faltings-norm}
Faltings~\cite{Fal83} and Milne~\cite[\S26, p.~102]{Mil98} use the fundamental-domain normalization~\eqref{eq:area-sigma}--\eqref{eq:ZA-def}, whereas alternative metric conventions (such as Deligne~\cite{Del85}) shift $h_F(A)$ by an additive rational multiple of $g\log\pi$ (specifically $+\frac{g}{2}\log\pi$ in~\cite{Del85}).
More generally, shifting $h_F(A)$ by any $\Q$-linear combination $c_1 g\log 2 + c_2 g\log\pi$ cancels identically in every difference $h_F(E) - h_F(E')$ of elliptic curves, leaves $h_F(A) \notin \sP$ unchanged (since $2^{c_1 g} \pi^{c_2 g} e^{h_F(A)} \in \sP \setminus k^\times$ by \Cref{thm:faltings}(i) and \Cref{thm:ll-schanuel}(ii)), and leaves all transcendence degree assertions of \Cref{thm:faltings} with $\pi$ or $\log\pi$ completely unchanged.
Only the exact volume degree $\vdeg(Z_A) = 2gd + 1$ uses the fundamental-domain normalization~\eqref{eq:ZA-def} without extra factors of $\pi$.
\end{remark}

We express each $\cA_\sigma(m)$ as a polynomial in pure algebraic periods.
Write $m = \omega_1 \wedge \cdots \wedge \omega_g$ for a $K$-basis $\omega_1,\dots,\omega_g$ of $H^0(A, \Omega^1_{A/K})$, and fix a positively oriented $\Z$-basis $\gamma_1,\dots,\gamma_{2g}$ of $H_1(A^\sigma(\C), \Z)$.
Let $P_\sigma \in M_{g \times 2g}(\C)$ be the period matrix $(P_\sigma)_{jk} = \int_{\gamma_k} \omega_{j,\sigma}$, and write $P_\sigma = X_\sigma + i Y_\sigma$ with real $g \times 2g$ matrices $X_\sigma, Y_\sigma$.
Then $\cA_\sigma(m) = |\det \binom{X_\sigma}{Y_\sigma}|$, and the identity $\binom{P_\sigma}{\overline{P_\sigma}} = \binom{I_g \; i I_g}{I_g \; -i I_g}\binom{X_\sigma}{Y_\sigma}$ yields
\begin{equation}\label{eq:area-det}
  \cA_\sigma(m) = \pm (2i)^{-g} \det \begin{pmatrix} P_\sigma \\ \overline{P_\sigma} \end{pmatrix}.
\end{equation}
Now let $\bar{\sigma} : K \hookrightarrow \C$ be the complex-conjugate embedding, and let $c_\sigma : A^\sigma(\C) \xrightarrow{\sim} A^{\bar{\sigma}}(\C)$ be the antiholomorphic diffeomorphism given by coordinatewise complex conjugation.
Put $\kappa_\sigma := (c_\sigma)_* : H_1(A^\sigma(\C), \Z) \xrightarrow{\sim} H_1(A^{\bar{\sigma}}(\C), \Z)$.
Because $c_\sigma^* \omega_{j, \bar{\sigma}} = \overline{\omega_{j, \sigma}}$, every entry of $\overline{P_\sigma}$ is a \emph{holomorphic} period on $A^{\bar{\sigma}}$:
\begin{equation}\label{eq:conj-row}
  \overline{(P_\sigma)_{jk}} = \int_{\gamma_k} \overline{\omega_{j,\sigma}} = \int_{\kappa_\sigma(\gamma_k)} \omega_{j, \bar{\sigma}}.
\end{equation}
Crucially, once $\overline{P_\sigma}$ is rewritten via~\eqref{eq:conj-row} as periods of algebraic $1$-forms on $A^{\bar{\sigma}}$ along the fixed Betti homology classes $\kappa_\sigma(\gamma_k)$, both blocks of~\eqref{eq:area-det} transform \emph{holomorphically} (as $F^1$-periods) along the joint comparison orbit of $\Q(1) \oplus \bigoplus_{\sigma : K \hookrightarrow \C} H_1(A^\sigma, \Q)$.

\begin{proof}[Proof of \Cref{thm:faltings}(i)]
Set $\mathbf{H}_A := \Q(1) \oplus \bigoplus_{\sigma : K \hookrightarrow \C} H_1(A^\sigma, \Q)$, a pure rational Hodge structure, and consider the two commuting cocharacters $a(t)$ and $w(s)$ of~\eqref{eq:cocharacters} inside $\MT(\mathbf{H}_A)_{\C}$.
Under $a(t) w(s)$:
\begin{itemize}
  \item On $\Q(1)$ (type $(-1,-1)$, weight $-2$), $a(t)w(s)$ acts as $t s^2$, so $\pi = \tau/(2i) \mapsto t s^2 \pi$.
  \item On each $H_1(A^\sigma)$, $w(s)$ acts as $s$ (weight $-1$) and $a(t)$ multiplies every $F^1$-period by $t$, so every entry of both $P_\sigma$ and $\overline{P_\sigma}$ in~\eqref{eq:area-det}--\eqref{eq:conj-row} is multiplied by $t s$.
\end{itemize}
Hence each $\cA_\sigma(m)$ scales by $(t s)^{2g}$, and~\eqref{eq:ZA-def} gives
\[
  (\pi, Z_A) \longmapsto \bigl(t s^2 \pi,\; (t s)^{2gd} Z_A\bigr) \qquad (t, s \in \C^\times).
\]
Because the exponent matrix $\binom{1 \;\; 2}{2gd \;\; 2gd}$ has determinant $-2gd \neq 0$, the image of $(t, s) \mapsto (t s^2 \pi, (ts)^{2gd} Z_A)$ is all of $(\C^\times)^2$, which is Zariski dense in $\A^2_{\C}$.
By \Cref{lem:subquotient-orbit}, $\pi$ and $Z_A$ are algebraically independent over $k$.
Since $Z_A = e^{-2d h_F(A)}$ is algebraically interdefinable with $e^{h_F(A)}$ over $k$, $\pi$ and $e^{h_F(A)}$ are algebraically independent over $k$.

In particular, $\pi$ and $e^{h_F(A)}$ are multiplicatively independent modulo $k^\times$, so $\log \pi$ and $h_F(A)$ are $\Q$-linearly independent modulo $\cL$.
Because $Z_A$ is a $k$-polynomial in abelian periods, both $\pi$ and $e^{h_F(A)} = Z_A^{-1/(2d)}$ belong to $F_{\one} \subset \sP$.
Applying \Cref{thm:ll-schanuel}(i) to $(\log \pi, h_F(A))$ gives
\[
  \trdeg_{F_{\one}} F_{\one}(\log \pi, h_F(A)) \ge r_{\cL}(\log \pi, h_F(A)) = 2,
\]
so $\log \pi$ and $h_F(A)$ are algebraically independent over $F_{\one}$.
Furthermore, if $h_F(A)$ were in $\sP$, then since $e^{h_F(A)} \in \sP$, \Cref{thm:ll-schanuel}(ii) would give $0 = \trdeg_{\sP} \sP(e^{h_F(A)}) = r_{\cL}(h_F(A))$, forcing $e^{h_F(A)} \in k^\times$, a contradiction; hence $h_F(A)$ is transcendental over $\sP$.

Finally, by~\eqref{eq:ZA-def}--\eqref{eq:conj-row}, $Z_A > 0$ is a $k$-linear combination of products of $2gd$ one-form integrals in $S$, so \Cref{lem:nash-volume}(ii) gives $Z_A \in P$ and $\vdeg(Z_A) \le 2gd + 1$.
Acting by $a(t)$ alone multiplies $Z_A$ by $t^{2gd}$, so \Cref{lem:cocharacter-scaling}(i) gives $\vdeg(Z_A) \ge 2gd + 1$, whence $\vdeg(Z_A) = 2gd + 1$.
\end{proof}

\subsection{Behavior under Conjugation and Isogeny}\label{subsec:faltings-isogeny}

\begin{lemma}[Conjugate-Isogenous Elliptic Curves]\label{lem:faltings-isogeny}
If $E, E'$ are elliptic curves over $k$ with $E \sim E'$, then $e^{h_F(E) - h_F(E')} \in k^\times \cap \R_{>0}$ (in fact, a root of a positive rational number) and $h_F(E) - h_F(E') \in \cL \subset F_{\one} \subset \sP$.
\end{lemma}

\begin{proof}
First, the relation $\sim$ of~\eqref{eq:intro-sim} is an equivalence relation because Galois conjugation preserves $k$-isogenies.
If $E' = E^\sigma$ for some $\sigma \in \Gal(k/\Q)$ and $K$ is a semistable field for $E$, then $\sigma(K)$ is a semistable field for $E^\sigma$ with isomorphic N\'eron model; applying $\sigma$ permutes the embeddings $\sigma' : K \hookrightarrow \C$ in~\eqref{eq:ZA-def} and preserves the finite index $I$, so $h_F(E^\sigma) = h_F(E)$.

Second, suppose $\varphi : E \to E'$ is a $k$-isogeny.
Choose a common number field $K \subset k$ of degree $d$ over which both $E$ and $E'$ have semistable reduction and $\varphi$ is defined.
By the N\'eron mapping property, $\varphi$ extends to a morphism of N\'eron models $\cE \to \cE'$ over $\cO_K$.
Pick nonzero differentials $m \in M = 0^* \Omega^1_{\cE/\cO_K}$ and $m' \in M' = 0^* \Omega^1_{\cE'/\cO_K}$ with indices $I, I' \in \Z_{\ge 1}$.
On the generic fiber, $\varphi^* m' = c m$ for some $c \in K^\times$ (nonzero as $\operatorname{char} K = 0$).
At each embedding $\sigma : K \hookrightarrow \C$, $\varphi_\sigma : E^\sigma(\C) \to (E')^\sigma(\C)$ is a holomorphic covering of degree $\deg \varphi$, so
\[
  |\sigma(c)|^2 \cA_\sigma(m) = \int_{E^\sigma(\C)} \frac{i}{2}\,\varphi_\sigma^*(m'_\sigma \wedge \overline{m'_\sigma}) = (\deg \varphi)\, \cA_\sigma(m').
\]
Taking the product over all $d$ embeddings $\sigma : K \hookrightarrow \C$ in~\eqref{eq:ZA-def} gives
\[
  \frac{Z_{E'}}{Z_E} = \left(\frac{I}{I'}\right)^2 \frac{|\mathrm{Nm}_{K/\Q}(c)|^2}{(\deg \varphi)^d} \in \Q_{>0}.
\]
Taking the $(2d)$-th root gives $e^{h_F(E) - h_F(E')} = (Z_{E'}/Z_E)^{1/(2d)} \in k^\times \cap \R_{>0}$, and taking logarithms gives $h_F(E) - h_F(E') \in \cL \subset F_{\one} \subset \sP$.
\end{proof}

\subsection{Joint Mumford--Tate Group of Elliptic Curves}\label{subsec:faltings-mt}

Now let $E_1,\dots,E_a$ be elliptic curves over $k$ representing $a \ge 1$ pairwise distinct $\sim$-equivalence classes, and fix a common number field $K \subset k$ of degree $d = [K:\Q]$ over which every $E_i$ has semistable reduction.
Consider the pure rational Hodge structure
\[
  \mathbf{H}_{\mathrm{ell}} := \Q(1) \oplus \bigoplus_{i=1}^a \bigoplus_{\sigma : K \hookrightarrow \C} H_1(E_i^\sigma(\C), \Q),
\]
and let $G := \MT(\mathbf{H}_{\mathrm{ell}})$ be its joint Mumford--Tate group, which is connected and reductive.
Let $\chi_{\mathrm{T}} : G \to \G_m$ denote the character giving the action of $G$ on $\Q(1)$.

Partition the finite collection $\{E_i^\sigma : 1 \le i \le a,\, \sigma : K \hookrightarrow \C\}$ into $k$-isogeny classes.
Crucially, because $E_1,\dots,E_a$ belong to pairwise distinct $\sim$-classes, no $E_i^\sigma$ is $k$-isogenous to any $E_j^{\sigma'}$ for $i \neq j$ (otherwise $E_i^{(\sigma')^{-1}\sigma}$ would be $k$-isogenous to $E_j$, giving $E_i \sim E_j$).
Thus the $k$-isogeny classes decompose cleanly according to $i \in \{1,\dots,a\}$.
Within each $k$-isogeny class $\cC$, fixing one representative $E_{\cC}$ identifies $H_1(E^\sigma, \Q)$ with $V_{\cC} := H_1(E_{\cC}, \Q)$ via the isogeny-induced isomorphism of rational Hodge structures.
Let $\cC_1,\dots,\cC_N$ list the distinct non-CM $k$-isogeny classes, and let $K_1,\dots,K_M$ list the distinct imaginary quadratic fields appearing as $\End^0_k(E)$ among the CM $k$-isogeny classes (recall that two CM elliptic curves over $k$ are $k$-isogenous if and only if they share the same imaginary quadratic endomorphism field, and Galois conjugation preserves the isomorphism class of this field).
For each $K_j$, let $T_{K_j} := \Res_{K_j/\Q} \G_m$ and $T^1_{K_j} := \ker(\mathrm{Nm}_{K_j/\Q} : T_{K_j} \to \G_m)$ be its norm-one torus.

\begin{proposition}[Splitting of the Joint Pure Mumford--Tate Group]\label{prop:elliptic-mt-split}
Let $G^{\mathrm{der}} = [G, G]$ be the derived subgroup of $G$, let $Z(G)^\circ$ be the identity component of the center of $G$, and set $Z_1 := (Z(G)^\circ \cap \ker \chi_{\mathrm{T}})^\circ$.
Then:
\begin{enumerate}
  \item $G^{\mathrm{der}}$ acts trivially on $\Q(1)$ and on every CM block, and maps surjectively onto $\prod_{r=1}^N \SL(V_{\cC_r}) \simeq \SL_2^N$.
  \item $Z_1$ acts trivially on $\Q(1)$ and on every non-CM block $V_{\cC_r}$, and maps surjectively onto $\prod_{j=1}^M T^1_{K_j}$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Part~(i).}
For a single non-CM elliptic curve $E_{\cC}$, we have $\End_{\MT(V_{\cC})}(V_{\cC}) = \End^0_k(E_{\cC}) = \Q$ (\cite[Theorem~2.9 and Corollary~15.4(b)]{Mil98}), so $V_{\cC,\C}$ is an irreducible $2$-dimensional representation of the connected reductive group $\MT(V_{\cC})_{\C}$.
The derived subgroup of $\MT(V_{\cC})$ is therefore a nontrivial connected semisimple subgroup of $\SL(V_{\cC}) \simeq \SL_2$, hence equals $\SL(V_{\cC})$.
By Tannakian surjectivity $G \twoheadrightarrow \MT(V_{\cC_r})$, the derived subgroup $G^{\mathrm{der}}$ surjects onto $\SL(V_{\cC_r})$ for every $r$, while acting trivially on $\Q(1)$ and on every CM block (whose Mumford--Tate group is an abelian torus).

To prove joint surjectivity $G^{\mathrm{der}}_{\C} \twoheadrightarrow \prod_{r=1}^N \SL(V_{\cC_r,\C})$, decompose the semisimple complex Lie algebra $\mathfrak{g}^{\mathrm{der}}_{\C} = \bigoplus_\alpha \mathfrak{s}_\alpha$ into simple ideals.
For each $r$, the surjective projection $\pi_r : \mathfrak{g}^{\mathrm{der}}_{\C} \twoheadrightarrow \mathfrak{sl}(V_{\cC_r,\C}) \simeq \mathfrak{sl}_2$ must map a unique simple ideal $\mathfrak{s}_{\alpha(r)} \simeq \mathfrak{sl}_2$ isomorphically onto $\mathfrak{sl}(V_{\cC_r,\C})$ and kill all other ideals (whose images commute with $\mathfrak{sl}_2$).
Suppose for contradiction that $\alpha(r) = \alpha(r')$ for some $r \neq r'$.
Because $\mathfrak{sl}_2$ has a unique $2$-dimensional irreducible representation up to isomorphism, $V_{\cC_r,\C}$ and $V_{\cC_{r'},\C}$ are isomorphic as representations of $G^{\mathrm{der}}_{\C}$.
By Schur's lemma, the connected center $Z(G)^\circ_{\C}$ acts on $V_{\cC_r,\C}$ and $V_{\cC_{r'},\C}$ by scalar characters $\chi_r$ and $\chi_{r'}$ respectively.
Because $\bigwedge^2 V_{\cC_r} \simeq \Q(1)$ via the principal polarization, taking determinants gives $\chi_r^2 = \chi_{\mathrm{T}}|_{Z(G)^\circ_{\C}} = \chi_{r'}^2$.
Connectedness of $Z(G)^\circ_{\C}$ forces $\chi_r = \chi_{r'}$.
Since $G_{\C} = Z(G)^\circ_{\C} \cdot G^{\mathrm{der}}_{\C}$, it follows that $V_{\cC_r,\C} \simeq V_{\cC_{r'},\C}$ as representations of $G_{\C}$, so $\Hom_G(V_{\cC_r}, V_{\cC_{r'}}) \otimes_{\Q} \C = \Hom_{G_{\C}}(V_{\cC_r,\C}, V_{\cC_{r'},\C}) \neq 0$.
Thus there exists a nonzero morphism of rational Hodge structures $V_{\cC_r} \to V_{\cC_{r'}}$, giving a $k$-isogeny $E_{\cC_r} \to E_{\cC_{r'}}$ and contradicting $\cC_r \neq \cC_{r'}$.
Therefore the indices $\alpha(1),\dots,\alpha(N)$ are pairwise distinct, and $G^{\mathrm{der}} \twoheadrightarrow \prod_{r=1}^N \SL(V_{\cC_r})$ is surjective.

\emph{Part~(ii).}
On each non-CM block $V_{\cC_r}$, the scalar character $\chi_r$ of $Z(G)^\circ$ satisfies $\chi_r^2 = \chi_{\mathrm{T}}$, so on the connected subgroup $Z_1 \subseteq \ker \chi_{\mathrm{T}}$ we have $\chi_r^2 = 1$, forcing $\chi_r|_{Z_1} = 1$.
Hence $Z_1$ acts trivially on $\Q(1)$ and on every non-CM block.

For each CM field $K_j$, the Mumford--Tate group of the corresponding block $V_{K_j}$ is $T_{K_j} = \Res_{K_j/\Q} \G_m$ (it centralizes $K_j$ and contains the Hodge torus, whose two conjugate embeddings give two independent characters), with $\chi_{\mathrm{T}}$ restricting to $\mathrm{Nm}_{K_j/\Q}$.
Since $G = Z(G)^\circ \cdot G^{\mathrm{der}}$ and $G^{\mathrm{der}}$ maps trivially to the abelian torus $T_{K_j}$, the projection $\pi_j : Z(G)^\circ \twoheadrightarrow T_{K_j}$ is surjective, with $\mathrm{Nm}_{K_j/\Q} \circ \pi_j = \chi_{\mathrm{T}}|_{Z(G)^\circ}$.
Passing to rationalized character groups (as $\Gal(k/\Q)$-modules), we have decompositions
\[
  X^*(T_{K_j})_{\Q} = \Q \cdot \mathrm{Nm}_{K_j/\Q} \oplus X^*(T^1_{K_j})_{\Q},
  \qquad
  X^*(Z(G)^\circ)_{\Q} = \Q \cdot \chi_{\mathrm{T}} \oplus X^*(Z_1)_{\Q},
\]
and the injective pullback $\pi_j^*$ maps $X^*(T^1_{K_j})_{\Q}$ injectively into $X^*(Z_1)_{\Q}$.
Crucially, $X^*(T^1_{K_j})_{\Q}$ is the $1$-dimensional $\Gal(k/\Q)$-representation given by the quadratic Galois character $\chi_{K_j}$ associated to $K_j/\Q$.
Because $K_1,\dots,K_M$ are pairwise distinct imaginary quadratic fields, the characters $\chi_{K_1},\dots,\chi_{K_M}$ are pairwise non-isomorphic, so the images $\pi_j^*(X^*(T^1_{K_j})_{\Q})$ lie in pairwise distinct isotypic components of $X^*(Z_1)_{\Q}$ and hence form a direct sum inside $X^*(Z_1)_{\Q}$.
Injectivity of $\bigoplus_{j=1}^M X^*(T^1_{K_j})_{\Q} \hookrightarrow X^*(Z_1)_{\Q}$ is equivalent to surjectivity of the torus homomorphism $Z_1 \twoheadrightarrow \prod_{j=1}^M T^1_{K_j}$.
\end{proof}

\subsection{Nonconstancy of Area Products and Proof of \texorpdfstring{\Cref{thm:faltings}(ii)}{Theorem 1.7(ii)}}\label{subsec:faltings-proof}

\begin{proof}[Proof of \Cref{thm:faltings}(ii)]
When $m = 0$, we have $a = 0$; since $\pi \in F_{\one} \setminus k^\times$ is transcendental over $k$, \Cref{thm:ll-schanuel}(i) gives $\trdeg_{F_{\one}} F_{\one}(\log\pi) \ge r_{\cL}(\log\pi) = 1$, so $\trdeg_k k(\pi) = \trdeg_{F_{\one}} F_{\one}(\log\pi) = 1 = 1 + a$.
Assume now $m \ge 1$ (so $a \ge 1$).
By \Cref{lem:faltings-isogeny}, passing from $E_1,\dots,E_m$ to a set of representatives $E_1,\dots,E_a$ of the $a$ distinct $\sim$-equivalence classes does not change either field $k(\pi, e^{h_F(E_i)} : i)$ or $F_{\one}(\log\pi, h_F(E_i) : i)$.
Fix a common semistable field $K$ of degree $d = [K:\Q]$ for $E_1,\dots,E_a$, and retain the notation of \Cref{subsec:faltings-mt}.

\paragraph{Step 1: Independent nonconstancy on $(\ker \chi_{\mathrm{T}})_{\C}$.}
By \Cref{prop:elliptic-mt-split}, for each $1 \le i \le a$ we choose a connected subgroup $H_i \subseteq (G^{\mathrm{der}} \cdot Z_1)_{\C} \subseteq (\ker \chi_{\mathrm{T}})_{\C}$ as follows:
\begin{itemize}
  \item If $E_i$ is non-CM, fix an embedding $\sigma : K \hookrightarrow \C$, let $\cC_r$ be the geometric isogeny class of $E_i^\sigma$, and take $H_i \subset G^{\mathrm{der}}_{\C}$ to be the simple normal subgroup corresponding to the ideal $\mathfrak{s}_{\alpha(r)} \simeq \mathfrak{sl}_2$, so that $H_i$ surjects onto $\SL(V_{\cC_r,\C})$ while acting trivially on all other geometric isogeny blocks and on $\Q(1)$.
  \item If $E_i$ has CM by the imaginary quadratic field $K_j$, take $H_i \subset Z_{1,\C}$ to be a $1$-dimensional subtorus mapping dominantly onto $T^1_{K_j,\C} \simeq \G_{m,\C}$ while acting trivially on all other $T^1_{K_{j'},\C}$ ($j' \neq j$), on all non-CM blocks, and on $\Q(1)$.
\end{itemize}
Because the simple normal factors of $G^{\mathrm{der}}_{\C}$ and the central subtori of $Z_{1,\C}$ pairwise commute, and because distinct $\sim$-classes use pairwise disjoint sets of geometric isogeny classes, the multiplication map yields a morphism $\Phi : \prod_{i=1}^a H_i \to (\ker \chi_{\mathrm{T}})_{\C}$ under which $H_i$ fixes $\pi$ and every $Z_{E_{i'}}$ ($i' \neq i$).

We verify that the regular function $h_i \mapsto Z_{E_i}(h_i)$ on $H_i$ is \emph{nonconstant} for every $1 \le i \le a$:
\begin{enumerate}
  \item \emph{Non-CM case.} Every factor $\cA_{\sigma'}(m)$ ($\sigma' : K \hookrightarrow \C$) in $Z_{E_i}(g) = I_i^{-2}\prod_{\sigma'} \cA_{\sigma'}(m)(g)$ is a polynomial function of $g \in \SL(V_{\cC_r,\C})$, and at $g = 1$ we have $Z_{E_i}(1) = Z_{E_i} > 0$.
  To show $Z_{E_i}(g)$ is nonconstant, it suffices to exhibit $g_0 \in \SL(V_{\cC_r,\C})$ at which the single factor $\cA_\sigma(m)(g_0)$ vanishes (even if other conjugates $E_i^{\sigma'}$ also lie in $\cC_r$, their polynomial factors remain finite at $g_0$, so the product vanishes at $g_0$).
  Write $u \in V_{\sigma,\C}^\vee \setminus \{0\}$ for integration of $\omega_\sigma$.
  \begin{itemize}
    \item If $E_i^{\bar{\sigma}}$ is \emph{not} $k$-isogenous to $E_i^\sigma$, then the second row of~\eqref{eq:area-det} (coming from $E_i^{\bar{\sigma}}$) is a fixed nonzero row $v \in \C^2$ independent of $g$, while the first row is $u g$.
    Since $\SL_2(\C)$ acts transitively on $\C^2 \setminus \{0\}$, there exists $g_0 \in \SL(V_{\cC_r,\C})$ with $u g_0 = v$, forcing $\cA_\sigma(m)(g_0) = 0$.
    \item If $E_i^{\bar{\sigma}}$ \emph{is} $k$-isogenous to $E_i^\sigma$, choose a $k$-isogeny $\varphi : E_i^\sigma \to E_i^{\bar{\sigma}}$, inducing a $G$-equivariant Hodge isomorphism $L := \varphi_* : V_\sigma \xrightarrow{\sim} V_{\bar{\sigma}}$ and satisfying $\varphi^* \omega_{\bar{\sigma}} = \lambda \omega_\sigma$ for some $\lambda \in k^\times$.
    Under $g \in \SL(V_{\sigma,\C})$ (acting as $L g L^{-1}$ on $V_{\bar{\sigma},\C}$), the second row~\eqref{eq:conj-row} becomes
    \[
      \int_{L g L^{-1} \kappa_\sigma(\gamma_k)} \omega_{\bar{\sigma}}
      = \lambda \int_{g L^{-1} \kappa_\sigma(\gamma_k)} \omega_\sigma
      = \lambda \bigl(u g (L^{-1} \kappa_\sigma)\bigr)_k.
    \]
    Let $M := L^{-1} \kappa_\sigma \in \GL(V_{\sigma,\C})$, and verify the Hodge action of the $\C$-linear map $\kappa_\sigma$.
    For $w = w_1 + i w_2 \in V_{\sigma,\C}$ with $w_1, w_2 \in V_{\sigma,\R} := V_\sigma \otimes_{\Q} \R$, extending~\eqref{eq:conj-row} $\R$-linearly gives $\overline{\int_w \omega_\sigma} = \int_{\kappa_\sigma(\bar{w})} \omega_{\bar{\sigma}}$, so $w \in V_\sigma^{0,-1} \iff \bar{w} \in V_\sigma^{-1,0} \iff \kappa_\sigma(\bar{w}) \in V_{\bar{\sigma}}^{0,-1}$; thus $\kappa_\sigma$ \emph{swaps} $(-1,0)$ and $(0,-1)$, whereas $L$ \emph{preserves} them.
    Hence $M = L^{-1}\kappa_\sigma$ swaps $V_\sigma^{-1,0}$ and $V_\sigma^{0,-1}$, so $M$ is not a scalar matrix.
    Choose a nonzero left eigenvector $v \in V_{\sigma,\C}^\vee \setminus \{0\}$ of $M$ ($v M = \mu v$).
    By transitivity of $\SL_2(\C)$ on nonzero rows, pick $g_0 \in \SL(V_{\sigma,\C})$ with $u g_0 = v$.
    Then the two rows of~\eqref{eq:area-det} are $v$ and $\lambda \mu v$, which are proportional, forcing $\cA_\sigma(m)(g_0) = 0$.
  \end{itemize}
  \item \emph{CM case.} Let $E_i$ have CM by $K_j$.
  Over $\C$, $T^1_{K_j}(\C) \simeq \C^\times$ consists of elements $(z, z^{-1})$ acting as $z$ on $V_{\sigma_0}^{-1,0}$ and $z^{-1}$ on $V_{\sigma_0}^{0,-1}$ for a chosen base embedding $\sigma_0$.
  For every $\sigma : K \hookrightarrow \C$, both $E_i^\sigma$ and $E_i^{\bar{\sigma}}$ have CM by $K_j$ and are therefore $k$-isogenous to $E_i^{\sigma_0}$.
  Every $k$-isogeny is holomorphic and hence induces a $G$-equivariant isomorphism of $(-1,0)$-spaces $V_{\sigma_0}^{-1,0} \xrightarrow{\sim} V_\sigma^{-1,0}$ and $V_{\sigma_0}^{-1,0} \xrightarrow{\sim} V_{\bar{\sigma}}^{-1,0}$.
  Because \emph{both} rows of~\eqref{eq:area-det}--\eqref{eq:conj-row} integrate holomorphic $1$-forms ($\omega_\sigma$ on $E_i^\sigma$ and $\omega_{\bar{\sigma}}$ on $E_i^{\bar{\sigma}}$), both rows pair exclusively with $(-1,0)$-components and therefore \emph{both} scale by $z$.
  Consequently, $\cA_\sigma(m)$ scales by $z^2$ for every $\sigma : K \hookrightarrow \C$, so $Z_{E_i}$ scales by $z^{2d}$ (a nontrivial character of $T^1_{K_j,\C}$, hence nonconstant on $H_i$).
\end{enumerate}

\paragraph{Step 2: Zariski density and relative Schanuel descent.}
Because each $h_i \mapsto Z_{E_i}(h_i)$ is a nonconstant regular function on the irreducible variety $H_i$ fixing all other $Z_{E_{i'}}$ and $\pi$, the map $(Z_{E_1},\dots,Z_{E_a}) : \prod_{i=1}^a H_i \to \A^a_{\C}$ is dominant.
Composing with the weight cocharacter $w(s) \in G(\C)$ ($s \in \C^\times$), which sends $\pi \mapsto s^2 \pi$ and $Z_{E_i} \mapsto s^{2d} Z_{E_i}$, gives
\[
  (\pi, Z_{E_1},\dots,Z_{E_a})\bigl(w(s)\cdot \Phi(h_1,\dots,h_a)\bigr)
  = \bigl(s^2 \pi,\; s^{2d} Z_{E_1}(h_1),\dots,\; s^{2d} Z_{E_a}(h_a)\bigr),
\]
whose image is Zariski dense in $\A^{1+a}_{\C}$.
By \Cref{lem:subquotient-orbit}, $\pi, Z_{E_1},\dots,Z_{E_a}$ are algebraically independent over $k$.
Since $e^{h_F(E_i)} = Z_{E_i}^{-1/(2d)}$, we obtain
\[
  \trdeg_k k\bigl(\pi, e^{h_F(E_1)},\dots,e^{h_F(E_a)}\bigr) = 1 + a.
\]

Consequently, $\pi, e^{h_F(E_1)},\dots,e^{h_F(E_a)} \in F_{\one}$ are multiplicatively independent modulo $k^\times$, so $\log \pi, h_F(E_1),\dots,h_F(E_a)$ satisfy $r_{\cL}(\log\pi, h_F(E_1),\dots,h_F(E_a)) = 1 + a$.
Applying \Cref{thm:ll-schanuel}(i) yields
\[
  \trdeg_{F_{\one}} F_{\one}\bigl(\log\pi, h_F(E_1),\dots,h_F(E_a)\bigr) = 1 + a,
\]
proving~\eqref{eq:faltings-trdeg}.

Finally, to prove~\eqref{eq:faltings-equiv}, the implications $E \sim E' \implies e^{h_F(E) - h_F(E')} \in k^\times \implies h_F(E) - h_F(E') \in \cL \subset \sP$ hold by \Cref{lem:faltings-isogeny}.
Conversely, suppose $E \not\sim E'$ (so $a = 2$ for the pair $(E, E')$), and assume for contradiction that $z := h_F(E) - h_F(E') \in \sP$.
Then $e^z = e^{h_F(E) - h_F(E')} \in \sP$ as well, so \Cref{thm:ll-schanuel}(ii) gives $r_{\cL}(z) = \trdeg_{\sP} \sP(e^z) = 0$, i.e., $z \in \cL$ and $e^{h_F(E) - h_F(E')} \in k^\times$, contradicting $\trdeg_k k(\pi, e^{h_F(E)}, e^{h_F(E')}) = 3$.
Hence $h_F(E) - h_F(E') \notin \sP$, completing the proof of \Cref{thm:faltings}.
\end{proof}

\section{Effective Decision Procedures and Explicit Witnesses}\label{sec:algorithms}

In this section we prove \Cref{thm:algo}, turning our geometric and Hodge-theoretic criteria into terminating algorithms, and we present and verify two explicit arithmetic witnesses illustrating \Cref{thm:silverman}(iv) and \Cref{thm:minpi}(i)--(ii).
All algebraic numbers are represented by minimal polynomials over $\Q$ and isolating rectangles in $\C$; line bundles on projective abelian varieties are represented by rational linear combinations of bundles given by algebraic transition functions on finite Zariski open covers.
We establish theoretical termination without claiming polynomial-time complexity bounds.

\thmalgo*

\subsection{Computing the Minimal Abelian Subvariety \texorpdfstring{$B$}{B} from First Homology}\label{subsec:algo-B}

Expand the input data $(A_i, P_i, L_i)_{i=1}^m$ over a common number field $K \subset k$ to the geometric product $T_k = \prod_{\sigma : K \hookrightarrow k} \prod_{i=1}^m A_i^\sigma$ of dimension $g$ with marked point $x = ((P_i^\sigma)) \in T_k(k)$ (we never need explicit Weil-restriction descent equations for $T/\Q$).

\paragraph{Step 1: Period matrix $\Pi$ and abelian logarithm $\ell$ as Kontsevich--Zagier inputs.}
From the projective equations, origin $0$, and group law $\mu : T_k \times T_k \to T_k$, compute a $k$-basis of the cotangent space $T^*_0 T_k$ and pull it back by translation $t_{-z}^*$ to obtain an explicit $k$-basis $\omega_1,\dots,\omega_g$ of invariant regular $1$-forms on affine charts covering $T_k$.
Embed $T_k(\C) \subset \PP^N(\C)$ as a compact smooth real algebraic variety in $\R^{(N+1)^2}$ via the real Veronese map sending $[z_0:\dots:z_N]$ to the real diagonal entries $|z_a|^2 / \sum_c |z_c|^2$ together with the real and imaginary parts of the upper-triangular entries $z_a \bar{z}_b / \sum_c |z_c|^2$ ($a < b$), and record the real algebraic involution $\kappa$ on $T_k(\C)$ acting by coordinatewise conjugation composed with the embedding swap $\sigma \mapsto \bar{\sigma}$.
By effective semialgebraic triangulation~\cite[Chapter~5]{BPR06}, compute a finite semialgebraic simplicial complex $K_{\mathrm{tri}}$ homeomorphic to $T_k(\C)$ over $\Ralg$ containing $\{0, x\}$ as vertices.
Using Smith normal form on the integer boundary matrices of $K_{\mathrm{tri}}$, compute a $\Z$-basis $\gamma_1,\dots,\gamma_{2g}$ of $H_1(T_k(\C), \Z)$ and a relative $1$-chain $\delta$ with $\partial \delta = [x] - [0]$ (taking $\delta = 0$ if $x = 0$).

To pass $\Pi$ and $\ell$ to \Cref{thm:goel-algo}, search systematically over finite covers of the edges of $\gamma_1,\dots,\gamma_{2g}$ and $\delta$ by \'etale affine coordinate charts over $\Ralg$, compact rational closed balls in chart images, and semialgebraic sheet-selection formulas; using Tarski--Seidenberg quantifier elimination over $\Ralg$~\cite{BPR06}, verify that each ball lifts homeomorphically to a smooth Nash sheet containing the corresponding edge segment, and replace each edge by the lifted straight-line Nash arc as in \Cref{lem:nash-volume}(i).
Compactness guarantees termination.
The real and imaginary parts of the resulting integrals of $\omega_1,\dots,\omega_g$ along $\gamma_1,\dots,\gamma_{2g}$ and $\delta$ form a single finite tuple of raw Kontsevich--Zagier integral data with algebraic integrands specified by semialgebraic graphs over $\Ralg$.
Applying Goel's algorithm (\Cref{thm:goel-algo}) computes the reduced Gr\"obner basis over $k$ of the full polynomial relation ideal of the real $2g \times 2g$ invertible matrix $\Pi_{\R}$ representing $\Pi : \R^{2g} \xrightarrow{\sim} \C^g \simeq \R^{2g}$ and the vector $\ell_{\R} \in \R^{2g}$ representing $\ell = (\int_\delta \omega_j)$.

\paragraph{Step 2: Computing $I_k(z, J)$ and extracting rational linear relations.}
Set $z := \Pi^{-1} \ell \in \R^{2g}$ (well-defined modulo $\Z^{2g}$) and $J := \Pi^{-1} \circ i \circ \Pi \in \GL_{2g}(\R)$ (the real complex-structure matrix satisfying $J^2 = -I$).
Adjoin indeterminates $Z = (Z_1,\dots,Z_{2g})$, $J_{pq}$ ($1 \le p,q \le 2g$), and $U$, add the equations $\Pi_{\R} Z = \ell_{\R}$, $\Pi_{\R} J = M_i \Pi_{\R}$ (where $M_i$ is multiplication by $i$ on $\C^g \simeq \R^{2g}$), and $U \det(\Pi_{\R}) = 1$, and eliminate $\Pi_{\R}, \ell_{\R}, U$ via Gr\"obner bases to obtain the exact polynomial relation ideal $I_k(z, J) \subset k[Z, (J_{pq})]$.

Notice how to extract all $\Q$-linear (or affine $\Q$-linear) relations among any subset of coordinates $v_1,\dots,v_M$ from their exact ideal $I_k(v)$: computing a degree-graded (e.g., degrevlex) Gr\"obner basis of $I_k(v)$, its elements of degree at most $1$ span the $k$-vector space $L_k^{\mathrm{aff}} \subset k^{M+1}$ of all affine $k$-linear relations $c_0 + \sum_{j=1}^M c_j v_j = 0$, defined over a single explicitly given number field $K_1$.
(When homogeneous linear relations are desired, first intersect $L_k := L_k^{\mathrm{aff}} \cap \{c_0 = 0\} \subset k^M$ over $K_1$; write $N_0 \in \{M, M+1\}$ for the ambient dimension.)
To compute the rational subspace $L_k \cap \Q^{N_0}$, compute a $K_1$-basis of the annihilator $L_k^\perp \subset (K_1^{N_0})^\vee$, expand each row of $L_k^\perp$ in a $\Q$-basis of $K_1$ into $[K_1:\Q]$ rational rows, and take the $\Q$-kernel of the resulting rational matrix.

\paragraph{Step 3: Iterative computation of $W = H_1(B, \Q)$.}
Set $V := \Q^{2g}$ (in the basis $\gamma_1,\dots,\gamma_{2g}$).
Using Step~2 on $I_k(z) = I_k(z, J) \cap k[Z]$ (with the constant $1$ included), compute the rational subspace
\[
  W_0 := \{a \in V^\vee : a(z) \in \Q\}^\perp \subseteq V.
\]
Recursively, for $j \ge 0$, given a $\Q$-basis of $W_j \subseteq V$, use Step~2 on $I_k(J) = I_k(z, J) \cap k[(J_{pq})]$ to compute
\[
  W_{j+1} := \bigl\{a \in V^\vee : a|_{W_j} = 0 \text{ and } a(J w) = 0 \text{ for every basis vector } w \in W_j\bigr\}^\perp \subseteq V.
\]
Since $W_0 \subseteq W_1 \subseteq \cdots \subseteq V$ is an ascending chain of subspaces of $\Q^{2g}$, it stabilizes at some $W := W_j = W_{j+1}$ with $j \le 2g$.

\begin{lemma}[Correctness of the $W$-Iteration]\label{lem:W-iteration}
The terminal subspace $W \subseteq \Q^{2g}$ equals $H_1(B(\C), \Q)$, where $B = (\overline{\Z x}^{\Zar})^\circ \subseteq T_k$.
\end{lemma}

\begin{proof}
Because $W_{j+1} = W$, every $a \in W^\perp$ satisfies $a(Jw) = 0$ for all $w \in W$, so $J(W_{\R}) \subseteq W_{\R}$ (hence $J(W_{\R}) = W_{\R}$ as $J^2 = -I$).
Thus $B_W := W_{\R} / (W_{\R} \cap \Z^{2g})$ is a closed complex subtorus of $T_k(\C) = \R^{2g}/\Z^{2g}$.
By Chow's theorem, $B_W$ is an abelian subvariety of $T_k$.
From the definition of $W_0$, choosing a $\Q$-basis of $\{a \in V^\vee : a(z) \in \Q\}$ gives a rational linear system $A z = c \in \Q^s$ with $W_0 = \ker A$; picking any rational solution $v_0 \in \Q^{2g}$ of $A v_0 = c$ yields $z - v_0 \in W_{0,\R} \subseteq W_{\R}$.
Choosing $N \in \Z_{\ge 1}$ with $N v_0 \in \Z^{2g}$ shows $N z \in W_{\R} + \Z^{2g}$, i.e., $N x \in B_W(\C)$, whence $B \subseteq B_W$ and $H_1(B, \Q) \subseteq W$.

Conversely, put $U := H_1(B, \Q) \subseteq V$.
Since $B$ is a complex subtorus containing $N_0 x$ for some $N_0 \ge 1$, we have $J(U_{\R}) = U_{\R}$ and $z \in U_{\R} + \Q^{2g}$.
The second property forces $a(z) \in \Q$ for all $a \in U^\perp$, so $W_0 \subseteq U$.
By induction, if $W_j \subseteq U$, then $J(W_j) \subseteq J(U_{\R}) = U_{\R}$, so every $a \in U^\perp$ satisfies $a|_{W_j} = 0$ and $a(J w) = 0$ for all $w \in W_j$, giving $W_{j+1} \subseteq U$.
Hence $W \subseteq U = H_1(B, \Q)$, proving $W = H_1(B, \Q)$.
\end{proof}

\subsection{Chern Classes, Relation Ideals, Signs, and Period-Ring Membership}\label{subsec:algo-rest}

\begin{proof}[Proof of \Cref{thm:algo}]
\emph{Part~(i): Computing $\Lambda$ and relation ideals.}
Fix the given projective embedding $\iota : T_k \hookrightarrow \PP^N$ with hyperplane bundle $\cO(1)$.
For each constituent line bundle $L$ on a factor $A_i^\sigma$ (pulled back to $T_k$ and given by transition functions on an open cover), search over integers $n \ge 1$ and finite tuples of algebraic sections of $L \otimes \cO(n)$ (verifying gluing along the transition functions and checking via Gr\"obner bases that the sections have no common zeros on $T_k$); since $L \otimes \cO(n)$ is globally generated for all sufficiently large $n$, this search terminates and produces an explicit morphism $\varphi : T_k \to \PP^s$ with $\varphi^* \cO_{\PP^s}(1) \simeq L \otimes \cO(n)$.

Equip $\PP^s(\C)$ and $\PP^N(\C)$ with fixed semialgebraic triangulations over $\Ralg$ (in which a standard projective line $\PP^1(\C)$ is a subcomplex), and compute simplicial approximations to the continuous semialgebraic maps $\varphi$, $\iota$, and the group law $\mu : T_k \times T_k \to T_k$ by iterating barycentric subdivision of $K_{\mathrm{tri}}$ (and of the product triangulation $K_{\mathrm{tri}} \times K_{\mathrm{tri}}$) until the simplicial star condition is certified by Tarski--Seidenberg quantifier elimination over $\Ralg$~\cite{BPR06}.
From these simplicial maps, compute the integer pairings $\langle \varphi^* h_s - n \iota^* h_N,\; \mu_*(\gamma_a \times \gamma_b) \rangle \in \Z$ for $1 \le a, b \le 2g$, where $h_s \in H^2(\PP^s(\C), \Z)$ is the standard generator evaluating to $+1$ on a complex projective line $\PP^1(\C) \subset \PP^s(\C)$ with its complex orientation.
Under the identification $H^2(T_k(\C), \Q) = \bigwedge^2 V^\vee$, this computes the exact rational skew-symmetric matrices of $c_1(D_1),\dots,c_1(D_m)$ in the basis $\gamma_1,\dots,\gamma_{2g}$.
Restricting these matrices to the subspace $W = H_1(B, \Q)$ computed in \Cref{subsec:algo-B} and applying Smith normal form computes a $\Z$-basis of
\[
  \Lambda = \ker\Bigl(\Z^m \longrightarrow \bigwedge\nolimits^2 W^\vee,\quad a \longmapsto \sum_{i=1}^m a_i c_1(D_i)|_W\Bigr).
\]
By \Cref{thm:main}, the linear forms $\sum_i a_i T_i$ ($a \in \Lambda$) generate the full polynomial relation ideal of $(y_1,\dots,y_m)$ over $k$, and together with $U^a - 1$ ($a \in \Lambda$) generate the full Laurent relation ideal of $(y, e^y)$ (whose contraction to $k[T, U]$ is computed by saturating with respect to $U_1 \cdots U_m$).
For any tuple of height pairings $\langle P_a, P_b \rangle_L = \frac{1}{2}(\hhat_L(P_a + P_b) - \hhat_L(P_a) - \hhat_L(P_b))$ and subgroup regulators (polynomials in those pairings), adjoining defining graph equations and eliminating via Gr\"obner bases computes their exact polynomial relation ideal.

\emph{Part~(ii): Sign decidability.}
Given a real algebraic polynomial $F(y, e^y)$, first test whether $F(y, e^y) = 0$ using the exact relation ideal from part~(i).
If $F(y, e^y) \neq 0$, it suffices to compute convergent certified rational intervals around every canonical height $\hhat_{L_i}(P_i)$ (since standard interval arithmetic for polynomials and $\exp$ then separates $F(y, e^y)$ from $0$ in finitely many steps).
Clearing the rational denominator of each $L_i \in \Pic(A_i) \otimes \Q$ first, write each resulting honest symmetric line bundle $M_0$ on $A_i$ as $M_1 \otimes M_2^{-1}$ with $M_1, M_2$ symmetric and very ample (by enumerating $n \ge 1$ until both $M_2 = \cO(n) \otimes [-1]^*\cO(n)$ and $M_1 = M_0 \otimes M_2$ yield projective embeddings, certified by Gr\"obner bases).
For a symmetric very ample bundle $M$, since $[2]^* M \simeq M^{\otimes 4}$, search over powers $M^{\otimes q}$ ($q \ge 1$) giving a Veronese embedding $A_i \hookrightarrow \PP^D$ together with homogeneous quartics $F_0,\dots,F_D$ representing $[2] : A_i \to A_i$ with no common zeros on $A_i$ (guaranteed to exist once $M^{\otimes q}$ is normally generated).
By effective projective Nullstellensatz (Gr\"obner bases), compute an integer $d \ge 1$ and homogeneous polynomials $G_{ab}$ such that $x_a^d \equiv \sum_{b=0}^D G_{ab}(x) F_b(x) \pmod{I(A_i)}$.
Bounding the coefficients of $F_b$ and $G_{ab}$ at the archimedean places and the finitely many primes where they are non-integral gives an explicit computable constant $C > 0$ such that $|h_{\PP^D}(2Q) - 4 h_{\PP^D}(Q)| \le C$ for all $Q \in A_i(k)$.
Telescoping gives
\[
  \Bigl|\hhat_{M^{\otimes q}}(P_i) - 4^{-n} h_{\PP^D}(2^n P_i)\Bigr| \le \frac{C}{3 \cdot 4^n} \qquad (\forall n \ge 1).
\]
Computing $h_{\PP^D}(2^n P_i)$ to arbitrary rational precision and dividing by $q$ produces arbitrarily tight certified intervals for $\hhat_M(P_i)$, terminating sign determination.

\emph{Part~(iii): Computing $\sL$, period-ring membership, and $D(p)$.}
If $r = 0$, then every $y_i = 0$ and $\sL = \{0\}$: any rational expression $Q(\pi, y, e^y)$ reduces to a univariate rational function $Q(\pi, 0, 1) \in k(\pi)$, whose nonvanishing denominator and membership in $\Frac(P) \cap k(\pi) = k(\pi)$, $P^* \cap k(\pi) = k[\pi, \pi^{-1}]$, or $P \cap k(\pi) = k[\pi]$ are read directly from its reduced form, with minimal clearing power $n = \max(0, -\operatorname{ord}_\pi Q)$ and exact volume degree $1 + n + \deg_\pi Q$ in the real case.
Assume now $r \ge 1$ (so $\dim B \ge 1$).
Let $V_B := W = H_1(B, \Q)$ and $J_B := J|_{V_{B,\R}}$ (its entries are known rational linear combinations of the entries of $J$, so their exact polynomial relation ideal $I_k(J_B)$ is extracted from $I_k(J)$).
Because $A_B = \End^0_k(B) = \{a \in \End_{\Q}(V_B) : a J_B = J_B a\}$, extracting all homogeneous $\Q$-linear relations among the entries of $J_B$ from the degree-$1$ part of $I_k(J_B)$ computes a $\Q$-basis of $A_B$, and hence a $\Q$-basis $\varphi_1,\dots,\varphi_s$ of the annihilator $A_B^\perp \subset \End_{\Q}(V_B)^\vee$.
Take the conjugate-averaged symmetric ample hyperplane class $\widetilde{L}_0$ restricted to $B$, whose nondegenerate alternating matrix $\Psi$ on $V_B$ is computed as in part~(i).
For a $\Q$-basis $d_{i_1},\dots,d_{i_r}$ of $\Span_{\Q}\{d_1,\dots,d_m\}$ with alternating matrices $\Psi_1,\dots,\Psi_r$ on $V_B$, compute the rational endomorphisms $f_\nu := \Psi^{-1} \Psi_\nu \in \End_{\Q}(V_B)$ (so $\psi(u, f_\nu v) = \psi_\nu(u, v)$).

Check the complex-structure eigenspaces on $V_{B,\C}$: for every $v \in V_{B,\R}$, $\omega(J_B v) = \Pi(J_B v) = i \Pi(v) = i \omega(v)$; extending $\C$-linearly shows $W_B := V_{B,\C}^{-1,0} = \ker(J_B - i I)$ and $\overline{W}_B := V_{B,\C}^{0,-1} = \ker(J_B + i I)$, so the projections onto $\overline{W}_B$ and $W_B$ are respectively
\[
  \Pi_0 = \frac{I + i J_B}{2}, \qquad \Pi_W = \frac{I - i J_B}{2}.
\]
By \Cref{prop:galois-descent-L}(i) and~(iii), $\sL$ has a $\Q$-basis, and a rational vector $c \in \Q^r$ lies in $\sL$ if and only if $f_c \Pi_0 \in A_B \otimes_{\Q} \C$, i.e., if and only if
\[
  \varphi_\alpha\Bigl(\sum_{\nu=1}^r c_\nu f_\nu \frac{I + i J_B}{2}\Bigr) = 0 \qquad (1 \le \alpha \le s).
\]
Using the homogeneous degree-$1$ part of $I_k(J_B)$ (noting $i \in k$) and rational intersection as in Step~2 of \Cref{subsec:algo-B} yields an exact $\Q$-basis $c^{(1)},\dots,c^{(\ell)}$ of $\sL$---without computing $\MT(B)$.

Now let $Q$ be a rational expression over $k$ in $\pi$, $y$, and $e^y$.
Let $y_{\mathrm{ind}}$ denote the independent height basis $(y_{i_1},\dots,y_{i_r})$.
Using part~(i) (and noting $\pi$ is algebraically independent from $y_{\mathrm{ind}}$, while $e^{y_{\mathrm{ind}}}$ are algebraically independent over $\sP \supset k(\pi, y_{\mathrm{ind}})$), perform the unimodular change of variables eliminating the dependent heights and exponentials to $0$ and $1$, test whether the denominator vanishes identically, and reduce $Q$ to lowest terms in $k(\pi, y_{\mathrm{ind}}, e^{y_{\mathrm{ind}}})$.
By \Cref{thm:minpi}(iii):
\begin{itemize}
  \item $Q \in \Frac(P)$ if and only if the reduced rational function has no dependence on any exponential variable $e^{y_{\mathrm{ind}}}$;
  \item $Q \in P^*$ if and only if it lies in $k[\pi, \pi^{-1}, y']$, where $y' = (y'_1,\dots,y'_\ell)$ are the coordinates $y'_\alpha := c^{(\alpha)} \cdot y_{\mathrm{ind}}$ given by our $\Q$-basis of $\sL$.
\end{itemize}
Finally, to test $Q \in P$ and compute the minimal integer $n \ge 0$ with $\pi^n Q \in P$ when $Q = \sum_a \pi^a p_a(y') \in P^* \setminus \{0\}$, we compute $D(p_a)$ directly on $B$ without finding equations for the CM image $C \subseteq B$.
Using iterated barycentric subdivision of $K_{\mathrm{tri}}$ and Tarski--Seidenberg quantifier elimination for the real-algebraic involution $\kappa$ on $T_k(\C)$, compute a simplicial approximation to $\kappa$ and hence the exact rational matrix of $\kappa|_{V_B}$ on $V_B$.
Set $g_\alpha := f_{c^{(\alpha)}} \in \End_{\Q}(V_B)$ ($1 \le \alpha \le \ell$), and substitute $x := \frac{1}{2}(I - i J_B) \beta$ (where $\beta = (\beta_1,\dots,\beta_{\dim V_B})$ are formal indeterminates traversing all of $V_{B,\C}$, so $x$ traverses $W_B = H_1(B,\C)^{-1,0}$) into $R'_\alpha(x) = \psi(g_\alpha x, \kappa x)$.
As verified in the proof of \Cref{thm:minpi}(iii), for the common CM subvariety $C = \sum_{\alpha=1}^\ell \im(g_\alpha) \subseteq B$ with Rosati self-adjoint projection $e_C = i_C(i_C^\vee \lambda i_C)^{-1} i_C^\vee \lambda$, we have $e_C g_\alpha = g_\alpha e_C = g_\alpha$ and $e_C \kappa = \kappa e_C$, so $\psi(g_\alpha x, \kappa x) = \psi(g_\alpha (e_C x), \kappa (e_C x))$ yields the exact same $s$-degree $D(p_a)$ as working on $C$.
Every coefficient of $s^j (Y')^\mu \beta^\gamma$ in $p_a(Y' + s R'(x))$ is an explicit polynomial over $k$ in the entries of $J_B$, whose vanishing is decided exactly by reduction modulo the Gr\"obner basis of $I_k(J_B)$.
Hence $D(p_a)$ is computable for every $a$, the minimal $n \ge 0$ with $\pi^n Q \in P$ is $\max(0, \max_{p_a \neq 0}(D(p_a) - a))$, and in the real case the exact volume degree is $1 + \max_{p_a \neq 0}(n + a + \deg p_a)$ by \Cref{thm:minpi}(iii).
\end{proof}

\subsection{Explicit Witness 1: Non-CM Counterexample to Silverman's Question 5.8}\label{subsec:witness-noncm}

We now complete the proof of \Cref{thm:silverman}(iv), showing unconditionally that $\Z$-independence of points fails to guarantee algebraic independence of canonical heights even on a single \emph{non-CM} elliptic curve over a quadratic field (complementing Geiger's CM counterexample~\cite[\S15]{Gei26}).

\begin{proof}[Proof of \Cref{thm:silverman}(iv)]
Consider the elliptic curve $E/\Q$ and its quadratic twist $E'/\Q$ by $d = 7$:
\[
  E : y^2 = x^3 - x + 1,
  \qquad
  E' : y^2 = x^3 - 49x + 343,
\]
with rational/quadratic points
\[
  P := (0, 1) \in E(\Q),
  \qquad
  Q := (2, \sqrt{7}) \in E(\Q(\sqrt{7})),
  \qquad
  R := P + Q, \qquad S := P - Q.
\]
Under the $\Q(\sqrt{7})$-isomorphism $(x, y) \mapsto (7x, 7\sqrt{7}\, y)$ from $E$ to $E'$, the point $Q$ maps to the rational point $Q' := (14, 49) \in E'(\Q)$.
The common $j$-invariant is
\[
  j(E) = j(E') = 1728 \cdot \frac{4(-1)^3}{4(-1)^3 + 27(1)^2} = -\frac{6912}{23} \notin \Z.
\]
Because every CM elliptic curve has an algebraic integer $j$-invariant~\cite[Theorem~II.6.1]{Sil94} (see also~\cite[Corollary~3.7]{JiCM}), $E$ has no complex multiplication.

Both short Weierstrass models have good reduction at $p = 3$ and $p = 5$ (since $\Delta_E = -16 \cdot 23$ and $\Delta_{E'} = -16 \cdot 7^6 \cdot 23$).
Direct point counting over $\F_3$ and $\F_5$ (reproducibly verified by \texttt{scripts/verify\_non\_cm\_counterexample.py}) gives the counts in \Cref{tab:noncm-witness}.
By injectivity of reduction on prime-to-$p$ torsion~\cite[Proposition~VII.3.1(b)]{Sil09}:
\begin{itemize}
  \item For $E$: $|E(\Q)_{\tors}|$ has prime-to-$3$ part dividing $\#E(\F_3) = 7$ and prime-to-$5$ part dividing $\#E(\F_5) = 8$. Since $3 \nmid 8$, $5 \nmid 7$, and $\gcd(7, 8) = 1$, we have $E(\Q)_{\tors} = \{O\}$.
  \item For $E'$: similarly $3 \nmid 4$, $5 \nmid 7$, and $\gcd(7, 4) = 1$, so $E'(\Q)_{\tors} = \{O\}$.
\end{itemize}
Hence $P \in E(\Q) \setminus \{O\}$ and $Q' \in E'(\Q) \setminus \{O\}$ (therefore $Q \in E(\Q(\sqrt{7}))$) both have infinite order.
Let $\sigma \in \Gal(\Q(\sqrt{7})/\Q)$ be the nontrivial automorphism ($\sigma(\sqrt{7}) = -\sqrt{7}$).
Then $\sigma(P) = P$ and $\sigma(Q) = -Q$.
If $a P + b Q$ is torsion for integers $a, b \in \Z$, then adding and subtracting $\sigma(a P + b Q) = a P - b Q$ shows that $2a P$ and $2b Q$ are torsion, forcing $a = b = 0$.
Thus $P, Q$ are $\Z$-linearly independent in $E(\Q(\sqrt{7}))$, and therefore so are $R = P + Q$ and $S = P - Q$.
Yet $\sigma(R) = P - Q = S$, so $\hhat_E(R) = \hhat_E(S)$ unconditionally.

Moreover, because $\#E(\F_5) = 8 \neq 4 = \#E'(\F_5)$, $E$ and $E'$ are not $\Q$-isogenous.
Set $u := \hhat_E(P)$ and $v := \hhat_E(Q) = \hhat_{E'}(Q')$.
By \Cref{thm:silverman}(i) applied to the product $E \times E'$ of two $\Q$-non-isogenous non-CM elliptic curves, $u$ and $v$ are algebraically independent over $F_0$.
Because $\langle P, Q \rangle = \langle \sigma(P), \sigma(Q) \rangle = \langle P, -Q \rangle = -\langle P, Q \rangle$, we have $\langle P, Q \rangle = 0$, and therefore the height Gram matrix of $(R, S)$ is
\[
  Y_{R, S} = \begin{pmatrix} u + v & u - v \\ u - v & u + v \end{pmatrix},
  \qquad
  \det Y_{R, S} = (u + v)^2 - (u - v)^2 = 4 u v.
\]
Hence $\trdeg_{F_0} F_0(\hhat_E(R), \hhat_E(S)) = 1$ (and $\trdeg_k k(\hhat_E(R), \hhat_E(S), e^{\hhat_E(R)}, e^{\hhat_E(S)}) = 2$), while the three upper-triangular entries of $Y_{R, S}$ have transcendence degree $2$, and the regulator $4uv$ is transcendental over $F_0$ and lies outside $P^*$ by \Cref{thm:cm}(ii) (as $E$ is non-CM).
\end{proof}

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}lcccc@{}}
\toprule
\textbf{Curve} & \textbf{Weierstrass Model} & \textbf{$j$-invariant} & \textbf{$\#(\F_3)$} & \textbf{$\#(\F_5)$} \\
\midrule
$E$ & $y^2 = x^3 - x + 1$ & $-6912/23$ & $7$ & $8$ \\
$E'$ & $y^2 = x^3 - 49x + 343$ & $-6912/23$ & $7$ & $4$ \\
\bottomrule
\end{tabular}
\caption{Good-reduction point counts certifying trivial rational torsion and $\Q$-non-isogeny for the non-CM witness in \Cref{thm:silverman}(iv) (verified by \texttt{verify\_non\_cm\_counterexample.py}).}
\label{tab:noncm-witness}
\end{table}

\subsection{Explicit Witness 2: Rank-Two CM Denominator-Degree Drop}\label{subsec:witness-cm}

To illustrate \Cref{thm:minpi}(i)--(ii) concretely, we verify a rank-$2$ CM elliptic curve over $\Q$ where the product of two diagonal heights requires $\pi^2$ to land in $P$, whereas the regulator requires only $\pi$.

\begin{example}[Hand-Verifiable CM Curve of Rank $\ge 2$]\label{ex:cm-34}
Consider the CM elliptic curve over $\Q$ (with endomorphism $(x, y) \mapsto (-x, i y)$ over $\Q(i)$)
\[
  E : y^2 = x^3 - 34^2 x,
  \qquad
  P := (-16, 120) \in E(\Q), \qquad Q := (-2, 48) \in E(\Q).
\]
At the good primes $p = 3$ and $p = 7$, direct counting gives $\#E(\F_3) = 4$ and $\#E(\F_7) = 8$.
Because $3 \nmid 8$, $7 \nmid 4$, and $\gcd(4, 8) = 4$, injectivity of reduction on prime-to-$p$ torsion forces $|E(\Q)_{\tors}| \mid 4$; since $E(\Q)[2] = \{O, (0,0), (34,0), (-34,0)\}$ has order $4$, we have $E(\Q)_{\tors} = E(\Q)[2]$.

Let $\delta = (\delta_0, \delta_{34}, \delta_{-34}) : E(\Q) \to (\Q^\times/\Q^{\times 2})^3$ be the standard complete $2$-descent homomorphism sending $(x, y) \mapsto (x, x - 34, x + 34)$ (replacing $x - e$ at a $2$-torsion point $(e, 0)$ by $3e^2 - 34^2$, and sending $O \mapsto (1, 1, 1)$).
Direct evaluation (reproducibly verified by \texttt{scripts/verify\_cm\_denominator\_degree.py}) yields the squarefree classes in \Cref{tab:cm-witness}.
Every nonzero $2$-torsion point has at least one coordinate divisible by an odd power of $17$, whereas $\delta(P)$, $\delta(Q)$, and $\delta(P + Q)$ are all nontrivial and have no coordinate divisible by $17$.
Hence the images of $P$ and $Q$ in $E(\Q)/(2E(\Q) + E(\Q)_{\tors})$ are $\F_2$-linearly independent, so $m P + n Q \in E(\Q)_{\tors}$ forces $m, n$ to be even; dividing $(m, n)$ repeatedly by $2$ yields $m = n = 0$, proving that $P$ and $Q$ are $\Z$-linearly independent modulo torsion.

Let $A := \hhat_E(P)$, $C := \hhat_E(Q)$, and $B_0 := \langle P, Q \rangle_E$.
Since $\End^0_{\Q}(E) = \Q$, \Cref{thm:silverman}(i) implies that $A, B_0, C$ are algebraically independent over $F_0$.
By \Cref{thm:minpi}(ii) and \Cref{ex:cm-regulators}(i), up to a uniform nonzero factor the residue shift is $(A + s u^2, B_0 + s u v, C + s v^2)$, giving
\[
  (A + s u^2)(C + s v^2) = AC + s(A v^2 + C u^2) + s^2 u^2 v^2,
\]
\[
  (A + s u^2)(C + s v^2) - (B_0 + s u v)^2 = (AC - B_0^2) + s(A v^2 + C u^2 - 2 B_0 u v).
\]
Thus $D(AC) = 2$ while $D(AC - B_0^2) = 1$: by \Cref{thm:minpi}(i), the product $AC$ requires $\pi^2$ to enter $P$ (with $\vdeg(\pi^2 AC) = 5$), whereas the regulator $\mathcal{R} = AC - B_0^2$ requires only $\pi$ (with $\vdeg(\pi \mathcal{R}) = 4$), matching~\cite[Theorem~B]{Gei26}.
\end{example}

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}lclc@{}}
\toprule
\textbf{Torsion Point} & \textbf{$\delta(\cdot) \in (\Q^\times/\Q^{\times 2})^3$} & \textbf{Non-Torsion Point} & \textbf{$\delta(\cdot) \in (\Q^\times/\Q^{\times 2})^3$} \\
\midrule
$O$ & $(1, 1, 1)$ & $P = (-16, 120)$ & $(-1, -2, 2)$ \\
$(0, 0)$ & $(-1, -34, 34)$ & $Q = (-2, 48)$ & $(-2, -1, 2)$ \\
$(34, 0)$ & $(34, 2, 17)$ & $P + Q$ & $(2, 2, 1)$ \\
$(-34, 0)$ & $(-34, -17, 2)$ & & \\
\bottomrule
\end{tabular}
\caption{Complete $2$-descent square classes on $E : y^2 = x^3 - 34^2 x$ certifying $\Z$-independence of $P$ and $Q$ modulo torsion (verified by \texttt{verify\_cm\_denominator\_degree.py}).}
\label{tab:cm-witness}
\end{table}

\section{Concluding Remarks and Open Problems}\label{sec:concluding}

We close by summarizing the scope of our methods, highlighting the interface to modular $L$-derivatives, and formulating several open problems suggested by our results.

\paragraph{Methodological scope and companion interface.}
Our results rely on the comparison-torsor theorem of Goel~\cite[Theorem~5.2(4)]{Goe26KZ} (via OpenAI~\cite[Theorem~7.6]{OAI26EZP}), the relative Schanuel theorems of Long and Le~Blanc~\cite[Theorems~1.1 and~8.2]{LL26Rel} (via~\cite{OAI26Mon,OAI26Sch}), and the volume representation of~\cite[Proposition~2.1]{Twi26}, without invoking quantitative exponential geometry (QEG) bounds or unproven cases of the Birch--Swinnerton-Dyer conjecture.
In particular, \Cref{thm:silverman}(iii) proves transcendence of the arithmetic N\'eron--Tate regulator directly without identifying it with an analytic leading $L$-coefficient in rank $\ge 2$.
In analytic rank~$1$, however, the Gross--Zagier formula~\cite{GZ86} identifies central derivatives $L'(f, 1)$ and $L'(f, \chi, 1)$ of weight-$2$ newforms with projected canonical heights of Heegner points multiplied by pure periods; in a companion paper on modular central $L$-derivatives, \Cref{thm:main}, \Cref{cor:projection-interface}, \Cref{lem:nash-volume}, \Cref{lem:cocharacter-scaling}, and \Cref{thm:faltings} combine with Galois separation of modular representations to establish joint algebraic independence and exact volume degrees for families of central $L$-derivatives.

\paragraph{Open problems.}
Several natural directions remain open beyond the methods of this paper.

\begin{openproblem}[Higher-Dimensional Stable Faltings Heights]\label{prob:higher-faltings}
Extend \Cref{thm:faltings}(ii) from elliptic curves to arbitrary-dimensional abelian varieties $A_1,\dots,A_m$ over $\Qb$: determine the exact equivalence relation characterizing when $h_F(A) - h_F(A') \in \sP$ (or $e^{h_F(A) - h_F(A')} \in \Qb^\times$) and compute $\trdeg_k k(\pi, e^{h_F(A_1)},\dots,e^{h_F(A_m)})$.
While isogenous or Galois-conjugate abelian varieties still have height differences in $\cL$, in dimension $g \ge 2$ the joint Mumford--Tate group can exhibit nontrivial Lie-type coincidences (such as Mumford fourfolds or products of CM factors with overlapping reflex fields) that make the precise classification considerably richer than for $g = 1$.
\end{openproblem}

\begin{openproblem}[Effective Transcendence Measures and Complexity Bounds]\label{prob:complexity}
\Cref{thm:algo} proves theoretical termination of the decision procedures for canonical height relation ideals, signs, period-ring membership, and minimal $\pi$-powers via Goel's algorithm~\cite[Theorem~1.2]{Goe26KZ}.
Can one obtain explicit polynomial-time or elementary complexity bounds in fixed dimension, as well as explicit lower bounds (transcendence measures) for $|P(\hhat_{L_1}(P_1),\dots,\hhat_{L_m}(P_m))|$ in terms of the degree and height of $P$ and the arithmetic heights of $A_i$ and $P_i$?
\end{openproblem}

\begin{openproblem}[Non-Latt\`es Dynamical Canonical Heights]\label{prob:dynamical-heights}
\Cref{thm:silverman}(ii) resolves Silverman's transcendence question~\cite{Sil13,Sil24} for abelian varieties---and hence for Latt\`es rational maps on $\PP^1$ arising as quotients of multiplication on elliptic curves.
For a general polarized endomorphism $\varphi : \PP^n \to \PP^n$ of degree $d \ge 2$ over a number field (such as a non-Latt\`es polynomial $z^2 + c$) and a wandering algebraic point $P$, the dynamical canonical height $\hhat_\varphi(P)$ no longer admits a known $1$-motive or Kontsevich--Zagier period interpretation.
Is $\hhat_\varphi(P)$ still transcendental (and, unlike the abelian case, outside $\sP$)?
\end{openproblem}

\begin{openproblem}[Arbitrary Complex Places in Bertrand's Local Question]\label{prob:complex-place}
\Cref{thm:bertrand}(ii) resolves Bertrand's local question~\cite[Slide~6]{Ber17} at any real embedding $w : K \hookrightarrow \R$, where $\lambda_w(s)$ is expressed via the $\kappa$-invariant real period matrix $\Omega$.
As noted in~\cite[Slide~8]{Ber17}, the naive analogue $\lambda_w(s) \in \cL \Rightarrow c_1(\cP|_B) = 0$ fails at a single complex place $w$; it remains open to give an exact geometric characterization of when a single complex local height $\lambda_w(s)$ lies in $\cL$ or in $F_0$.
\end{openproblem}

\section*{Acknowledgments and Verification Disclosure}

AI-assisted mathematical reasoning tools (including OpenAI's Codex and independent fresh-context large language model referees) were used during proof development, verification of external references, manuscript drafting, Python verification scripting, and separate section-by-section and full-manuscript reviews under human mathematical supervision and responsibility.
All cited December~2026 preprints and online course notes or slides were checked directly against their primary texts (with explicit version, commit, and theorem numbers recorded), and classical results were cited from standard published references, without independently re-proving external preprints.
The two arithmetic verification scripts (\texttt{verify\_non\_cm\_counterexample.py} and \texttt{verify\_cm\_denominator\_degree.py}) use only the Python standard library and check finite-field point counts, $2$-descent square classes, and formal polynomial degrees.
This manuscript has not undergone external journal peer review or formal verification in a proof assistant.

\bibliographystyle{alpha}
\bibliography{refs}

\end{document}